\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,amsthm,xcolor,microtype}
\ifPDFTeX\microtypesetup{expansion=false}\fi
\definecolor{ink}{RGB}{15,49,99}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksdepth=2]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Hall realization and specialization of positive quiver Yangians for local del Pezzo surfaces},
  pdfauthor={Yexu Xing},
  pdfsubject={Specialization of vertex relations and powers of the specialization kernel}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newtheorem{cor}[lemma]{Corollary}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\HH}{\mathcal H}
\newcommand{\VV}{\mathcal V}
\newcommand{\FF}{\mathcal F}
\newcommand{\rr}{\mathbf r}
\newcommand{\dd}{\mathbf d}
\newcommand{\aaV}{\mathbf a}
\newcommand{\bbV}{\mathbf b}
\newcommand{\ee}{\mathbf e}
\newcommand{\ccV}{\mathbf c}
\newcommand{\eps}{\epsilon}
\newcommand{\Y}{Y^{+}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Tor}{\operatorname{Tor}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Ann}{\operatorname{Ann}}
\newcommand{\st}{\star_{\eps}}
\newcommand{\BM}{\mathrm{BM}}

\newcommand{\ind}[1]{\mathbf 1_{#1}}
\title{Hall realization and specialization of\\[2pt] positive quiver Yangians for local del Pezzo surfaces}
\author{Yexu Xing}
\date{}
\begin{document}
\maketitle
\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}

\begin{abstract}
Let~$S$ be a smooth complex del Pezzo surface with canonical bundle~$K_S$. Let~$E$ be a basic directed tilting bundle on~$S$ such that~$\Ext^p_S(E,E\otimes K_S^{-1})=0$ for~$p>0$. Let a torus act diagonally on the associated quiver, preserving the potential. We allow any base change to a commutative algebra over the equivariant parameter ring. At the resulting weights, the positive half of the quiver Yangian identifies with the spherical subalgebra formed inside the base-changed critical cohomological Hall algebra with its sign twist. It is the whole algebra precisely when multiplication by the equivariant canonical class is invertible.

The natural surjection from the specialization of the spherical subalgebra onto the spherical subalgebra of the specialized Hall algebra can have a nonzero kernel. For field specializations we compute its first possible component, in the dimension vector of the ranks of the summands of~$E$. This component is nonzero precisely when multiplication by the canonical class drops rank. The ordinary symmetric powers of this component embed in the successive quotients of the filtration by powers of the kernel. For a one-dimensional torus with generically spherical Hall algebra, we construct products attaining the maximal lifting order at zero in every dimension where new relations occur. We also prove the restricted universal Shapovalov reduction for finite loopless quivers over commutative~$\Q$-algebras.
\end{abstract}

\section{Introduction and main results}\label{sec:intro}

Specializing the arrow weights can create new relations among the raising operators of a quiver Yangian. For the local del Pezzo quivers studied here, we identify the positive half with the subalgebra generated by the vertex components of the sign-twisted critical cohomological Hall algebra. There is a natural surjection from the specialization of this subalgebra onto the subalgebra generated by the same components in the specialized Hall algebra. The kernel of this map records precisely the new relations.

This distinction already appears for the local projective plane. Give each of the three successive arrow triples the weights~$(z,z,-2z)$, with~$z$ an indeterminate. With our sign convention, the vertex part of~\cite[(8.5)]{Equiv} is a linear combination of words of length three representing~$-2z^3$ times the Hall class of a family of point modules. At~$z=0$ the combination vanishes in the Hall algebra, but its class in the specialization of the spherical subalgebra is nonzero. Every positive power of this class is again nonzero. The relation at zero lifts modulo~$z^3$ and has no lift modulo~$z^4$. We give the calculation in Section~\ref{sec:plane}.

There are two distinct geometric tests. The determinant of multiplication by the equivariant canonical class decides whether the positive half exhausts the Hall algebra. The drop in rank of that same operator under specialization detects new relations in the dimension vector of a point module. In particular, an action for which the determinant vanishes identically can leave the relations unchanged. Section~\ref{sec:hall} gives examples. When the rank does drop, the new relations generate nonzero products of arbitrarily large length, although the powers of the kernel eventually vanish in each fixed dimension vector.

\newpage
\paragraph{Relation to earlier work.}
Li and Yamazaki proposed using the radical of an invariant form to determine the Serre relations~\cite[\S4.4]{LY}. Galakhov, Li and Yamazaki constructed a shuffle algebra for modified raising currents~\cite[\S5.2]{GLY}. In the multiplicative setting, Negu\c{t}~\cite[Theorem 2.7]{Negut} uses Laurent variables and a pairing between opposite halves. For the rational currents considered here, the field comparison in~\cite[Theorems 7--8]{Serre} identifies the universal quotient with the subalgebra of shuffles generated at the vertices and, for the surface quivers, with the spherical part of the signed Hall algebra.

The geometric argument starts from the additional generators of the ordinary Hall algebra in the dimension vector of the tilting ranks~\cite[Theorems 1.1--1.2]{Structure}. The equivariant quotient by products of vertex classes in this dimension was computed in~\cite[Theorems 1.1--1.2]{Equiv}. We include proofs of the results we need from these three preprints. In particular, we construct the vacuum pairing directly on the quadratic algebra and prove the Hall comparison by changing the cut to isolate point sheaves. The proof uses dimensional reduction~\cite{D}, cohomological wall crossing~\cite{PBW} and the Hall algebra of finite-length sheaves on a surface~\cite{MMSV}.

\paragraph{Relations under specialization.}
We extend the comparison to arbitrary commutative algebras over the equivariant parameter ring and study the kernel introduced by base change. A presentation of the quotient by vertex products computes its first possible component. The problem of detecting products in the kernel is subtler, since the polynomial image of every element of the kernel is zero. We restrict shuffles to blocks of variables \emph{before} specializing, while the relevant tensor products still embed in polynomial rings. The construction is related to the detection of symmetric powers of a cokernel in the ordinary Hall algebra~\cite[(15.3)]{Structure}. Here it detects symmetric powers of a kernel in the associated graded algebra of its ideal filtration.

\subsection{The positive half of the quiver Yangian}
Let~$B$ be a commutative unital~$\Q$-algebra. Let~$Q$ be a finite loopless quiver on a totally ordered vertex set~$I$, with arrow set~$Q_1$ and weights~$w_\alpha\in B$. In products over arrows, $\alpha:i\to j$ runs over all arrows from~$i$ to~$j$ for fixed endpoints, or over~$Q_1$ if the endpoints are free. Parallel arrows count separately. Set~$\N=\{0,1,\ldots\}$ and write~$\ee_i$ for the $i$th unit vector in~$\N^I$. We call~$i$ a colour. A dimension vector, for instance~$\aaV=(a_i)_{i\in I}$, has components indexed by the vertices. For a formal variable~$z$ and~$i,j\in I$ put
\begin{equation*}
 A_{ij}(z)=\prod_{\alpha:i\to j}(z+w_\alpha)\,,\qquad
 \varphi_{ij}(z)=\frac{A_{ij}(z)}{A_{ji}(-z)}\,.
\end{equation*}
Empty products are~$1$. For a coefficient ring~$B$ we expand at infinity in~$B((z^{-1}))$, the ring of formal sums~$\sum_{q\le q_0}b_qz^q$ with integer exponents bounded above. Write~$[z^q]_\infty$ for the coefficient of~$z^q$. The denominator of~$\varphi_{ij}$ has leading coefficient~$\pm1$, so this expansion is defined over~$B$.

The free associative algebra~$\FF_B=B\langle e_{i,m}: i\in I,\ m\in\N\rangle$ has odd raising modes~$e_{i,m}$ of dimension vector~$\ee_i$. Dimensions add under concatenation. The empty word~$1$ has dimension zero. For a dimension-graded module~$V$ write~$V_{\dd}$ for the summand of dimension vector~$\dd$. For a word~$v=e_{j_1,r_1}\cdots e_{j_n,r_n}$, let~$S_b$ for~$1\le b\le n$ raise~$r_b$ by one, retaining the label of that letter under permutation. The shifts commute on labelled slots. Write~$v_{\widehat a}$ for deletion of slot~$a$, keeping the other labels. The quadratic positive algebra imposes, for~$i,j\in I$ and~$m,n\in\N$,
\begin{equation}\label{eq:quadratic}
 A_{ji}(S_2-S_1)e_{i,m}e_{j,n}
 +A_{ij}(S_1-S_2)e_{j,n}e_{i,m}=0\,,
\end{equation}
where~$S_1$ belongs to~$e_{i,m}$ in both terms. We retain every factor, even for coincident weights. Let~$\mathcal J_B$ be the two-sided ideal of the left sides of~\eqref{eq:quadratic} and~$P_B=\FF_B/\mathcal J_B$ the quadratic algebra.

We use the restricted Shapovalov form in the word convention of~\cite[\S\S1.7, 10, (10.4)]{Serre}. Here is a definition over~$B$ which only uses coefficients. For~$L\in\N$ let the~$b_{i,h}$ be independent indeterminates and put
\[
 B_L=B[b_{i,h}:i\in I,\ h\in\Z,\ h\le L]\,,\qquad
 \Lambda_i(z)=\sum_{h\le L}b_{i,h}z^h\,.
\]
We call~$(\Lambda_i)_{i\in I}$ the universal highest weight at level~$L$. For~$i\in I$ and~$m\in\N$ define the~$B_L$-linear lowering~$f_{i,m}$ on~$\FF_{B_L}=\FF_B\otimes_B B_L$ by
\begin{equation}\label{eq:lower}
 f_{i,m}v=\sum_{a:j_a=i}(-1)^{a-1}
 [z^{-1}]_\infty\, z^{m+r_a}\Lambda_i(z)
 \prod_{b>a}\varphi_{i j_b}(z-S_b)\,v_{\widehat a}\,.
\end{equation}
Each coefficient of~$\varphi_{ij}(z-S_b)$ is polynomial in~$S_b$ by division at infinity. The upper bounds on the exponents make the extraction finite. The highest weight has no prescribed leading term. An empty sum is zero. In particular~$f_{i,m}1=0$.

Given~$u=e_{i_1,m_1}\cdots e_{i_s,m_s}$, apply the corresponding lowerings to~$v\in\FF_B$ from the first letter of~$u$ to the last. Let~$[1]$ extract the empty-word coefficient. Define a~$B$-bilinear pairing by extending the rule
\[
 H_L:\FF_B\times\FF_B\longrightarrow B_L\,,\qquad
 H_L(u,v)=[1]f_{i_s,m_s}\cdots f_{i_1,m_1}v\,.
\]
In particular~$H_L(1,v)=[1]v$. Put
\begin{equation*}
 \mathfrak R_B=\{v\in\FF_B:H_L(u,v)=0\text{ for all }u\in\FF_B,\ L\in\N\}\,,\qquad
 \Y_B=\FF_B/\mathfrak R_B\,.
\end{equation*}
We call~$\Y_B$ the positive half of the quiver Yangian in the restricted convention. At this stage it is a quotient of~$B$-modules. Section~\ref{subsec:mixed} identifies the pairing with restricted universal reduction, the convention of~\cite[Theorem 7]{Serre} over fields. Theorem~\ref{thm:ring} will show that~$\mathfrak R_B$ is an ideal containing the quadratic relations.

\paragraph{Signed shuffles.}
Let~$\mathfrak S_l$ denote the permutation group on~$l$ letters. For~$\dd=(d_i)\in\N^I$ let~$R_{\dd,B}=B[x_{i,a}:i\in I,\ 1\le a\le d_i]^{\prod_i\mathfrak S_{d_i}}$, symmetric separately in the labelled roots~$x_{i,a}$ of each colour~$i$. For~$\aaV,\bbV\in\N^I$, given~$p\in R_{\aaV,B}$ and~$q\in R_{\bbV,B}$, split the roots of dimension~$\aaV+\bbV$ into disjoint lists~$X,Y$ of dimensions~$\aaV,\bbV$ in all possible ways, once per choice of subsets. With~$X_i,Y_i$ the lists of colour~$i$, compute each summand after inverting same-colour root differences and put
\begin{align}
 p\star q&=\sum_{X,Y}p(X)q(Y)
 \frac{\displaystyle\prod_{\alpha:i\to j}\prod_{x\in X_i,\,y\in Y_j}(y-x+w_\alpha)}
 {\displaystyle\prod_i\prod_{x\in X_i,\,y\in Y_i}(y-x)}\,,\label{eq:shuffle}\\
 p\st q&=\eps(\aaV,\bbV)\,p\star q\,,\qquad
 \eps(\aaV,\bbV)=(-1)^{\sum_{i>j}a_i b_j}\,.\label{eq:sign}
\end{align}
The unsigned kernel in~\eqref{eq:shuffle} is the additive specialization of~\cite[(5.24)]{GLY} with~$\zeta(z)=z$ and their arrow parameter~$h_\alpha=-w_\alpha$. We use the twist and mode convention of~\cite[(1.1)--(1.3)]{Serre}. On the direct sum of the~$R_{\dd,B}$ these are associative polynomial products, as checked in Section~\ref{sec:lower}. Let~$\VV_B$ denote the subalgebra for~$\st$ generated by all~$R_{\ee_i,B}$ and the unit. Define the unital algebra map~$\Phi_B:\FF_B\to\VV_B$ by~$e_{i,m}\mapsto(-x_{i,1})^m$.

\begin{mainthm}[Universal reduction over a ring]\label{thm:ring}
Let~$Q$ be a finite loopless quiver with totally ordered vertex set, and let the arrow weights lie in a commutative~$\Q$-algebra~$B$. Then
\begin{equation*}
 \mathfrak R_B=\ker\Phi_B\,,\qquad \Y_B\xrightarrow[\ \overline\Phi_B\ ]{\ \sim\ }\VV_B\,.
\end{equation*}
Here~$\overline\Phi_B$ is induced by~$\Phi_B$. In particular the relation space is a two-sided ideal containing~$\mathcal J_B$. It suffices to test against~$H_0$, with the coefficients of all nonpositive powers algebraically independent.
\end{mainthm}

The field argument in~\cite[\S11.3]{Serre} uses independent coefficients at level zero to construct nonrational highest weights. In Section~\ref{sec:lower} we detect a nonzero shuffle by choosing one coefficient of the highest weight that has not occurred in the preceding lowerings. No division by that coefficient is needed. This observation allows us to work over rings with nilpotents, as required for the lifting problem in Section~\ref{sec:plane}.

\subsection{Quivers from del Pezzo surfaces}
The local threefold associated with a del Pezzo surface is the total space of its canonical line bundle. We now describe the corresponding quiver with potential. We use left modules. Paths compose from right to left, and a path~$i\to j$ acts from the space at~$i$ to the space at~$j$. For a vector bundle or a vector space, $(-)^\vee$ denotes the dual over its base. Cohomological shifts satisfy~$H^q(F[l])=H^{q+l}(F)$.

Fix a smooth connected complex projective surface~$S$ with ample anticanonical line bundle~$K_S^{-1}$, where~$K_S=\bigwedge^2\Omega_S^1$. Take a basic directed tilting bundle~$E=\bigoplus_{i\in I}E_i$ with~$|I|\ge2$. Its summands are pairwise nonisomorphic and indecomposable. Write~$D=\End_S(E)^{\mathrm{op}}$, $e_i$ for the idempotent projecting to~$E_i$, and~$\operatorname{rad}D$ for the Jacobson radical. The Gabriel quiver~$Q'$ on~$I$ has one arrow~$i\to j$ per basis element of~$e_j(\operatorname{rad}D/(\operatorname{rad}D)^2)e_i$. We require acyclicity of~$Q'$ and
\begin{equation}\label{eq:tilt}
 \operatorname{thick}(E)=D^b(\operatorname{Coh}S)\,,\qquad
 \Ext^p_S(E,E)=\Ext^p_S(E,E\otimes K_S^{-1})=0\quad(p>0)\,.
\end{equation}
Here~$\operatorname{thick}(E)$ denotes the smallest full triangulated subcategory containing~$E$ and closed under direct summands. The last vanishing is an additional hypothesis. Put~$r_i=\rk E_i$ and~$\rr=(r_i)_{i\in I}$. Fix the order on~$I$ for~\eqref{eq:sign} independently of any order used to present the geometry.

Use the minimal presentation of~\cite[\S1.1]{Structure} and~\cite[\S1.1]{Equiv}. Lift the arrow bases to~$\operatorname{rad}D$ with the same endpoints. These lifts define a surjection from the path algebra~$\C Q'$ onto~$D$. Write~$\mathfrak a$ for its kernel and~$\mathfrak m$ for the ideal generated by the arrows. Choose generators~$R_c$ with fixed endpoints lifting a basis of~$\mathfrak a/(\mathfrak m\mathfrak a+\mathfrak a\mathfrak m)$. Adjoin one reverse arrow~$c$ per relation. This gives~$Q$ and the cyclic potential~$W=\sum_c cR_c$, where each term is read up to cyclic rotation. There are no loops since~$Q'$ is acyclic and~$\mathfrak a\subseteq\mathfrak m^2$.

For a group~$G$ acting on~$Z$ let~$[Z/G]$ be the quotient stack, $BG=[\mathrm{pt}/G]$ and~$H_G^*(Z)=H^*([Z/G],\Q)$. Use rational cohomology throughout. Let a torus~$T=(\C^\times)^s$, $s\in\N$, scale the arrows by characters~$\chi_\alpha\in X^*(T)=\Hom_{\rm alg.grp}(T,\C^\times)$. Write~$c_1$ for the first Chern class, using the associated line on~$BT$ for a character. We use the ordinary symmetric algebra~$\Sym$, with characters in cohomological degree two. The parameter ring, weights and invariance condition are
\begin{equation}\label{eq:weights}
 A=H^*(BT,\Q)=\Sym_\Q(X^*(T)\otimes_\Z\Q)\,,\qquad
 w_\alpha=c_1(\chi_\alpha)\,,\qquad \sum_{\alpha\ \mathrm{in}\ p}w_\alpha=0
\end{equation}
for every cyclic monomial~$p$ occurring in~$W$, counting multiplicity. The arrow action induces an action on~$S$. To specify it, take an auxiliary order in which the arrows of~$Q'$ ascend. A rotation moves the last vertex~$i$ to the front and replaces~$E_i$ by~$E_i\otimes K_S^{-1}$ (so the dual is tensored by~$K_S$). This preserves~$(Q,W)$ and~$\rr$. Choose a sequence as in Lemmas~\ref{lem:cutrotation} and~\ref{lem:pointweight} giving a bundle~$E'$ with stable point modules. More precisely, for~$x\in S$ let~$\C_x$ denote its skyscraper sheaf and put
\[
 D'=\End_S(E')^{\mathrm{op}}\,,\qquad P_x=\Hom_S(E',\C_x)\,.
\]
This is a left~$D'$-module by precomposition. In any such presentation reuse~$e_i$ for the vertex idempotents and write~$\dim U'=(\dim_\C e_iU')_{i\in I}$ for a module's dimension vector. In particular~$\dim P_x=\rr$. Stability here means there is a single linear form~$\theta:\mathbb R^I\to\mathbb R$ with~$\theta(\rr)=0$ and~$\theta(\dim U')<0$ for every~$x$ and every nonzero proper submodule~$U'\subset P_x$. The action satisfies~$P_{\tau x}\simeq\tau P_x$ for~$\tau\in T$, with arrow scaling on the right.

Use the cotangent linearization on~$K_S$, and write~$c_1^T$ for the first Chern class on~$[S/T]$. The projection to~$BT$ gives~$H_T^*(S)$ its~$A$-module structure. This module is finite free by Section~\ref{sec:equiv}, so the following determinant is defined over~$A$.
\begin{equation}\label{eq:kappa}
 M=H_T^*(S,\Q)\,,\quad \kappa=c_1^T(K_S)\,,\quad
 m_\kappa:M\longrightarrow M,\ v\longmapsto\kappa v\,,\quad
 \Delta=\det_A m_\kappa\,.
\end{equation}
Write~$L_\kappa=\im m_\kappa$ and~$s_\kappa=\rk_{\operatorname{Frac} A}(m_\kappa\otimes_A\operatorname{Frac} A)$.

\subsection{The Hall realization}
In dimension~$\dd$ use all representations~$z=(z_\alpha)_{\alpha\in Q_1}$. Write~$\GL_l(\C)$ for the general linear group, trivial when~$l=0$. Let~$\Tr W$ denote the linear combination of traces obtained by evaluating the cycles of~$W$ on the arrow maps. Set
\begin{equation*}
 G_{\dd}=\prod_{i\in I}\GL_{d_i}(\C)\,,\qquad
 Y_{\dd}=\bigoplus_{\alpha:i\to l}\Hom_\C(\C^{d_i},\C^{d_l})\,,\qquad
 W_{\dd}(z)=\Tr W(z)\,.
\end{equation*}
The action on the arrow~$\alpha:i\to l$ is~$z_\alpha\mapsto\chi_\alpha(\tau)g_l z_\alpha g_i^{-1}$ for~$(g,\tau)\in G_{\dd}\times T$. Write~$\mathcal M_{\dd}=[Y_{\dd}/(G_{\dd}\times T)]$.

For a regular function~$f:X\to\C$ let~$\iota:f^{-1}(0)\hookrightarrow X$ be the inclusion and~$\psi_f$ the nearby-cycle functor. Our shifted vanishing-cycle complex is~$\phi_f\mathrel{=}\nobreak\operatorname{Cone}(\iota_*\Q\to\iota_*\psi_f\Q)[-1]$. In particular~$\phi_0=\Q$. Write~$H_c^m$ for cohomology with compact supports in degree~$m$. The critical cohomological Hall algebra (CoHA) has components
\begin{equation*}
 \HH_{\dd}=\bigoplus_{m\in\Z}H_c^m(\mathcal M_{\dd},\phi_{W_{\dd}})^\vee\,,\qquad
 \HH=\bigoplus_{\dd\in\N^I}\HH_{\dd}\,,
\end{equation*}
with degreewise rational duals and no virtual shifts. The pullback of~$A$ along~$\mathcal M_{\dd}\to BT$ acts by cap product, dual to cup product. The unit is~$1\in\HH_{\mathbf 0}=A$. For~$\aaV+\bbV=\dd$, let~$\mathcal E_{\aaV,\bbV}$ classify subrepresentations~$U'\subset V'$ of dimensions~$\aaV,\dd$ with common torus parameter. In
\begin{equation*}
 \mathcal M_{\aaV}\times_{BT}\mathcal M_{\bbV}
 \xleftarrow{\ p\ }\mathcal E_{\aaV,\bbV}
 \xrightarrow{\ q\ }\mathcal M_{\dd}\,,
\end{equation*}
the maps record~$(U',V'/U')$ and~$V'$, respectively. For~$u\in\HH_{\aaV}$ and~$v\in\HH_{\bbV}$ let~$u\boxtimes_{BT}v$ be their exterior product pulled back along the diagonal of~$BT$, with the Thom--Sebastiani identification for the sum of the two trace functions. Use smooth pullback and proper pushforward in the order
\[
 u*v=q_*p^*(u\boxtimes_{BT}v)\in\HH_{\dd}\,,\qquad
 u*_\eps v=\eps(\aaV,\bbV)(u*v)\,.
\]
The subobject comes first. Write~$\HH^\eps$ for the algebra with product~$*_\eps$. Section~\ref{sec:compare} details these operations.

In vertex dimension~$\ee_i$ the arrow space is zero. The classifying stack identifies its component with~$A[x_{i,1}]$ by smooth duality, with~$x_{i,1}$ the first Chern class of the standard vertex line. We call the unital subalgebra generated by all these components the spherical subalgebra.

For a commutative~$A$-algebra~$B$ use the arrow weights obtained under its structure map~$A\to B$. We retain~$e_{i,m}$ for the class of a letter in~$\Y_B$ and identify~$\Y_B$ with~$\VV_B$ by~$\overline\Phi_B$ of Theorem~\ref{thm:ring}.

\begin{prop}[The image of the positive half]\label{prop:image}
Under~\eqref{eq:tilt}--\eqref{eq:weights}, for every commutative~$A$-algebra~$B$ the assignment
\begin{equation*}
 \Y_B\lhook\joinrel\longrightarrow\HH^\eps\otimes_A B\,,
 \qquad e_{i,m}\longmapsto(-x_{i,1})^m
\end{equation*}
is an algebra embedding. Its image is the spherical subalgebra formed after base change. It equals the entire target if and only if the image of~$\Delta$ is a unit in~$B$.
\end{prop}

We prove Proposition~\ref{prop:image} in Section~\ref{sec:hall}. The choice of cut in Section~\ref{sec:cuts} allows us to compare the critical Hall algebra with a polynomial shuffle algebra in Section~\ref{sec:compare}. Sections~\ref{sec:ray} and~\ref{sec:inj} first give generators without the arrow torus, namely the vertex classes and polynomial multiples of the point class, and then prove injectivity of the comparison. Section~\ref{sec:equiv} lifts these results to the equivariant setting and identifies the quotient by products in dimension~$\rr$.

\newpage
\subsection{Specialization of the spherical subalgebra}
Proposition~\ref{prop:image} determines when the vertex components generate all Hall classes. A different question is whether the relations among these generators commute with base change. There is a natural comparison map from the scalar extension of the spherical shuffle algebra over~$A$ to the spherical shuffle algebra over~$B$. Writing~$f|_B$ for substitution on coefficients, we obtain
\begin{equation}\label{eq:map}
 \pi_B:\VV_A\otimes_A B\longrightarrow\VV_B=\Y_B\,,\qquad
 f\otimes b\longmapsto b\,f|_B\,.
\end{equation}
This map is surjective because the specializations of words over~$A$ span~$\VV_B$ over~$B$. The inclusion of~$\VV_A$ in the full shuffle algebra need not remain injective after tensoring with~$B$.

Set~$N(B)=\ker\pi_B$. Equivalently, this is the space of relations in the fibre modulo the relations obtained from the parameter ring,
\begin{equation}\label{eq:newrels}
 N(B)\simeq\mathfrak R_B/\im(\mathfrak R_A\otimes_A B\longrightarrow\FF_B)\,.
\end{equation}
Indeed, tensoring the presentation~$\mathfrak R_A\to\FF_A\to\VV_A\to0$ with~$B$ identifies~$\VV_A\otimes_A B$ with the quotient of~$\FF_B$ by the inherited relations. The further quotient by all relations over~$B$ is precisely~$\pi_B$. This explains the image in~\eqref{eq:newrels}, even when~$B$ is not flat over~$A$.

Fix a map~$\eta:A\to k$ to a field, put~$U=\VV_A\otimes_A k$ and~$N=N(k)$, and let~$m_{\kappa,k}=m_\kappa\otimes_A k$. For~$j\in\N$ use the descending powers~$N^0=U$, $N^{j+1}=N^j N$, and write~$\gr_N^j U=N^j/N^{j+1}$. Each quotient~$\gr_N^j U$ is a right module over~$U/N=\Y_k$ via multiplication by lifts. Subscripts on~$U,N$ and their associated graded pieces denote the dimension vector. Inequalities between dimension vectors are componentwise. Write~$P[t]=\bigoplus_{\ell\ge0}P t^\ell$ for a module~$P$ and an indeterminate~$t$.

Denote the inclusion~$L_\kappa\hookrightarrow M$ by~$\iota_\kappa$. For a vector space~$V$ over~$k$ use the ordinary symmetric power~$\Sym_k^j(V)=(V^{\otimes_k j})_{\mathfrak S_j}$, the quotient by permutations without parity signs.

\begin{mainthm}[Specialization and products of relations]\label{thm:powers}
For every surface and presentation satisfying~\eqref{eq:tilt}--\eqref{eq:weights} and every homomorphism~$\eta:A\to k$ to a field, the component~$N_{\dd}$ vanishes unless~$\dd\ge\rr$. There is a vector space isomorphism
\begin{equation}\label{eq:Nrank}
 N_{\rr}\simeq\ker\big(L_\kappa\otimes_A k\xrightarrow{\ \iota_\kappa\otimes 1\ } M\otimes_A k\big)[t]\,.
\end{equation}
The kernel before adjoining~$t$ has dimension~$s_\kappa-\rk_k m_{\kappa,k}$. When~$\Delta\ne0$ in~$A$, it identifies with~$\ker m_{\kappa,k}$.

For every~$j\ge1$ and~$\aaV\in\N^I$, symmetrized multiplication induces an injection
\begin{equation}\label{eq:injection}
 \Sym_k^j(N_{\rr})\otimes_k(\Y_k)_{\aaV}
 \lhook\joinrel\longrightarrow
 (\gr_N^j U)_{j\rr+\aaV}\,,\qquad
 n_1\cdots n_j\otimes y\longmapsto
 \left[\frac{1}{j!}\sum_{\sigma\in\mathfrak S_j}
 n_{\sigma(1)}\cdots n_{\sigma(j)}\widetilde y\right]\,.
\end{equation}
Here~$n_i\in N_{\rr}$, $y\in(\Y_k)_{\aaV}$ and~$\pi_k(\widetilde y)=y$ for any chosen lift~$\widetilde y\in U_{\aaV}$. Brackets denote the class modulo~$N^{j+1}$. If~$\rk_k m_{\kappa,k}<s_\kappa$, then for every~$j\ge1$ and~$\dd\in\N^I$,
\begin{equation}\label{eq:support}
 (\gr_N^j U)_{\dd}\ne0\quad\Longleftrightarrow\quad
 (N^j)_{\dd}\ne0\quad\Longleftrightarrow\quad \dd\ge j\rr\,.
\end{equation}
Every nonzero~$n\in N_{\rr}$ satisfies~$n^j\notin N^{j+1}$ for all~$j\ge1$.
\end{mainthm}

Section~\ref{sec:hall} proves~\eqref{eq:Nrank}, and Section~\ref{sec:powers} proves~\eqref{eq:injection}--\eqref{eq:support}. At a rank drop the ideal is therefore nonnilpotent, although its powers in each fixed dimension stop after~$\min_i\lfloor d_i/r_i\rfloor$ steps. We make no assertion that~\eqref{eq:injection} exhausts the layer. Corollary~\ref{cor:lifts} uses the injection to compute the largest lifting order in a one-parameter family.

\newpage
\section{Detecting relations by lowering}\label{sec:lower}

We work with a finite loopless quiver over the coefficient ring of Theorem~\ref{thm:ring}. In the shuffle of a word, each summand assigns a labelled root to each letter. We shall distinguish one root and recover the effect of deleting its letter by extracting a Laurent coefficient. This extends the field calculation of~\cite[Lemma 11.1]{Serre} to rings with zero divisors.

For~\eqref{eq:shuffle}, clear the denominators by multiplying by the product of the Vandermondes~$\prod_{u<v}(x_{i,v}-x_{i,u})$ over the colours. The resulting polynomial alternates in each colour. It vanishes on each same-colour diagonal since~$2$ is invertible. To divide successively by the linear factors, restrict to the diagonal of the next factor. Each earlier factor remains a difference of two distinct indeterminates there, hence is a non-zero-divisor even over~$B$. The quotient already obtained therefore vanishes on that diagonal and is divisible by the next factor. Thus the sum is polynomial and symmetric. In either parenthesization of a triple product one sums over the same ordered partitions into three blocks. Each ordered pair of blocks contributes the same cross factors. Bilinearity of the exponent in~\eqref{eq:sign} preserves associativity. These arguments also give compatibility with change of coefficients.

In this section only, write~$t=-x$ for a spectral variable. We also use~$s$ or~$u$ for a second such variable. Use~$\Phi$ for the shuffle map in these variables, extending coefficients to~$B_L$ as needed. With~$\ind{P}$ equal to one if~$P$ holds and zero otherwise, the signed factor and its ratio are
\begin{equation*}
 k_{ij}(t,u)=(-1)^{\ind{i>j}}\frac{A_{ij}(t-u)}{(t-u)^{\ind{i=j}}}\,,\qquad
 -\frac{k_{ij}(t,u)}{k_{ji}(u,t)}=\varphi_{ij}(t-u)\,.
\end{equation*}
The ratio is read as a Laurent expansion in~$t$ at infinity. Shifts on labelled slots multiply by their spectral variables. For distinct colours the two terms of~\eqref{eq:quadratic} therefore cancel after applying~$\Phi_B$ to each assignment. For equal colours the denominator changes sign on interchanging the two slots, giving the required anticommutation.

\begin{lemma}[One lowering]\label{lem:lower}
Fix~$\dd\in\N^I$ and~$i\in I$ with~$d_i>0$. In~$\Phi(v)$ for~$v\in(\FF_{B_L})_{\dd}$ denote one spectral variable of colour~$i$ by~$z$. Index the other variables~$t_a$ of colours~$i_a$ by a set~$J$, let~$\mathbf t=(t_a)_{a\in J}$ and write~$F(z,\mathbf t)=\Phi(v)$. For~$m\in\N$,
\begin{equation}\label{eq:delete}
 \Phi(f_{i,m}v)(\mathbf t)=[z^{-1}]_\infty\,z^m\Lambda_i(z)F(z,\mathbf t)
 \prod_{a\in J}\frac{-1}{k_{i_a i}(t_a,z)}\,.
\end{equation}
\end{lemma}

\begin{proof}
In the shuffle of a word, group assignments by the slot receiving~$z$. For a choice of slot~$a$ in~\eqref{eq:lower}, the factors from earlier letters cancel against the inverses in~\eqref{eq:delete}, leaving~$(-1)^{a-1}$. Each later letter contributes~$\varphi_{i j_b}(z-t_b)$, with~$t_b$ here denoting its assigned variable. The remaining assignments run once through the shuffle of~$v_{\widehat a}$. Multiplication by a power of an assigned variable raises that slot's mode by the same amount. This gives~\eqref{eq:lower} term by term. The calculation may invert differences among the remaining variables, since they are non-zero-divisors. All inversions involving~$z$ use Laurent series with unit leading coefficient.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ring}]
Lemma~\ref{lem:lower} shows that each lowering preserves the shuffle kernel after extension to~$B_L$. A lowering in a colour absent from the word is zero by definition. Since the shuffle map is the identity in dimension zero, every vacuum coefficient of an element of~$\ker\Phi_B$ vanishes.

Conversely let~$\Phi_B(v)\ne0$ and fix~$L=0$. A nonzero component in dimension zero is detected by the empty test word. Otherwise choose a nonzero homogeneous component of the image and start with the corresponding component of~$v$. At any stage of successive lowerings, suppose that the current homogeneous word combination has a nonzero shuffle~$F$ of positive dimension. Choose a colour~$i$ present and form the Laurent series
\begin{equation*}
 G(z)=F(z,\mathbf t)\prod_{a\in J}\frac{-1}{k_{i_a i}(t_a,z)}\,.
\end{equation*}
Each factor following~$F$ is a unit in the Laurent series ring over~$B_0[\mathbf t]$, so some coefficient~$G_\ell=[z^\ell]G$ is nonzero. Only finitely many highest-weight variables occur in the current word combination. The inverse factors in the displayed product introduce no further highest-weight variables. In particular, although the series may have infinitely many terms, the coefficients of the entire series lie in a polynomial subring using only finitely many~$b_{j,h}$. Choose~$h\le0$ so negative that~$b_{i,h}$ is absent from all coefficients of~$G$ and~$m=-1-h-\ell\ge0$. In~\eqref{eq:delete} the coefficient of the first power of this fresh variable is exactly~$G_\ell$. Hence the new shuffle is nonzero.

Iteration ends at a nonzero scalar in~$B_0$. The lowering sequence determines a test word~$u$ with~$H_0(u,v)\ne0$. For an inhomogeneous input choose one nonzero shuffle component. Only that dimension contributes to the empty-word coefficient for its test. We obtain~$\mathfrak R_B=\ker\Phi_B$ using only~$H_0$ for this inclusion. The image of~$\Phi_B$ is~$\VV_B$, since the powers of a single root span each vertex component. The quadratic cancellation proved above gives~$\mathcal J_B\subseteq\ker\Phi_B$.
\end{proof}

\subsection{The Shapovalov form on the quadratic algebra}\label{subsec:mixed}

To interpret the pairing in Theorem~\ref{thm:ring}, we construct a highest-weight module before imposing any higher relations. We follow the conventions of~\cite[\S\S10--11]{Serre}. Fix a commutative~$B$-algebra~$B'$ and a tuple~$\Lambda=(\Lambda_i)_{i\in I}$ with~$\Lambda_i\in B'((z^{-1}))$. Use~$P_{B'}=P_B\otimes_B B'$ and interpret~\eqref{eq:lower} with these series in place of the universal ones.

The mixed algebra over~$B'$ has odd root modes~$e_{i,r}, f_{i,r}$ for~$i\in I$, $r\in\N$, and mutually commuting even Cartan modes~$\psi_{i,h}$ for~$h\in\Z$. Write~$\Psi_i(z)=\sum_{h\in\Z}\psi_{i,h}z^{-h-1}$ for the bilateral series recording the Cartan modes, and~$D_{ij}(s)=A_{ji}(-s)$. Let~$\tau$ reverse words, exchange~$e_{i,r}$ with~$f_{i,r}$ and fix each~$\psi_{i,h}$, without a sign. Impose~\eqref{eq:quadratic}, its reversal under~$\tau$, and the following relations for~$i,j\in I$, $m,r\in\N$. The shift~$\mathsf S$ increases~$r$ by one. These are coefficientwise identities in~$z$.
\begin{align*}
 f_{i,m}e_{j,r}+e_{j,r}f_{i,m}&=\ind{i=j}\psi_{i,m+r}\,,\\
 D_{ij}(z-\mathsf S)\Psi_i(z)e_{j,r}&=A_{ij}(z-\mathsf S)e_{j,r}\Psi_i(z)\,,\\
 D_{ij}(z-\mathsf S) f_{j,r}\Psi_i(z)&=A_{ij}(z-\mathsf S)\Psi_i(z)f_{j,r}\,.
\end{align*}
The multipliers are polynomials, so each relation involves finitely many modes. The map~$\tau$ descends to an anti-involution. A module is restricted if every~$\Psi_i(z)$ acting on any fixed vector gives a series bounded above. A highest vector~$\Omega$ is killed by the lowerings and has~$\Psi_i(z)\Omega=\Lambda_i(z)\Omega$.

\begin{lemma}\label{lem:mixed}
On~$P_{B'}$ take~$\Omega=1$ and let the raising modes act by left multiplication. On a representative word~$v=e_{j_1,r_1}\cdots e_{j_n,r_n}$ use the lowerings~\eqref{eq:lower} and
\begin{equation}\label{eq:cartan}
 \Psi_i(z)v=\Lambda_i(z)\prod_a\varphi_{i j_a}(z-S_a)v\,.
\end{equation}
These formulas define a restricted module. For a mixed algebra element~$a$, the vacuum coefficient~$\ell(a)=[1]a\Omega\in B^\prime$, where~$[1]$ projects to dimension zero, satisfies~$\ell(\tau(a))=\ell(a)$. If a word~$a$ has as many raising as lowering operators, then~$a\Omega=\ell(a)\Omega$ in every restricted module with a highest vector~$\Omega$ of weight~$\Lambda$.
\end{lemma}

\begin{proof}
\emph{The action on the quotient.} The shifts in distinct labelled slots commute. Consequently the Cartan modes commute, and the upper bound for the powers of~$z$ in~\eqref{eq:cartan} is that of~$\Lambda_i$ plus~$\sum_a(\deg A_{i j_a}-\deg A_{j_a i})$. This bound is uniform in the modes of the word. Both terms of each positive quadratic are multiplied by the same series in the labelled shifts, so~\eqref{eq:cartan} descends. Separating the first slot gives the Cartan exchange. In~\eqref{eq:lower}, deleting the first letter of~$e_{j,r}v$ contributes~$\ind{i=j}\psi_{i,m+r}v$, whereas each deletion in~$v$ changes sign. Thus on the free algebra
\[
 f_{i,m}(e_{j,r}v)=\ind{i=j}\psi_{i,m+r}v-e_{j,r}f_{i,m}v\,.
\]
To see that this recursion preserves the ideal, first put a quadratic relation in the initial two slots and append an arbitrary suffix. The terms deleting the labelled letter~$e_{i,r}$ are the coefficient of~$z^{-1-m-r}$ in
\[
 D_{ij}(z-\mathsf S)\Psi_i(z)e_{j,s}-A_{ij}(z-\mathsf S)e_{j,s}\Psi_i(z)
\]
acting on the suffix, where~$\mathsf S$ shifts the surviving index~$s$. Indeed, a shift of the deleted index raises the exponent of~$z$ in the residue by one. The Cartan exchange makes this coefficient zero. Interchanging the labels deals with the other slot, including the case~$i=j$. Deletions in the suffix leave the quadratic factor unchanged. Induction on the length of a prefix now applies the recursion and the stability of the ideal under every Cartan mode.

\emph{The negative relations.} In~$f_{j,r}\Psi_i(z)v$, each shift of a removed slot has the effect of increasing~$r$ by one in the residue. The other shifts commute with deletion. Clearing the factor~$\varphi_{ij}(z-\mathsf S)$ for the removed slot proves the last mixed exchange. Commute the reversed quadratic
\[
 D_{ij}(S_1-S_2) f_{j,s}f_{i,r}+A_{ij}(S_1-S_2) f_{i,r}f_{j,s}
\]
past~$e_{\ell,m}$, with~$S_1$ raising~$r$ and~$S_2$ raising~$s$ in both terms. For~$\ell=i$ the contractions with~$f_{i,r}$ cancel by taking~$[z^{-1-r-m}]_\infty$ in the Cartan--lowering exchange, and for~$\ell=j$ the contractions with~$f_{j,s}$ cancel at~$z^{-1-s-m}$. The operator therefore commutes with all raisings and kills~$1$. Thus the negative quadratic holds on the cyclic module, which proves the first assertion.

\emph{Vacuum coefficients.} The functional~$\ell$ vanishes on words with unequal numbers of raising and lowering operators, by the length grading. We prove reversal invariance for balanced words and the assertion about arbitrary highest vectors together. For the latter we also allow words with more lowerings than raisings, in which case we claim that they kill~$\Omega$. Induct lexicographically on the number of root letters, the number of Cartan modes and the number of pairs in which a lowering precedes a raising.

If there are no Cartan modes, replace an adjacent~$fe$ by~$-ef$ plus the contraction from the first mixed relation. The contraction removes two root letters, and the other term removes one inversion. Reversal applies the same rule to the reversed pair, since the contraction is symmetric in the mode indices. An ordered word in the stated range is either empty or ends in a lowering, which proves the initial cases.

Now write the word as a coefficient of~$u\Psi_i(z)v$. Vary the mode indices of all root letters of~$u$, keeping their colours and the suffix~$v$ fixed. Regard the resulting family as an array on which~$S_a$ advances index~$a$ by one. With~$E_0$ and~$F_0$ the raising and lowering slots of~$u$, respectively, write
\[
 A_a=A_{i j_a}(z-S_a),\qquad D_a=D_{i j_a}(z-S_a),\qquad
 P_u=\prod_{a\in E_0}A_a\prod_{a\in F_0}D_a,\qquad
 Q_u=\prod_{a\in E_0}D_a\prod_{a\in F_0}A_a,
\]
where~$j_a$ is the colour of slot~$a$. Moving the current to the left by polynomial exchanges gives
\begin{equation}\label{eq:boundedarray}
 P_u\,u\Psi_i(z)v\Omega=Q_u\,\Psi_i(z)uv\Omega\,.
\end{equation}
The array~$u\Psi_i(z)v\Omega$ is uniformly bounded above in~$z$ because the current acts on the fixed vector~$v\Omega$. By induction the right side is~$Q_u\,\Lambda_i(z)\ell(uv)\Omega$ entrywise. As a polynomial in~$z$, $P_u$ has leading coefficient~$\pm1$. Hence its action on bounded arrays is injective. Indeed, comparison at the largest possible power determines the highest coefficient, and each subsequent coefficient requires only earlier ones and their shifts. Comparing with the constructed module proves the assertion for arbitrary highest vectors, without any freeness assumption on the submodule generated by the highest vector.

For reversal, apply~$\tau$ to the polynomial exchanges underlying~\eqref{eq:boundedarray}, retaining the labels of~$u$ on the reversed slots. In the constructed module we obtain
\[
 P_u\,\ell\big(\tau(v)\Psi_i(z)\tau(u)\big)
   =Q_u\,\ell\big(\tau(v)\tau(u)\Psi_i(z)\big)
   =Q_u\,\Lambda_i(z)\ell(uv)
\]
by induction. The leftmost array before multiplication by~$P_u$ is bounded above uniformly in the varied indices. Indeed, $\tau(u)\Omega$ lies in the span of words of a fixed length, and~\eqref{eq:cartan} gives a common bound for all such words since the colour set is finite. Thus the same uniqueness argument compares this array with~$\ell(u\Psi_i(z)v)$, proving reversal invariance. We have used the uniform bound for the reversed words only in the constructed module.
\end{proof}

The projection to the empty word descends to the quotient since the quadratic ideal has no component of dimension zero. On~$P_{B'}$ the~$B'$-bilinear form
\[
 H_\Lambda:P_{B'}\times P_{B'}\longrightarrow B'\,,\qquad
 H_\Lambda(u,v)=\ell(\tau(u)v)
\]
is symmetric and satisfies~$H_\Lambda(a\cdot u,v)=H_\Lambda(u,\tau(a)\cdot v)$ for every mixed algebra element~$a$. Indeed if~$au\Omega=u'\Omega$ with~$u'$ a linear combination of raising words, then
\[
 H_\Lambda(u',v)=\ell(\tau(v)u')=\ell(\tau(v)au)=\ell(\tau(u)\tau(a)v)\,.
\]
Unequal dimension vectors pair to zero by the grading. For~$B'=B_L$ and the universal tuple, pullback under~$\FF_B\to P_{B_L}$ gives precisely~$H_L$. The universal coefficients are compatible under setting~$b_{i,h}=0$ for~$h>L'$ when passing from~$L$ to~$L'\le L$. Their value in~$\varprojlim_{L\ge0}B_L$ vanishes exactly when every projection vanishes. Every tuple of Laurent highest weights is obtained by evaluation at some level, and the universal tuple at each level is itself allowed over its polynomial extension. Over a field of characteristic zero, scalar evaluations suffice as well, since a nonzero polynomial in finitely many variables cannot vanish on every tuple over an infinite field. Thus~$\mathfrak R_B/\mathcal J_B$ is the right radical on~$P_B$ against these universal vacuum tests. This identifies the reduction in Theorem~\ref{thm:ring} intrinsically.

\subsection{A finite test using the quadratic exchanges}
The same relations admit a finite test using the shuffle product. We adapt the sorting argument of~\cite[Theorem 19.1]{Structure} and~\cite[Theorem 1.5, \S6]{Equiv}. Keeping the factors of both orientations will allow us to sort words without dividing by a polynomial in the weights.

For a colour sequence~$j_1,\ldots,j_n$ start with the word~$e_{j_1,0}\cdots e_{j_n,0}$. Label occurrences of each colour in order. A decoration by the monomial~$\prod_{i,a}x_{i,a}^{m_{i,a}}$ replaces the letter in slot~$(i,a)$ by~$(-1)^{m_{i,a}}e_{i,m_{i,a}}$. Extend linearly. Multiplication of decorations gives an action of~$R_{\dd,B}$ on words of dimension~$\dd$, since a symmetric multiplier is independent of the labels within a colour. The shuffle map intertwines this action with ordinary polynomial multiplication. With~$\mathcal J_B$ as above, put
\begin{equation*}
 F^{\rm sort}_{\dd}=\prod_{i<l}\prod_{a=1}^{d_i}\prod_{b=1}^{d_l}
 A_{il}(x_{l,b}-x_{i,a})\,.
\end{equation*}

\begin{prop}[One multiplier]\label{prop:sort}
For every~$B,Q$ of Theorem~\ref{thm:ring} and every~$\dd$,
\begin{equation*}
 (\mathfrak R_B)_{\dd}=\{v\in(\FF_B)_{\dd}: F^{\rm sort}_{\dd}v\in\mathcal J_B\}\,.
\end{equation*}
\end{prop}

\begin{proof}
For adjacent colours~$l,i$ with~$i<l$, let~$x$ follow~$i$ and~$y$ follow~$l$. The shifts of the letters of colours~$i,l$ act on decorations by~$-x,-y$, respectively. Modulo~$\mathcal J_B$, the exchange is
\begin{equation*}
 A_{il}(y-x)[li]=-A_{li}(x-y)[il]\,,
\end{equation*}
where brackets denote zero modes and arbitrary further decorations are allowed. A decoration in other slots is unaffected. For the two displayed slots, multiplication by~$x^a y^b$ amounts to using the quadratic with the corresponding indices raised by~$a,b$, with the common factor~$(-1)^{a+b}$. Thus one can carry the labels along with the letters as one exchanges adjacent inversions. Each inverted pair crosses exactly once, with the needed factor supplied by~$F^{\rm sort}_{\dd}$. Thus~$F^{\rm sort}_{\dd}v$ reduces to a decorated increasing word, with decoration~$a$.

Let~$G=\prod_i\mathfrak S_{d_i}$ act by permuting labels within each colour. With~$\operatorname{sgn}$ the product of the permutation signs, put~$\operatorname{Alt}(a)=\sum_{\sigma\in G}\operatorname{sgn}(\sigma)\sigma a$. The shuffle of the sorted word is
\begin{equation*}
 \frac{F^{\rm sort}_{\dd}\operatorname{Alt}(a)}{\prod_i\prod_{b<c}(x_{i,c}-x_{i,b})}\,.
\end{equation*}
If~$\Phi_B(v)=0$, this expression vanishes. The polynomial~$F^{\rm sort}_{\dd}$ is a non-zero-divisor, being a product of linear factors that are monic in one of the variables. Hence~$\operatorname{Alt}(a)=0$. For a sorted word, letters of a given colour occur consecutively. Their anticommutation identifies the word decorated by~$\sigma a$ with~$\operatorname{sgn}(\sigma)$ times the word decorated by~$a$, modulo~$\mathcal J_B$. Averaging over~$G$ replaces~$a$ by~$\operatorname{Alt}(a)/|G|=0$ since~$B$ is a~$\Q$-algebra. Conversely, applying~$\Phi_B$ to~$F^{\rm sort}_{\dd}v\in\mathcal J_B$ gives~$F^{\rm sort}_{\dd}\Phi_B(v)=0$, which implies~$\Phi_B(v)=0$. Apply Theorem~\ref{thm:ring}.
\end{proof}

\section{Cuts and stable point modules}\label{sec:cuts}

For a nonzero dimension vector~$\dd\in\N^I$ write~$|\dd|=\sum_i d_i$ and~$\dd^\perp=\{\theta\in(\mathbb R^I)^*:\theta(\dd)=0\}$. A weight~$\theta\in(\mathbb R^I)^*$ defines the slope~$\mu_\theta(\dd)=\theta(\dd)/|\dd|$. For a representation~$N$ put~$\theta(N)=\theta(\dim N)$ and, for~$N\ne0$, $\mu_\theta(N)=\mu_\theta(\dim N)$. It is semistable when~$\mu_\theta(U)\le\mu_\theta(N)$ for every nonzero proper subrepresentation~$U$, and stable when all such inequalities are strict. For modules over a quiver algebra we use submodules in this test.

We need two choices of stability. One identifies a semistable locus with a stack of sheaves on~$S$. The other makes the critical semistable locus empty in each dimension supported at several vertices away from the ray~$\N\rr$. We give the arguments of~\cite[\S\S2, 3, 7]{Structure} in the conventions of~\eqref{eq:tilt}. The key freedom is to change the cut while keeping the Jacobi algebra fixed.

\subsection{The cut algebra}

Write~$P=-K_S$ in divisor notation and~$F(hP)=F\otimes K_S^{-h}$ for~$h\in\Z$. For an arrow~$a$ let~$s(a),t(a)$ be its source and target. The cyclic derivative~$\partial_a$ sends a cycle to the sum of~$vu$ over its occurrences~$uav$. The Jacobi algebra is
\begin{equation*}
 J=\C Q/(\partial_a W\mid a\in Q_1)\,.
\end{equation*}
Differentiating the trace in the entries of each arrow matrix pairs its variation with the corresponding cyclic derivative. Hence the critical scheme of~$\Tr W$ is the representation scheme of~$J$. A cut~$C$ is a set of arrows meeting every cyclic monomial in~$W$ exactly once, with multiplicity. Write~$J=\bigoplus_{h\ge0}J_h$, where~$J_h$ is spanned by the images of paths containing exactly~$h$ cut arrows. This grades the algebra since each cyclic derivative is homogeneous. For the initial cut~$C$ of reverse arrows, $J_0=D$ since~$\partial_cW=R_c$ for~$c\in C$.

In this section we consider finite-dimensional left representations of~$D$ and~$J$. Write~$D\text{-}\mathrm{mod}$ for the former category. For a~$D$-module~$N$ its top is~$N/(\operatorname{rad}D)N$, and the simple at~$i$ is the top of~$De_i$. Give~$E$ the right~$D$-action~$v\cdot f^{\rm op}=f(v)$ for~$f\in\End_S(E)$. The functors~$\Psi$ and~$\Xi$ below go in opposite directions and are inverse equivalences.
\begin{equation}\label{eq:tiltequiv}
 \Psi=\mathrm R\Hom_S(E,-)\colon D^b(\operatorname{Coh}S)\longrightarrow D^b(D\text{-}\mathrm{mod})\,,
 \qquad \Xi=E\otimes_D^{\mathbf L}-\,.
\end{equation}
Indeed~$\Psi$ takes~$E_i$ to~$De_i$ and is fully faithful on their shifts by~\eqref{eq:tilt}, hence on their thick span. The algebra has finite global dimension. In a topological order of~$Q'$ all composition factors of~$(\operatorname{rad}D)e_i$ lie strictly after~$i$, so descending induction resolves every simple by projectives. These projectives therefore generate the target. The formula for~$\Xi$ follows by adjunction.

Give~$D^\vee=\Hom_\C(D,\C)$ its bimodule action~$(b\xi c)(a)=\xi(cab)$ for~$a,b,c\in D$. On~$D^b(D\text{-}\mathrm{mod})$ put~$\mathcal T=\mathrm R\Hom_D(D^\vee,-)[2]$. Duality on finite projectives gives the Serre functor~$D^\vee\otimes_D^{\mathbf L}-$, whose inverse is its right adjoint. By surface Serre duality~$\Xi\mathcal T(N)\simeq(\Xi N)(P)$. In particular
\begin{equation*}
 \Ext_D^q(D^\vee,D)=\Ext_S^{q-2}(E,E(P))\,.
\end{equation*}
We deduce that~$D$ has global dimension two, as in~\cite[Proposition 2.2]{Structure}. Write~$g$ for the global dimension and choose modules~$U,V$ with~$\Ext_D^g(U,V)\ne0$. Embed~$U$ in a sum of copies of~$D^\vee$ and cover~$V$ by a sum of copies of~$D$. The two induced maps on top Ext are surjective since degree~$g+1$ vanishes. Thus~$\Ext_D^g(D^\vee,D)\ne0$ and the preceding identity forces~$g=2$. Indeed the right hand side vanishes in negative Ext degrees because both arguments are bundles, and in positive degrees by~\eqref{eq:tilt}.

For a path from~$i$ to~$j$ set~$[i,j]=De_j\otimes_\C e_iD$. Put
\begin{equation*}
 \mathsf L_0=\bigoplus_i[i,i]\,,\quad
 \mathsf L_1=\bigoplus_{a\in Q'_1}[s(a),t(a)]\,,\quad
 \mathsf L_2=\bigoplus_{c\in C}[t(c),s(c)]\,.
\end{equation*}
Denote the respective generators~$e_j\otimes e_i$ by~$[i]$, $[a]$, $[R_c]$. We use the resolution of~\cite[Lemma 2.1]{Structure}, checking exactness on the vertex simples.

\begin{lemma}[Cut arrows]\label{lem:cutresolution}
The complex
\begin{equation}\label{eq:cutres}
 0\longrightarrow \mathsf L_2\xrightarrow{d_2}\mathsf L_1\xrightarrow{d_1}\mathsf L_0
 \xrightarrow{\mathrm{mult}}D\longrightarrow0
\end{equation}
is a projective bimodule resolution, where for~$R_c=\sum_p b_p p$,
\begin{equation*}
 d_2[R_c]=\sum_p b_p\sum_{p=uav}u[a]v\,,\qquad
 d_1[a]=a[s(a)]-[t(a)]a\,.
\end{equation*}
With~$L=\Ext_D^2(D^\vee,D)$ one has
\begin{equation}\label{eq:cutjac}
 J\simeq T_D L=\bigoplus_{h\ge0}L^{\otimes_D h}\,,\qquad
 H^0\mathcal T(N)\simeq L\otimes_D N
\end{equation}
for every left~$D$-module~$N$, with~$L^{\otimes_D 0}=D$.
\end{lemma}

\begin{proof}
The composite~$d_1d_2$ telescopes to the two endpoint terms of a relation, hence vanishes. Tensor on the right with the simple at~$i$. The arrow map now presents the radical of~$De_i$. Splitting paths at the first arrow traversed identifies its kernel with~$\mathfrak a e_i/\mathfrak a\mathfrak m e_i$. The induced~$d_2$ records precisely this splitting, since only terms with trivial~$v$ survive. The top of this kernel is
\[
 \big(\mathfrak a/(\mathfrak m\mathfrak a+\mathfrak a\mathfrak m)\big)e_i\,.
\]
Minimality says exactly that the induced map on tops is an isomorphism. Thus~$d_2$ surjects onto the kernel by Nakayama's lemma. The kernel is projective by global dimension two. The surjection onto it splits and induces an isomorphism on tops, so the complementary summand vanishes by Nakayama's lemma. This proves exactness after tensoring with each simple. All terms, including~$D$, are projective on the right. Induction on a composition series now gives exactness after tensoring with~$D$ itself.

Tensor~\eqref{eq:cutres} with~$D^\vee$ on the right and apply~$\Hom_D(-,D)$. Each summand~$[i,j]$ becomes~$[j,i]$. In the last cokernel the generator dual to~$[R_c]$ gives~$c$, and~$u[a]v$ contributes~$vcu$ to the relation at~$a$. Thus the cokernel presents~$L$ by the descending arrows and the linear relations~$\partial_aW$ for~$a\in Q'_1$. All remaining Jacobi relations already hold in~$D$. This gives the tensor algebra formula. Replacing the target~$D$ by~$N$ tensors this cokernel with~$N$ because the left projectives are finite.
\end{proof}

\subsection{Rotation}

Number the vertices temporarily from~$1$ to~$n$ so the arrows of~$Q'$ ascend. This order plays no role in the sign~\eqref{eq:sign}. In this paragraph and after each rotation~$C$ consists of the descending arrows.

\begin{lemma}[Rotation of the cut]\label{lem:cutrotation}
Move the last vertex~$k$ to the front and replace~$E_k$ by~$E_k(P)$. The new bundle satisfies~\eqref{eq:tilt}. The ascending arrows and the relations~$\partial_cW$ for the new descending arrows give a minimal directed presentation of its opposite endomorphism algebra. The operation may be repeated, preserving~$Q,W$ and~$\rr$.
\end{lemma}

\begin{proof}
We first compute all graded corners as in~\cite[Lemmas 2.3--2.4]{Structure}. Global dimension two implies that~$\mathcal T$ preserves complexes in degrees~$\le0$. It also preserves degrees~$\le-1$, so applying it to~$\tau_{\le-1}X\to X\to H^0(X)$ and using~\eqref{eq:cutjac} gives~$H^0\mathcal T(X)=L\otimes_D H^0(X)$ whenever~$H^j(X)=0$ for~$j>0$. Applying the iterates to~$De_i$ gives, for~$h\ge0$,
\begin{equation}\label{eq:cutcorners}
 e_jJ_he_i\simeq\Hom_S(E_j,E_i(hP))\,,\qquad
 \Ext^q_S(E_j,E_i(hP))=0\quad(q>0)\,.
\end{equation}
Indeed a homogeneous element of degree~$h$ gives a map~$De_j\to\mathcal T^h(De_i)$. To multiply on the left by an element of~$e_lJ_b e_j$, precompose the~$\mathcal T^b$-translate of this map with~$De_l\to\mathcal T^b(De_j)$. On zeroth cohomology this prepends the corresponding tensor, so multiplication is twisted composition. For~$h<0$ the Hom group vanishes by duality with~$\Ext^2_S(E_i,E_j((-h-1)P))$.

Write~$B_i=E_i^\vee$. These bundles generate by duality. Acyclicity gives~$\End(B_i)=\C$ and~$\Hom(B_j,B_i)=0$ for~$j>i$. All higher Ext groups between them vanish. If~$\mathrm R\Hom(X,B_i)=0$ for~$i<k$, consider the coevaluation
\[
 X\longrightarrow\mathrm R\Hom(X,B_k)^\vee\otimes B_k\,.
\]
Applying~$\mathrm R\Hom(-,B_k)$ gives an isomorphism since~$B_k$ has only scalar endomorphisms in degree zero. The cone thus has no derived maps to any generator, so it vanishes. This puts~$X$ in the thick span of~$B_k$. By Serre duality, if~$\mathrm R\Hom(B_i,Y)=0$ for~$i<k$, the preceding argument applies to the inverse Serre transform of~$Y$. Hence~$Y$ belongs to the thick span of~$B_k(-P)[2]$.

Starting with an arbitrary object~$Y$, replace it successively by the cone of~$\mathrm R\Hom(B_i,Y)\otimes B_i\to Y$ for~$i=k-1,\ldots,1$. Each step kills the derived Hom from~$B_i$ and preserves the vanishings for larger indices already treated. The final cone lies in the span of~$B_k(-P)[2]$. Reading the triangles backwards proves generation by the rotated dual bundles.

Dualizing back, the only new higher Ext groups not covered by nonnegative twists in~\eqref{eq:cutcorners} have source~$E_k(P)$ and target~$E_i$ with~$i\ne k$. They vanish by duality with~$\Ext_S^{2-q}(E_i,E_k)=0$, since~$k$ was last. This proves~\eqref{eq:tilt} for the new bundle.

Moving~$k$ to the front raises the degree of each incoming arrow by one and lowers that of each outgoing arrow by one. Along a path~$i\to j$ these changes telescope to~$h'=h+\ind{j=k}-\ind{i=k}$. Cycles retain their degrees, so the descending arrows still form a cut. Write~$E'_i=E_i(\ind{i=k}P)$ and let~$J'_{h'}$ denote the regraded piece. For~$h'\ge0$ the corner formula gives
\[
 e_j J'_{h'}e_i\simeq\Hom_S(E_j,E_i(hP))
       \simeq\Hom_S(E'_j,E'_i(h'P))\,.
\]
If~$h=-1$, the left side is zero because there is no such path, and the middle group vanishes by the negative-twist calculation. Twisted composition is unchanged. In particular~$D'=J'_0$ is the opposite endomorphism algebra of the rotated bundle. The relations of degree zero come from derivatives with respect to descending arrows, so these present~$D'$ on the ascending quiver. Since all terms of~$W$ have length at least three, these relations leave every arrow independent modulo paths of length at least two. This proves that the quiver is the Gabriel quiver and that the rotated bundle is again basic and directed.

It remains to exclude redundant or zero cut derivatives. By the same Serre functor calculation as before, the degree-one corner formula identifies~$J'_1$ with~$\Ext_{D'}^2((D')^\vee,D')$ as a bimodule. Indeed the two actions correspond to composition with degree-zero maps on the two sides, with the indicated twist. Modulo multiplication on either side by~$\operatorname{rad}D'$, the descending arrows give a basis of~$J'_1$. Any longer path of degree one has an ascending arrow at one end, and the Jacobi relations contain no linear terms.

Now choose an auxiliary minimal relation list for~$D'$. The global dimension argument above applies to the rotated bundle, so we may use the dual complex of Lemma~\ref{lem:cutresolution} for this auxiliary list. Its last differential has image in the sum of the left and right radicals of the last term, since differentiating a relation leaves at least one arrow. Thus the same bimodule quotient has one basis element per minimal relation, with endpoints reversed. The cut derivatives already generate the relation ideal and have exactly the required number at each pair of endpoints. They are therefore minimal. Grouping cyclic terms by their unique descending arrow recovers~$W$.
\end{proof}

\subsection{Bounds from the two extreme cohomology sheaves}

Within this section~$E,D,Q',\Psi,\Xi$ refer to the current order. In particular~$P_x=\Hom_S(E,\C_x)$ here depends on the current bundle, whether or not the point modules are stable. For~$c$ in the current cut use~$R_c=\partial_cW$. Write~$K_0(D)$ and~$K_0(S)$ for the Grothendieck groups of finite-dimensional~$D$-modules and coherent sheaves on~$S$, with~$[F]$ denoting a class and complexes giving alternating sums. Write~$\deg F=P\cdot c_1(F)$ and~$\mu(F)=\deg F/\rk F$ in positive rank. Rank and degree extend by alternating sums to complexes. Transport them along~$\Xi$ to linear forms~$R,\delta:\Z^I\to\Z$, extended to~$\mathbb R^I$, using the simple basis of~$K_0(D)$. Thus
\begin{equation*}
 R(\dim N)=\rk(\Xi N)\,,\qquad \delta(\dim N)=\deg(\Xi N)\,.
\end{equation*}
Both vanish on~$\rr$ since~$\Psi(\C_x)=P_x$ has dimension~$\rr$. The projective classes are another integral basis by the unit triangularity of their dimension vectors. Thus~$[E_i]$ form an integral basis of~$K_0(S)$. Expanding~$[\mathcal O_S]$ in it gives integers~$a_i$ with~$\sum_i a_i r_i=1$. In particular~$\rr$ is primitive.

For a pair of objects let~$\chi(F,G)=\sum_q(-1)^q\dim_\C\Ext^q(F,G)$ be the Euler pairing. Surface Riemann--Roch gives
\begin{equation}\label{eq:cutrr}
 \chi(F,G)-\chi(G,F)=\rk F\deg G-\rk G\deg F\,.
\end{equation}
For~$i<j$, apply this to~$E_j,E_i$. It gives~$r_i r_j(\mu(E_i)-\mu(E_j))=\dim_\C\Hom_S(E_j,E_i)\ge0$. Applying the same comparison across a rotation gives
\begin{equation*}
 l=\mu(E_1)-P^2\le u=\mu(E_n)\,,\qquad
 I_0=\{i:\mu(E_i)=\mu(E_1)\}\,.
\end{equation*}
The~$n$ nonnegative consecutive slope differences including~$u-l$ sum to~$P^2>0$. A rotation replaces the last slope by~$\mu(E_n)+P^2$ at the front, cyclically permuting these differences. We may therefore arrange~$l<u$. All vertices in~$I_0$ are sources of~$Q'$ since no nonzero forward map of dual bundles joins equal slopes.

For a~$D$-module~$N$, write
\begin{equation*}
 F_N=H^{-2}(\Xi N)\,,\qquad G_N=H^0(\Xi N)\,.
\end{equation*}
The endpoint case of the next estimate will be needed even when the point modules are only semistable.

\begin{lemma}[Extreme degrees]\label{lem:cutextremes}
The sheaf~$F_N$ is locally free, $\Psi(F_N[2])$ is a module~$U_N$, and
\begin{equation}\label{eq:cutextremes}
 \deg F_N\le l\rk F_N\,,\qquad \deg G_N\ge u\rk G_N\,.
\end{equation}
Equality in the first bound implies~$e_iU_N=0$ for~$i\notin I_0$.
\end{lemma}

\begin{proof}
We use the curve argument of~\cite[Proposition 3.1]{Structure}. A general curve~$H\in |P|$ is smooth. For~$P^2\ge2$ the base point criterion in~\cite[Theorem 2.3]{DiRocco} applies with~$k=0$ and nef bundle~$2P$ of square at least eight. An obstruction would have to be a nonzero effective divisor~$B$ with~$P\cdot B<1$. For~$P^2=1$, Kodaira vanishing and Riemann--Roch give~$h^0(P)=2$. Every member of this pencil is integral by ampleness. Two members meet in length one, so the pencil is smooth at the base point. Bertini applies away from the base locus in both cases. The sequence of the divisor and~$H^1(S,K_S)=0$ give connectedness, and adjunction gives genus one.

The restriction of~$E_i$ to~$H$ has only scalar endomorphisms, by the restriction sequence and~$\Ext^1_S(E_i,E_i(-P))=0$ from Serre duality. For nonzero vector bundles on~$H$ use curve slope~$\mu_H(B)=\deg_H(B)/\rk B$. The restriction is semistable, meaning that every nonzero subbundle~$B$ has~$\mu_H(B)\le\mu_H(E_i|_H)=\mu(E_i)$. Indeed if a saturated subbundle~$B$ had slope larger than~$\mu(E_i)$, the quotient~$B'$ would have smaller slope. Curve Riemann--Roch gives~$\chi(B',B)>0$, hence a nonzero square-zero endomorphism of the restriction. In particular a subbundle of a direct sum of these restrictions has slope at most the largest slope of the summands, by filtering it with the successive intersections with partial sums. Quotient bundles satisfy the dual lower bound.

A projective resolution represents~$\Xi N$ by sums of the~$E_i$ in degrees~$[-2,0]$. Its bottom kernel~$F_N$ is locally free, being a second syzygy over regular local rings of dimension at most two. Apply~$\Psi$ to the truncation triangle
\begin{equation*}
 F_N[2]\longrightarrow\Xi N\longrightarrow\tau_{\ge-1}\Xi N\longrightarrow F_N[3]\,.
\end{equation*}
Since~$E$ is locally free, $\Psi$ takes the third term to degrees~$\ge-1$. The middle term maps to~$N$ in degree zero. By the long exact sequence the image of the first term has no negative cohomology, and no positive cohomology by the surface dimension. Hence~$U_N=\Ext^2_S(E,F_N)$. The injective~$(e_iD)^\vee$ at~$i$ corresponds by Serre duality to~$E_i(-P)[2]$. Embedding~$U_N$ into a sum of injectives embeds~$F_N$ into a sum of~$E_i(-P)$ after applying~$\Xi$ and taking~$H^{-2}$, since the cokernel has inverse image in degrees~$[-2,0]$.

This last injection remains injective on a general~$H$ by generic rank and local freeness of the source. The curve bound gives the first inequality. If equality holds and~$F_N\ne0$, its restriction is semistable of slope~$l$ by the same bound on all subbundles. A nonzero map~$F_N\to E_i(-P)$ would remain nonzero on a general~$H$, impossible for~$i\notin I_0$ by the strict slope inequality. Duality identifies this Hom space with~$(e_iU_N)^\vee$.

Finally~$G_N$ is a quotient of a sum of~$E_i$. Its torsion subsheaf has nonnegative degree. The torsion-free quotient restricts to~$H$ with its intersection degree, since multiplication by the divisor equation is injective. Removing possible torsion on~$H$ only decreases that degree and leaves a quotient bundle of the restricted sum. This proves the lower bound, including rank zero.
\end{proof}

\subsection{The rank ray}

For~$\dd\ne0$ call~$\theta\in\dd^\perp$ generic there if~$\ker\theta\cap\Z^I=\Q\dd\cap\Z^I$. Such forms are dense, by avoiding countably many proper hyperplanes. Two nonzero dimension vectors~$\aaV,\bbV$ of equal slope for this form are proportional. Indeed~$|\bbV|\aaV-|\aaV|\bbV$ lies in~$\ker\theta$ and has coordinate sum zero.

\begin{lemma}[A common weight]\label{lem:pointweight}
Choose a rotation with~$l<u$. For~$l<\lambda<u$ the weight~$\lambda R-\delta$ makes every point module~$P_x$ stable. There is a generic weight in~$\rr^\perp$ with the same property.
\end{lemma}

\begin{proof}
Take~$0\to U\to P_x\to V\to0$ with both end terms nonzero. Applying~$\Xi$ gives~$F_U=0$ and~$H^{-1}(\Xi U)=F_V$. Thus~$[\Xi U]=[G_U]-[F_V]$. Applying the two estimates in Lemma~\ref{lem:cutextremes} gives, for~$l\le\lambda<u$,
\begin{equation}\label{eq:cutpointineq}
 (\lambda R-\delta)(\dim U)
 \le(\lambda-u)\rk G_U+(l-\lambda)\rk F_V\,.
\end{equation}
For~$\lambda>l$ a zero left side forces~$F_V=0$ and~$G_U$ of rank and degree zero. The latter has finite length by ampleness, and~$\Xi U\simeq G_U$. A composition series of this sheaf has skyscraper factors, each of dimension~$\rr$ under~$\Psi$. This contradicts~$0\ne U\subsetneq P_x$. All inequalities remain strict on a neighbourhood in~$\rr^\perp$ because there are only finitely many subvectors of~$\rr$.
\end{proof}

We next prove a test for stable factors that also applies to nongeneric weights, following~\cite[Proposition 3.2 and Lemma 7.2]{Structure}. By~\eqref{eq:cutjac} a~$J$-module is a pair~$(N,\alpha)$ with~$\alpha\colon L\otimes_D N\to N$ a~$D$-map. A morphism~$(N,\alpha)\to(N',\alpha')$ is a~$D$-map~$f:N\to N'$ with~$f\alpha=\alpha'(1\otimes f)$. A trivialization of~$K_S^{-1}|_x$ gives~$\mathcal T(P_x)\simeq P_x$, hence an isomorphism~$\epsilon_x\colon L\otimes_D P_x\to P_x$. Put~$P_{x,\nu}=(P_x,\nu\epsilon_x)$ for~$\nu\in\C$.

\begin{lemma}[Detection by points]\label{lem:cutdetect}
Let~$\theta\in\rr^\perp$ stabilize all~$P_x$ over~$D$. Every semistable~$J$-module~$(N,\alpha)$ of slope zero with~$R(\dim N)\ge0$ has a filtration with factors~$P_{x,\nu}$, with~$x\in S$ and~$\nu\in\C$ allowed to vary.
\end{lemma}

\begin{proof}
First, any nonzero space of~$D$-maps between~$P_x$ and~$N$ yields a nonzero~$J$-map in the same direction for some~$\nu$. For maps into~$N$ take an eigenvector of~$f\mapsto\alpha(1\otimes f)\epsilon_x^{-1}$. For maps out of~$N$ use the isomorphism
\begin{equation}\label{eq:cutpointmap}
 \Hom_D(N,P_x)\longrightarrow\Hom_D(L\otimes_D N,P_x)\,,\qquad
 f\longmapsto\epsilon_x(1\otimes f)\,.
\end{equation}
Indeed apply the equivalence~$\mathcal T$ to both arguments, then truncate the source to degree zero since it lies in degrees~$\le0$ and the target is a module. Compose~$f\mapsto f\alpha$ with the inverse of~\eqref{eq:cutpointmap} and take an eigenvector. In each direction the eigenvalue is the required~$\nu$.

Suppose~$(N,\alpha)$ is stable of slope zero and nonnegative rank. If both Hom spaces vanished for every~$x$, duality would kill~$\Ext^2_D(P_x,N)$ as well. Since~$\chi(P_x,N)=R(\dim N)\ge0$ by Riemann--Roch, the first Ext would vanish too. There are no higher groups. Serre duality would then give~$\mathrm R\Hom_S(\Xi N,\C_x)=0$ for all~$x$. These are the dual derived fibres of a perfect complex, contradicting Nakayama's lemma. Thus there is a nonzero map to or from some~$P_{x,\nu}$. These modules are stable since their submodules are~$D$-submodules. The map is an isomorphism, as its image is both a quotient and a submodule of stable objects of the same slope.

For a strictly semistable object of slope zero choose a proper nonzero submodule of weight zero. Both it and the quotient are semistable, by taking inverse images of submodules in the quotient. Induction on dimension gives a stable filtration. Each stable factor of nonnegative rank has just been shown to have rank zero. The total rank excludes negative-rank factors.
\end{proof}

For~$m\in\N$ write~$\operatorname{Coh}_m(S)$ for the stack of coherent sheaves flat over the base with geometric fibres of length~$m$ on~$S$. In particular~$\operatorname{Coh}_0(S)=\mathrm{pt}$. Denote by~$\mathfrak M^{\theta\text{-}\mathrm{ss}}_{\dd}(D)$ the stack of~$D$-module families with locally free vertex spaces of ranks~$d_i$ and semistable geometric fibres. In both stacks the arrows over a fixed base are isomorphisms of families.

\begin{prop}[Restriction on the rank ray]\label{prop:raystack}
Fix a generic~$\theta\in\rr^\perp$ stabilizing every~$P_x$. For~$m\ge1$ a~$J$-module of dimension~$m\rr$ is semistable exactly when its restriction to~$D$ is semistable. The stable~$J$-modules of slope zero are the~$P_{x,\nu}$. There are isomorphisms of stacks compatible with short exact sequences,
\begin{equation}\label{eq:cutstacks}
 \mathfrak M^{\theta\text{-}\mathrm{ss}}_{m\rr}(D)\simeq\operatorname{Coh}_m(S)\,.
\end{equation}
\end{prop}

\begin{proof}
By genericity and primitivity every slope-zero dimension is on~$\N\rr$, hence has rank zero. Apply Lemma~\ref{lem:cutdetect} and restrict the filtration. An extension of semistable modules of slope zero is semistable by intersecting a submodule with the first term and projecting to the last. The converse follows since every~$J$-submodule is a~$D$-submodule. Giving a~$D$-module zero cut action shows that its stable factors at slope zero are exactly the~$P_x$. Under~\eqref{eq:tiltequiv} their extension closure corresponds to the extension closure of the skyscraper sheaves, since extensions are triangles and both hearts are extension closed. Length~$m$ gives dimension~$m\rr$.

For a locally Noetherian base~$B$ let~$p,q$ project~$S\times B$ to~$S,B$, respectively. Given a module family~$N$, take the complex
\begin{equation*}
 p^*E\otimes_D \mathsf L_\bullet\otimes_D q^*N\,,
\end{equation*}
with~$\mathsf L_i$ in degree~$-i$. Its terms are vector bundles, and restriction to each geometric fibre computes~$\Xi$ by~\eqref{eq:cutres}. The fibre complexes are therefore exact in negative degrees. The local flatness criterion~\cite[Tag 00MI]{StacksFlat}, applied at each point over the local ring of~$B$, gives exactness in negative degrees and a~$B$-flat cokernel in degree zero. This construction commutes with base change, since the cokernel and all terms are flat over~$B$.

Conversely, the support of a flat family~$\mathcal A$ of length~$m$ is proper with finite fibres over~$B$, hence finite. Thus~$q_*(p^*E_i^\vee\otimes\mathcal A)$ is finite and flat over~$B$, locally free of rank~$mr_i$, and commutes with base change. Precomposition supplies the module action. The degree-zero cokernel above is the ordinary tensor product~$p^*E\otimes_D q^*N$, by right exactness. The unit and evaluation maps of this tensor--Hom adjunction therefore commute with base change. They are isomorphisms on fibres by~\eqref{eq:tiltequiv}, hence globally by flatness and Nakayama's lemma. Both constructions preserve short exact sequences by vanishing of the other cohomology groups.

These base-change identifications give descent on finite type atlases. On the module side one chooses vertex frames. On the sheaf side a frame of~$q_*\mathcal A$ gives a quotient~$\mathcal O_{S\times B}^m\to\mathcal A$, since evaluation is surjective on finite support. Such framed families form the open of~$\operatorname{Quot}_S(\mathcal O_S^m,m)$, the scheme of length~$m$ quotients, where the induced map~$\mathcal O_B^m\to q_*\mathcal A$ is invertible. Thus the two constructions and the inverse isomorphisms extend from the universal families to the stacks.
\end{proof}

In length one this identifies the stack with~$S\times B\C^\times$. Indeed~$q_*\mathcal A$ is a line bundle. The algebra of its finite scheme-theoretic support acts faithfully on this line, hence equals~$\mathcal O_B$, so the support is the graph of a map to~$S$. Conversely pushing a line forward along a graph gives the family. The scalar automorphisms are precisely the simultaneous vertex scalars. An arrow action as in~\eqref{eq:weights} preserves the cut equations and submodule dimensions. Passing to the sheaf of isomorphism classes in length one gives the algebraic action on~$S$ specified by~$P_{\tau x}\simeq\tau P_x$.

\begin{cor}[Simple modules]\label{cor:cutsimple}
In the presentation of Proposition~\ref{prop:raystack}, the simple~$J$-modules of dimension~$\rr$ are exactly the~$P_{x,\nu}$ with~$\nu\ne0$.
\end{cor}

\begin{proof}
Every simple is stable. With zero cut action any sink of~$Q'$ supports a proper nonzero submodule since~$|I|\ge2$. For~$\nu\ne0$ choose a nonzero vector at~$j$, equivalently a nonzero functional~$E_j|_x\to\C$. It determines a map~$De_j\to P_x$. Apply~$\mathcal T^h$, take~$H^0$ and then act by the iterated cut action. The image lies in the submodule generated by the vector, by~\eqref{eq:cutjac}. At~$i$ this map evaluates sections of~$E_i^\vee\otimes E_j(hP)$ at~$x$, contracts against the functional and identifies the twist using the chosen trivialization multiplied by~$\nu^h$. For large~$h$ these bundles are globally generated by ampleness. Hence the images fill every~$E_i^\vee|_x$, proving simplicity as in~\cite[proof of Lemma 5.4]{Structure}.
\end{proof}

\subsection{Empty semistable loci}

For each~$\dd$ let~$\vartheta_{\dd}$ be the weight with entries~$\sum_j(a_{ji}-a_{ij})d_j$, where~$a_{ij}$ counts all arrows of~$Q$ from~$i$ to~$j$. The weight is independent of the cut. To relate it to the chosen presentation, let~$\chi_D$ be the Euler pairing on~$K_0(D)=\Z^I$ transported by~$\Xi$. For~$\mathbf v,\dd\in\N^I$, tensoring~\eqref{eq:cutres} with the first module and applying Hom into the second gives
\begin{equation*}
 \chi_D(\mathbf v,\dd)=
 \sum_i v_i d_i-\sum_{a\in Q'_1}v_{s(a)}d_{t(a)}
 +\sum_{c\in C}v_{t(c)}d_{s(c)}\,.
\end{equation*}
Antisymmetrizing and using~\eqref{eq:cutrr} gives
\begin{equation}\label{eq:cutattractor}
 \vartheta_{\dd}(\mathbf v)=R(\mathbf v)\delta(\dd)-\delta(\mathbf v)R(\dd)\,.
\end{equation}
In particular the weight vanishes on~$\dd$ and~$\rr$.

\begin{prop}[Emptiness away from the rank ray]\label{prop:offray}
Suppose~$\dd\in\N^I\setminus\Q\rr$ has at least two positive entries. Arbitrarily close to~$\vartheta_{\dd}$ in~$\dd^\perp$ there is a generic weight for which no~$J$-module of dimension~$\dd$ is semistable.
\end{prop}

\begin{proof}
It suffices to find weights arbitrarily close with the stated emptiness property. Emptiness is open in~$\dd^\perp$, since preserving the strict signs on the finite set of integral subvectors of~$\dd$ preserves each destabilizing inequality. We follow~\cite[Theorem 7.1, \S\S7.1--7.3]{Structure}. The endpoint of the slope interval requires a separate perturbation.

Write~$\theta=\vartheta_{\dd}$. If~$\theta=0$, choose a cut with~$l<u$. The forms~$R,\delta$ are independent by evaluating on~$\mathcal O_S$ and~$\mathcal O_S(P)$, so~\eqref{eq:cutattractor} gives~$R(\dd)=\delta(\dd)=0$. A weight~$\lambda R-\delta$ with~$l<\lambda<u$ lies in~$\dd^\perp$. By Lemmas~\ref{lem:pointweight} and~\ref{lem:cutdetect}, a semistable module of dimension~$\dd$ would force~$\dd$ to be a multiple of~$\rr$. Positive rescaling brings this weight arbitrarily close to zero.

Suppose~$\theta\ne0$. Its coordinates take both signs since~$\theta(\rr)=0$. Rotate so that~$\theta_n<0\le\theta_1$. Over~$D$ the first simple is injective and the last projective, corresponding to~$E_1(-P)[2]$ and~$E_n$. Thus
\begin{equation*}
 0\le\theta_1/r_1=\delta(\dd)-lR(\dd)\,,\qquad
 0>\theta_n/r_n=\delta(\dd)-uR(\dd)\,.
\end{equation*}
As~$l\le u$, this forces~$R(\dd)>0$ and~$l<u$. Write~$\lambda=\delta(\dd)/R(\dd)\in[l,u)$, so~$\theta=R(\dd)(\lambda R-\delta)$. If~$\lambda>l$, then~$\theta$ stabilizes the point modules by Lemma~\ref{lem:pointweight}. Lemma~\ref{lem:cutdetect} would force any semistable module of dimension~$\dd$ to have rank zero, contrary to~$R(\dd)>0$. It remains to treat~$\lambda=l$.

Put~$b(\mathbf v)=\sum_{i\notin I_0}v_i$. If~$b(\dd)=0$, no arrow joins the supported vertices, since no path between distinct sources could give a cut relation. Every module splits into vertex simples and a generic weight in~$\dd^\perp$ is positive on at least one summand. Suppose then that~$b(\dd)>0$. For small~$\varepsilon>0$ take
\begin{equation*}
 \rho=R-\frac{R(\dd)}{b(\dd)}b\,,\qquad \tau=\theta+\varepsilon\rho\in\dd^\perp\,.
\end{equation*}
For each~$i\in I_0$ the simple is injective, so~$\rho(\ee_i)=r_i$ and~$\theta_i=r_iR(\dd)(\lambda-l)\ge0$. Also~$\rho(\rr)<0$, since~$b(\dd)>0$ and every~$r_i>0$. We claim
\begin{equation}\label{eq:cutperturb}
 \tau_i>0\quad(i\in I_0)\,,\qquad
 \tau(U)<0\quad(0\ne U\subseteq P_x,\ x\in S)
\end{equation}
for all~$D$-submodules, including~$P_x$ itself. For a proper submodule~$U$ with quotient~$V$, inequality~\eqref{eq:cutpointineq} gives~$\theta(U)\le0$. Equality requires~$G_U$ to have rank and degree zero and~$\deg F_V=l\rk F_V$. Thus~$G_U$ has finite length~$m$ and~$U_V=\Psi(F_V[2])$ is supported on~$I_0$ by Lemma~\ref{lem:cutextremes}. In the Grothendieck group
\begin{equation*}
 \dim U=m\rr-\dim U_V\,,
\end{equation*}
since~$F_V$ occurs in degree~$-1$ of~$\Xi U$. The nonzero dimension vector on the left forces~$m>0$, giving
\[
 \rho(U)=m\rho(\rr)-\sum_{i\in I_0}r_i\dim_\C e_iU_V<0\,.
\]
Choose~$\varepsilon$ so that all strict signs of~$\theta$ on subvectors of~$\rr$ and of~$\dd$ persist. This proves~\eqref{eq:cutperturb} uniformly.

Assume a~$\tau$-semistable~$(N,\alpha)$ of dimension~$\dd$ exists. It is also~$\theta$-semistable. A nonzero~$D$-map~$N\to P_x$ would give a nonzero~$J$-map to some~$P_{x,\nu}$ by~\eqref{eq:cutpointmap} and its eigenvector argument. Its image would have negative~$\tau$-weight, which is impossible for a quotient. Truncation identifies~$\Hom_D(N,P_x)$ with~$\Hom_S(G_N,\C_x)$, so~$G_N=0$. Now~$0<R(\dd)=\rk F_N-\rk H^{-1}(\Xi N)$, so~$F_N\ne0$.

The bottom truncation induces a map~$\beta\colon U_N\to N$ whose image is a~$J$-submodule. Indeed~$\alpha$ is equivalently a morphism~$\mathcal T(N)\to N$ by truncation, hence a morphism~$(\Xi N)(P)\to\Xi N$. Since the twist is exact, it induces a morphism~$F_N(P)[2]\to F_N[2]$ compatible with the bottom truncation maps. Applying~$H^0\Psi$ yields an action~$L\otimes_D U_N\to U_N$ making~$\beta$ a~$J$-map by~\eqref{eq:cutjac}.

Write~$K=\ker\beta$, $I'=\im\beta$, $\bar N=N/I'$ and~$B'=H^{-1}(\Xi N)$. Since~$G_N=0$, the cone of~$\beta$ is~$(\Psi B')[1]$. Truncating this cone and shifting gives the triangle
\begin{equation*}
 K\longrightarrow\Psi B'\longrightarrow\bar N[-1]\longrightarrow K[1]\,.
\end{equation*}
After applying~$\Xi$, the groups on either side of~$H^j(\Xi K)$ are~$H^{j-2}(\Xi\bar N)$ and~$H^j(B')$. Both vanish for~$j<0$. Hence~$\Xi K=G_K$ in degree zero, which excludes~$I'=0$ because~$\Xi U_N=F_N[2]\ne0$. By~\eqref{eq:cutextremes} and semistability,
\begin{equation*}
 \theta(K)\le0\,,\qquad
 0\ge\theta(I')=\theta(U_N)-\theta(K)
 \ge R(\dd)(\lambda\rk F_N-\deg F_N)\ge0\,.
\end{equation*}
Thus~$\deg F_N=l\rk F_N$. Lemma~\ref{lem:cutextremes} puts~$U_N$, and thus its nonzero image~$I'$, on~$I_0$. Now~\eqref{eq:cutperturb} gives~$\tau(I')>0$, the desired contradiction.
\end{proof}

\section{The critical product and the polynomial map}\label{sec:compare}

Our first goal is a multiplicative map from the critical Hall algebra to the shuffle algebra. We adapt~\cite[\S\S4, 11]{Structure} and~\cite[\S2]{Equiv}. An Euler class will allow us to test multiplication using only flags with a single vertex on one diagonal block. We will cancel that class in the polynomial target, leaving the question of injectivity for later.

\subsection{Flags with one torus parameter}
Recall the flag correspondence of Section~\ref{sec:intro}, with the subobject first. We use the vanishing-cycle operations of~\cite[\S\S2.5, 3.1--3.2]{D}. In each dimension the trace is linear along the cut coordinates, so its derivative in those directions forces the critical value to be zero.

First take exterior products for two independent copies of~$T$. To identify their parameters, choose a free open~$U$ in an~$N$-dimensional representation of~$T$, with complement of sufficiently high codimension for the degrees under consideration. Put~$B_U=U/T$. The diagonal of~$B_U$ has complex codimension~$d_U=N-\dim T$. Locally over the base the spaces, functions and coefficient complexes are products with the base. Thus on these complexes the exceptional pullback along the diagonal is ordinary pullback shifted by~$-2d_U$. Complex orientation gives the corresponding Gysin map on homology. The same local description applies to restriction to a fibre. The construction is independent of the approximation in the stable range. Indeed, two choices can be compared on $(U\times U')/T$ for a second free open~$U'$, using the diagonal action. Over either base this is a vector bundle with a subset of high codimension removed. The Thom identifications commute with the diagonal Gysin maps by the product rule for complex orientations.

For the two pulled-back trace functions~$f_1,f_2$ the inclusion
\[
 \{\Re f_1\le0\}\cap\{\Re f_2\le0\}
       \subseteq\{\Re(f_1+f_2)\le0\}
\]
induces the Thom--Sebastiani map on the zero fibres~\cite[(32)--(33)]{D}. This map is global and is an isomorphism in each local trivialization. The critical-value condition lets us use it on the whole product. On dual compact supports we use the dual of its inverse. Both iterations for three factors use the same inclusion of supports. Compatibility with cut reduction follows from~\cite[Proposition A.8]{D}. The two pullbacks of a class from~$BT$ agree on the diagonal, so the projection formula makes~$\boxtimes_{BT}$ balanced over~$A$.

Put~$h(\aaV,\bbV)=\sum_{\alpha:i\to l}a_i b_l$ and~$g(\aaV,\bbV)=\sum_i a_i b_i$. In bases adapted to the flag the arrow matrices are upper triangular in blocks. The free upper blocks map the quotient spaces to the subspaces, and their dimension is~$h(\bbV,\aaV)$. Changing the splitting acts through a unipotent group of dimension~$g(\aaV,\bbV)$. Thus~$p$ is smooth of relative stack dimension~$h(\bbV,\aaV)-g(\aaV,\bbV)$. The trace is the sum of the diagonal traces. After smooth base change for vanishing cycles, pullback on dual compact supports is dual to fibre integration. The other projection~$q$ is proper because the incidence conditions are closed in the product with the projective flag variety. For~$f=W_{\dd}$ its pushforward is dual to the compactly supported map induced by
\[
 \phi_f\longrightarrow Rq_*q^*\phi_f\longrightarrow Rq_!\phi_{f\circ q}\,.
\]
Here~$Rq_*=Rq_!$ by properness, and the second arrow uses the natural comparison for nearby cycles. To check associativity, pull the proper map for the inner flag back along the smooth projection to the two diagonal blocks of the outer flag. Proper base change replaces the two flags by a nested pair~$U_1\subset U_2\subset V'$. In either order the smooth map records~$(U_1,U_2/U_1,V'/U_2)$ and the proper map forgets both subspaces. The comparison for nearby cycles is functorial and commutes with smooth base change, so the two operations agree. These arguments also give compatibility with passage to a fibre of the torus base.

In the compactly supported indices of Section~\ref{sec:intro}, inputs of indices~$m_1,m_2$ give output index
\[
 m_1+m_2+2\dim T+2h(\bbV,\aaV)-2g(\aaV,\bbV)\,.
\]
Indeed the approximation adds~$2N$ on each input, the diagonal subtracts~$2d_U$, and returning to the stack subtracts~$2N$. The remaining shift is twice the relative dimension of~$p$. With a zero block the flag is unique, and intersection with the fundamental class of~$BT$ acts as the identity. Its index~$-2\dim T$ cancels the shared-base contribution.

Let~$\mathcal W_i$ be the rank~$d_i$ bundle on~$\mathcal M_{\dd}$ induced by the standard representation at~$i$. Write~$x_{i,a}$ for its formal Chern roots, so that~$c(\mathcal W_i)=\prod_{a=1}^{d_i}(1+x_{i,a})$ for the total Chern class~$c$. The ring~$R_{\dd,A}=H^*(B(G_{\dd}\times T),\Q)$ acts by capping with the corresponding symmetric polynomials in these roots and the torus parameters. For~$f\in R_{\dd,A}$ write~$f(X\sqcup Y)=\sum_\nu f'_\nu(X)f''_\nu(Y)$ in~$R_{\aaV,A}\otimes_A R_{\bbV,A}$, using the union by colour on the two diagonal blocks. For~$u\in\HH_{\aaV}$ and~$v\in\HH_{\bbV}$, the flag exact sequences and projection formula give
\begin{equation}\label{eq:coeff}
 f(u*v)=\sum_\nu(f'_\nu u)*(f''_\nu v)\,.
\end{equation}
In particular the span of vertex products is a module over the full coefficient ring in each dimension. For zero potential the Thom isomorphism identifies the Hall component with the coefficient ring. The inclusion of the flag-preserving matrices contributes the Euler class of the forbidden blocks. On an arrow~$i\to l$ the forbidden block maps the first subspace at~$i$ to the second quotient at~$l$, with Euler factors~$y-x+w_\alpha$. Restrict to the diagonal torus of~$G_{\dd}$ and invert same-colour root differences. Each coordinate flag contributes the reciprocal of its tangent Euler class, whose factors are~$y-x$ within each colour. The sum is~\eqref{eq:shuffle}, as in~\cite[\S2.4, Theorem 2]{KS}. The restriction to the labelled root ring and its localization are injective. Thus the formula holds in~$R_{\dd,A}$ by the polynomiality proved in Section~\ref{sec:lower}.

\subsection{Reduction and the Euler class}

Fix a cut~$C$ as in Section~\ref{sec:cuts}. Decompose~$Y_{\dd}=X_{\dd}\oplus F_{\dd}$ into the direct sums for arrows outside and inside~$C$, respectively. Put~$c_{\dd}=\dim F_{\dd}$. From here on~$R$ denotes the relation map in the current dimension, replacing its use for rank in Section~\ref{sec:cuts}. For~$x\in X_{\dd}$ and~$y\in F_{\dd}$ put
\[
 R:X_{\dd}\longrightarrow F_{\dd}^\vee\,,\qquad
 R(x)=\big((\partial_cW)(x)\big)_{c\in C}\,,\qquad
 Z_{\dd}=R^{-1}(0)\,.
\]
The last expression denotes the scheme-theoretic zero locus. The duality is the trace pairing, so~$W_{\dd}(x,y)=\langle R(x),y\rangle=\sum_{c\in C}\Tr(y_c(\partial_cW)(x))$. Equation~\eqref{eq:weights} makes the pairing invariant and~$R$ equivariant.

We distinguish the stack and variety indices of Borel--Moore homology. For a linear algebraic group~$G$ of complex dimension~$g_G$ acting on a variety~$Z$, let~$U$ be a free open in a~$b$-dimensional representation of~$G$. Put~$Z_U=(Z\times U)/G$. For fixed indices and sufficiently large codimension of the complement, the conventions over~$\Q$, suppressing Tate twists, are
\begin{align*}
 H_k^{\BM}([Z/G])&=H_c^k([Z/G],\Q)^\vee
        \simeq H_{k+2b}^{\BM}(Z_U)\,,\\
 H_j^{\BM,G}(Z)&=H_{j-2g_G}^{\BM}([Z/G])
        \simeq H_{j+2(b-g_G)}^{\BM}(Z_U)\,.
\end{align*}
The first shift is twice the rank of the vector bundle over the quotient stack before deleting the complement. The second convention places the fundamental class of a pure~$d$-dimensional variety in degree~$2d$, with vanishing above that degree. For instance, if~$Z$ is a point, $G=\C^\times$ and~$U=\C^b\setminus\{0\}$ with scalar action, the variety index~$j=0$ corresponds to stack index~$-2$ and to degree~$2b-2$ on~$\mathbb P^{b-1}$.

Now let~$G=G_{\dd}\times T$. For an invariant closed~$N\subset W_{\dd}^{-1}(0)$ define
\[
 \eta_N:H_j^{\BM,G}(N)\longrightarrow
 H_c^{j-2g_G}(\mathcal M_{\dd},\phi_{W_{\dd}})^\vee
\]
by dualizing the compactly supported map induced by
\[
 \phi_{W_{\dd}}\longrightarrow\Q_{W_{\dd}^{-1}(0)}
 \longrightarrow\Q_N
\]
with closed direct images understood. Nested closed subsets give compatible maps by proper pushforward.

Dilation of~$F_{\dd}$ gives the cut function weight one. Under projection to~$X_{\dd}$ the preceding sheaf map for~$N=Z_{\dd}\times F_{\dd}$ becomes an isomorphism after compactly supported direct image by dimensional reduction~\cite[Theorem A.1, Corollary A.9 and Theorem A.11]{D}. Indeed the base is the full noncut space, the coefficients of the linear function vanish precisely on~$Z_{\dd}$, and the group acts by bundle maps preserving the function. The construction applies on free approximations and commutes with restriction to opens of the base. In particular~$\rho=\eta_{Z_{\dd}\times F_{\dd}}$ is invertible. Let~$\pi_F:Z_{\dd}\times F_{\dd}\to Z_{\dd}$ be projection and~$i_Z:Z_{\dd}\hookrightarrow X_{\dd}$ the inclusion. Define~$\operatorname{red}_C:\HH_{\dd}\to H_*^{\BM,G}(Z_{\dd})$ and~$\lambda_{\dd}:\HH_{\dd}\to R_{\dd,A}$ by
\begin{equation}\label{eq:red}
 \operatorname{red}_C=(\pi_F^*)^{-1}\rho^{-1}\,,\qquad
 \lambda_{\dd}=({-}\cap[X_{\dd}])^{-1}(i_Z)_*\operatorname{red}_C\,.
\end{equation}
All these maps are~$R_{\dd,A}$-linear by the projection formula. The square obtained by pulling~$i_Z$ back along~$Y_{\dd}\to X_{\dd}$ is Cartesian. Smooth base change therefore gives the equivalent description of~$\lambda_{\dd}$ by pushing~$\rho^{-1}$ to~$Y_{\dd}$ and removing the Thom class. An input of index~$m$ gives homology degree~$m+2\dim G-2c_{\dd}$ after reduction, hence polynomial degree~$\dim Y_{\dd}-\dim G-m/2$ in the target, assigning degree one to roots and characters. For a product, the dimension of the arrow space gains the cross terms~$h(\aaV,\bbV)+h(\bbV,\aaV)$, while the group dimension gains~$2g(\aaV,\bbV)-\dim T$. Substitution of the output index above gives the net change~$h(\aaV,\bbV)-g(\aaV,\bbV)$ in polynomial degree. A superscript~$0$ on~$\HH$, $\operatorname{red}_C$ or~$\lambda$ means that we omit the arrow torus~$T$, retaining the gauge group~$G_{\dd}$ and the potential~$W$. We call this the ordinary comparison.

\begin{prop}\label{prop:comparison}
The map~$\lambda=\bigoplus_{\dd}\lambda_{\dd}$ is independent of the cut and carries~$*$ to~$\star$. For
\[
 E_{\dd}^{\rm ar}=\prod_{\alpha:i\to l}\prod_{a=1}^{d_i}\prod_{b=1}^{d_l}
 (x_{l,b}-x_{i,a}+w_\alpha)
\]
the submodule~$E_{\dd}^{\rm ar}\HH_{\dd}$ lies in the span of vertex products.
\end{prop}

\begin{proof}
For any invariant closed~$N\subset W_{\dd}^{-1}(0)$ write~$j_N:N\hookrightarrow Y_{\dd}$. We claim that
\[
 \lambda_{\dd}\eta_N=({-}\cap[Y_{\dd}])^{-1}(j_N)_*\,.
\]
At the origin the assertion follows by factoring through~$Z_{\dd}\times F_{\dd}$, since all relations vanish at zero. On~$N\setminus\{0\}$ the position vector is an equivariant nowhere vanishing section of the trivial bundle with fibre~$Y_{\dd}$. Its Euler class~$E_{\dd}^{\rm ar}$ therefore kills the homology of this open. By the closed--open exact sequence every class multiplied by~$E_{\dd}^{\rm ar}$ comes from the origin, or is zero if~$N$ misses the origin. The two coefficient-linear maps consequently agree after this multiplication. Since there are no loops, each Euler factor is a nonzero polynomial in the labelled roots. The target~$R_{\dd,A}$ is a domain, so cancellation proves the claim. Taking~$N$ to be the reduction locus times the cut space for a second cut gives independence because its~$\eta_N$ is invertible.

For~$\dd=0$ the assertions follow from the unit convention. Taking~$N=Z_{\dd}\times F_{\dd}$ in positive dimension also shows that~$E_{\dd}^{\rm ar}\HH_{\dd}$ comes from the origin. To represent those classes, order the occupied vertices and form the flag adding one entire vertex space at a time. The flag is unique, and the invariant representations form the linear subspace~$L$ with all forward arrows zero. Every cycle on occupied vertices contains a forward arrow. The corresponding product of whole-vertex fundamental classes is~$\eta_L[L]$, as can be seen by adding the blocks successively. At each step the new block has zero potential, smooth pullback adds the free arrow coordinates and proper pushforward composes the restriction maps defining~$\eta$. The zero section of~$L$ has class~$e_G(L)\cap[L]$, where~$e_G(L)$ is the equivariant top Chern class. Thus~$\eta_{\{0\}}[\{0\}]$ is a coefficient multiple of that word. All coefficients can be put on the inputs by~\eqref{eq:coeff}. At a single vertex~$i$ of size~$l\ge1$, write~$x_b=x_{i,b}$. Products with inputs~$x^{m_a}$, $0\le m_1<\cdots<m_l$, give the alternants~$\det(x_b^{m_a})_{a,b=1}^l/\prod_{a<b}(x_b-x_a)$. They span since multiplication by the Vandermonde turns any symmetric polynomial into an alternating polynomial. This proves the span assertion.

Suppose first that the left input has dimension~$\aaV=\ee_i$. View~$u$ as a Borel--Moore class on~$\mathcal M_{\aaV}$, since the arrow space is zero. Write~$v=\eta_{N_{\bbV}}(z)$ with~$N_{\bbV}=Z_{\bbV}\times F_{\bbV}$. Let~$D_0$ be the closed substack of flags whose right block lies in~$N_{\bbV}$. Its proper image has the form~$[N/G]$ with~$N\subset Y_{\dd}$ closed and invariant. In fact~$N\subset W_{\dd}^{-1}(0)$ since the trace on the flag stack comes entirely from the right block. Restricting~$p,q$ gives
\[
 \mathcal M_{\aaV}\times_{BT}[N_{\bbV}/(G_{\bbV}\times T)]
 \xleftarrow{\ p_0\ }D_0\xrightarrow{\ q_0\ } [N/G]\,.
\]
We claim that
\[
 u*v=\eta_N\left((q_0)_*p_0^*(u\boxtimes_{BT}z)\right)\,,
\]
where the operations inside parentheses are Borel--Moore operations on the indicated quotient stacks. Here we use stack indices throughout, reindexing~$z$ and the argument of~$\eta_N$ by the convention above. Indeed Thom--Sebastiani with the zero function is exterior product with the constant sheaf, and smooth base change pulls the restriction defining~$\eta_{N_{\bbV}}$ back to~$D_0$. For the proper step, the composite from~$\phi_{W_{\dd}}$ to~$Rq_!\Q_{D_0}$ factors through~$\Q_{[N/G]}$ by naturality of the map from vanishing cycles to the constant sheaf on the zero fibre. Dualizing gives the displayed pushforward. Applying the claim and using smooth base change for the inclusion of the right support now gives the ordinary flag product of~$\lambda_{\aaV}u$ and~$\lambda_{\bbV}v$. Associativity extends the formula to every left input in the vertex span.

Finally, split the roots of~$\dd=\aaV+\bbV$ into the two blocks. The product of all off-diagonal Euler factors is symmetric in the roots of each colour within each block. Expand it as~$\sum_\nu p_\nu(X)q_\nu(Y)$ over~$A$. The remaining factors are exactly~$E^{\rm ar}_{\aaV}(X)E^{\rm ar}_{\bbV}(Y)$. By~\eqref{eq:coeff},
\[
 E^{\rm ar}_{\dd}(u*v)=
 \sum_\nu (p_\nu E^{\rm ar}_{\aaV}u)*(q_\nu E^{\rm ar}_{\bbV}v)\,.
\]
Every left input on the right belongs to the vertex span. Apply~$\lambda$ and use the same coefficient identity for the ordinary flag product. The result is~$E^{\rm ar}_{\dd}(\lambda_{\aaV}u\star\lambda_{\bbV}v)$. Cancellation in~$R_{\dd,A}$ proves multiplicativity without assuming injectivity of~$\lambda$.
\end{proof}

\section{Ordinary Hall multiplication on the rank ray}\label{sec:ray}

We omit the arrow torus and write~$\HH^0$ for the critical Hall algebra equivariant only under changes of basis. Its product~$*$ takes the subobject first. We will generate~$\HH^0$ by the vertex spaces and the Chern class multiples of a single point class, following~\cite[\S\S4--5 and Theorem 7.1]{Structure}. On the ray~$\N\rr$ the key step is to compare extensions of quiver representations with extensions of sheaves of finite length on~$S$.

\subsection{Restriction to the semistable open}

Use the rotation of Section~\ref{sec:cuts} with bundle~$E'$ for which all point modules are stable. In this presentation put~$D'=\End_S(E')^{\rm op}$, let~$C$ be the descending cut and write~$Q'$ for the quiver outside~$C$. Use~$X_{\dd},F_{\dd},Z_{\dd}$ and~$R$ of Section~\ref{sec:compare} for this cut, with components~$R_c=\partial_cW$ for~$c\in C$. Put~$c_{\rr}=\dim F_{\rr}=\sum_{c\in C}r_{s(c)}r_{t(c)}$.

Fix a weight~$\theta\in\rr^\perp$ making all point modules stable and separating slopes of nonproportional dimension vectors. Indeed stability is given by finitely many strict inequalities on possible subdimensions. Within their open set we can avoid every hyperplane perpendicular to an integral vector outside~$\Q\rr$. Two nonproportional vectors of the same slope would give such a vector by taking the difference of their normalizations to coordinate sum one and clearing denominators.

For~$m\ge1$ write~$\mathrm{ss}$ for the semistable open for~$\theta$. In~$X_{m\rr}$ the test uses subrepresentations of~$Q'$, and in~$Y_{m\rr}$ it uses subrepresentations of~$Q$, in both cases before imposing any equations. Define
\begin{align*}
 U_m&=X_{m\rr}^{\rm ss}\,,\qquad Z_m^\circ=Z_{m\rr}\cap U_m\,,\\
 \mathcal A_m&=\bigoplus_{h\in\Z} H_c^h([Y_{m\rr}^{\rm ss}/G_{m\rr}],\phi_{W_{m\rr}})^\vee\,,\qquad
 \mathcal A=\Q\oplus\bigoplus_{m\ge1}\mathcal A_m\,.
\end{align*}
The term~$\mathcal A_0=\Q$ supplies the unit. The product on~$\mathcal A$ uses flags of semistable objects of slope zero. Write~$\operatorname{Coh}_m(S)$ for the stack of coherent sheaves of length~$m$ and put
\begin{equation*}
 \mathcal B(S)=\bigoplus_{m\ge0}\mathcal B(S)_m\,,\qquad
 \mathcal B(S)_m=H_*^{\rm BM}(\operatorname{Coh}_m(S),\Q)\,,
\end{equation*}
using the stack index of Borel--Moore homology. For~$l,m\in\N$ consider the stack of short exact sequences~$0\to N\to V\to P\to0$ of sheaves on~$S$ with lengths~$l,l+m,m$, respectively. Let~$a$ send the sequence to~$(P,N)$ and~$b$ send it to~$V$. For~$\alpha\in\mathcal B(S)_m$ and~$\beta\in\mathcal B(S)_l$ the surface product of~\cite[\S1.3, (1.6)--(1.7), Theorem 1.2]{MMSV} is
\[
 \alpha\star_S\beta=b_*a^!(\alpha\boxtimes\beta)\in\mathcal B(S)_{l+m}\,.
\]
Thus the quotient comes first. To specify~$a^!$, represent the relative derived Hom from~$P$ to~$N$ by a complex of vector bundles~$C^0\to C^1\to C^2$ in degrees zero through two. Pull back smoothly to~$[C^1/C^0]$, where~$C^0$ acts by translation through the first differential. Then take the refined pullback by the zero section for the section of~$C^2$ induced by the second differential. This is the extension construction for the complex shifted by one. We give the matrices below.

For~$m>0$ write~$\operatorname{res}_m:\HH^0_{m\rr}\to\mathcal A_m$ for the dual of extension by zero from the semistable open. Let~$\operatorname{res}_0$ be the identity of~$\Q$.

\begin{lemma}[Open restriction and reduction]\label{lem:ray-open}
The restrictions define an algebra homomorphism~$\bigoplus_{m\ge0}\HH^0_{m\rr}\to\mathcal A$. For each~$m\ge0$ there is a vector space isomorphism~$\Psi_m:\mathcal A_m\to\mathcal B(S)_m$ taking the dual of compactly supported degree~$h$ to homological degree~$h-2m^2c_{\rr}$. Both maps are the identity in length zero.
\end{lemma}

\begin{proof}
Consider an exact sequence~$0\to N\to V\to P\to0$ with both end dimensions on the ray. All three weights are zero. If~$V$ is semistable, test subobjects of~$N$ inside~$V$ and lift subobjects of~$P$ to their inverse images in~$V$. Conversely, the weight of any subobject of~$V$ is the sum of the weights of its intersection with~$N$ and its image in~$P$. Thus~$V$ is semistable exactly when both ends are semistable. This argument works for either quiver. In the flag correspondence, the inverse image of the product of the semistable opens under the map to the ends therefore coincides with the inverse image of the semistable open under the map to the middle term. Proper base change for the latter map and smooth base change for the former give the asserted multiplicativity.

The open~$U_m\times F_{m\rr}$ lies in~$Y_{m\rr}^{\rm ss}$ because forgetting arrows only enlarges the set of submodules. It contains every critical point in that semistable open. Indeed the critical equations are the Jacobi relations, and Proposition~\ref{prop:raystack} identifies semistability on these modules with semistability after forgetting the cut, as in~\cite[Proposition 3.2]{Structure}. Thus restriction to this smaller open preserves the critical group. The flag argument just given applies there as well.

On this open the trace is linear along the full cut bundle. Dimensional reduction~\cite[Theorem A.1 and Corollary A.9]{D} followed by integration over the cut fibres gives
\begin{equation*}
 \mathcal A_m\xrightarrow{\ \sim\ }H_*^{\rm BM}([Z_m^\circ/G_{m\rr}],\Q)
 \xrightarrow{\ \sim\ }\mathcal B(S)_m\,.
\end{equation*}
The second arrow uses the equivalence on families~\eqref{eq:cutstacks}. The composite is~$\Psi_m$. Both sides use the same change-of-basis group, so the only degree correction is twice the rank~$\dim F_{m\rr}=m^2c_{\rr}$ of the cut bundle.
\end{proof}

\subsection{The contribution of a forbidden block}

In a flag the lower block of each cut arrow is zero. Under reduction this restriction imposes an equation on the upper blocks of the other arrows. We need its sign even when the equations have excess zeros. We give the supported calculation of~\cite[Lemma 4.3]{Structure}. For the unrestricted cut product see also~\cite[Appendix A, Theorem A.2]{YZ}.

\begin{lemma}[Restriction of dual coordinates]\label{lem:ray-gysin}
Let~$D_0,D_1$ be complex algebraic vector bundles of ranks~$a,b$ on a smooth variety~$L$, and let~$d,r$ be respective sections. On~$p:D_0^\vee\oplus D_1^\vee\to L$ set
\begin{equation*}
 f(x,y)=\langle d,x\rangle+\langle r,y\rangle\,,\qquad j:D_0^\vee\hookrightarrow D_0^\vee\oplus D_1^\vee\,,\quad x\longmapsto(x,0)\,.
\end{equation*}
Write~$Z(d)$ and~$Z(d,r)$ for the zero schemes of~$d$ and~$(d,r)$. The comparison~$j^*\phi_f\to\phi_{f\circ j}$ gives by adjunction a map~$\phi_f\to Rj_*\phi_{f\circ j}$. Since~$j$ is closed, applying~$Rp_!$ and dimensional reduction gives a morphism
\begin{equation}\label{eq:ray-thom}
 \Q_{Z(d,r)}[-2a-2b]\longrightarrow\Q_{Z(d)}[-2a]
\end{equation}
on~$L$, with closed direct images understood. This morphism is~$(-1)^b$ times the pullback along~$r|_{Z(d)}$ of the complex Thom class of the zero section of~$D_1$, with support on~$Z(d,r)$. On dual compact supports it induces the signed refined pullback from~$Z(d)$ to~$Z(d,r)$, lowering degree by~$2b$. The formula also holds equivariantly.
\end{lemma}

\begin{proof}
We show that the reduced morphism commutes with pullback on the base. For a morphism~$h:L'\to L$ of smooth varieties, denote the new projection by~$p'$ and the map on total spaces by~$\widetilde h$. Consider
\begin{equation*}
 h^*Rp_!\phi_f\simeq Rp'_!\widetilde h^*\phi_f
 \longrightarrow Rp'_!\phi_{f\circ\widetilde h}\,.
\end{equation*}
The second arrow is induced by the natural comparison for nearby cycles and their defining triangle. It commutes with the maps to the constant sheaves on the zero fibres. The two factorizations of the inclusion of the pulled-back subbundle into the original total space give the same comparison, by functoriality. Thus the displayed composite intertwines the restriction maps for~$y=0$.

The reduction morphism of~\cite[\S A.2, pp.~61--62]{D} restricts the constant sheaf of the zero fibre to the bundle over the common zero locus of the coefficients and then integrates over its fibres. These steps commute with pullback by base change for compact supports and the naturality of the complex orientation. On the reduced source the displayed composite therefore identifies
\[
 h^*\Q_{Z(d,r)}[-2a-2b]\simeq\Q_{Z(h^*d,h^*r)}[-2a-2b]\,.
\]
The same argument identifies the two targets. This proves the required compatibility of~\eqref{eq:ray-thom} even when the comparison of vanishing cycles before integration fails to be an isomorphism.

Over the total space of~$D_0\oplus D_1$ take the two tautological sections of the pulled-back bundles. Pulling this situation back by the graph of~$(d,r)$ recovers the given sections. In the tautological case~$Z(d)=D_1$ and~$Z(d,r)=L$. If~$i:L\to D_1$ is the zero section, cancelling the common shift gives the group
\begin{equation*}
 \Hom_{D^b_c(D_1,\Q)}(i_*\Q_L,\Q_{D_1}[2b])=H^0(L,\Q)
\end{equation*}
by purity for the zero section. The element~$1$ represents the Thom morphism. Its coefficient can be computed on a single fibre over each connected component of~$L$. Pullback along the graph keeps the support on the common zero scheme, so this calculation requires no transversality of~$r$ on~$Z(d)$.

For this computation compare the two linear subspaces of the zero fibre of the universal pairing,
\begin{equation*}
 A_0=\{d=r=0\}\,,\qquad A_1=\{d=y=0\}\,.
\end{equation*}
Denote by~$[A_i]$ the image in the critical group of the fundamental class of~$A_i$ under the construction of~$\eta$ in Section~\ref{sec:compare}. Dimensional reduction identifies~$[A_0]$ with the class of the origin in the coefficient space. Restriction to~$y=0$ followed by reduction of the~$x$ variables gives~$[A_1]$ from the fundamental class of the~$r$-space. Since the unsigned Thom pullback sends this latter fundamental class to the origin, the required scalar is the coefficient of~$[A_0]$ in~$[A_1]$. This is the sign computed in~\cite[Lemma 4.1]{DavSign}.

Give~$x,r$ weight~$1$ and~$d,y$ weight~$-1$ under an auxiliary~$\C^\times$ with standard first Chern class~$s$. Reduction makes the critical group free over~$\Q[s]$ on~$[A_0]$. The two subspaces have the same dimension, so~$[A_1]=u[A_0]$ for~$u\in\Q$. Pushing the origin through either subspace gives the same class by functoriality of restriction. Their Euler classes give~$s^{a+b}u=s^a(-s)^b$, proving~$u=(-1)^b$. Forgetting the auxiliary action preserves the scalar. Applying the calculation to finite-dimensional free approximations gives the equivariant assertion.
\end{proof}

\subsection{The two extension products}

We now compare the products by tracking an extension through the cut, following~\cite[Proposition 4.2]{Structure}. Write~$\mathcal B(S)^{\rm op}$ for the algebra with product~$(u,v)\mapsto v\star_S u$.

\begin{prop}[Multiplication on the rank ray]\label{prop:ray-product}
For~$l,m\in\N$, $a\in\mathcal A_l$ and~$b\in\mathcal A_m$,
\begin{equation}\label{eq:ray-sign}
 \Psi_{l+m}(a*b)=(-1)^{c_{\rr}lm}\,\Psi_m(b)\star_S\Psi_l(a)\,.
\end{equation}
The algebra~$\mathcal A$ is generated in length one. The maps
\begin{equation}\label{eq:ray-map}
 \mathcal R_m=(-1)^{c_{\rr}\binom{m}{2}}\Psi_m\operatorname{res}_m
 \colon\HH^0_{m\rr}\longrightarrow\mathcal B(S)_m
\end{equation}
combine to an algebra homomorphism into~$\mathcal B(S)^{\rm op}$.
\end{prop}

\begin{proof}
First, the surface is smooth and projective, so~$H^i(S,\Q)$ is pure of weight~$i$ for every~$i$. The length-one generation theorem~\cite[Theorem B, \S7.6, pp.~70--71]{MMSV} applies to~$\mathcal B(S)$. Moreover~$\operatorname{Coh}_1(S)=S\times B\C^\times$. Kodaira vanishing for~$K_S\otimes K_S^{-1}$ gives~$H^1(S,\mathcal O_S)=0$. Hodge symmetry and Poincar\'e duality then kill~$H^1(S,\Q)$ and~$H^3(S,\Q)$. The length-one homology is even by cap product with the fundamental class. The surface product preserves parity since its pullbacks shift homology by even degrees. Thus every~$\mathcal B(S)_m$ is even, and Lemma~\ref{lem:ray-open} transfers this parity to~$\mathcal A_m$. Interchanging the two inputs will introduce no Koszul sign.

For~$lm>0$ fix splittings of the vertex flags and write~$N_i\oplus P_i$ with~$N_i$ the subspace of dimension~$lr_i$ and~$P_i$ the quotient of dimension~$mr_i$. Let~$N,P$ be the resulting diagonal representations of~$Q'$ over~$U_l\times U_m$. Denote the vector spaces for splittings, upper arrow blocks and upper relation blocks by
\begin{align*}
 C^0&=\bigoplus_i\Hom(P_i,N_i)\,,\qquad
 C^1=\bigoplus_{\alpha\in Q'_1}\Hom(P_{s(\alpha)},N_{t(\alpha)})\,,\\
 C^2&=\bigoplus_{c\in C}\Hom(P_{t(c)},N_{s(c)})\,.
\end{align*}
The triangular arrow with label~$\alpha$ has entries~$N_\alpha,\xi_\alpha,0,P_\alpha$ in row order. A change of splitting by~$h\in C^0$ adds~$\partial^0h$ to~$\xi\in C^1$, and the upper relation block is~$\partial^1\xi$. Explicitly, if~$R_c=\sum_p\lambda_{c,p}p$, then
\begin{equation*}
 (\partial^0h)_\alpha=N_\alpha h_{s(\alpha)}-h_{t(\alpha)}P_\alpha\,,\qquad
 (\partial^1\xi)_c=\sum_p\lambda_{c,p}\sum_{p=u\alpha v}N_u\xi_\alpha P_v\,.
\end{equation*}
Here~$N_u$ and~$P_v$ are path maps, and each occurrence of~$\alpha$ contributes separately.

For every~$h\in C^0$ the sum over occurrences telescopes to
\[
 (\partial^1\partial^0 h)_c
 =R_c(N)h_{t(c)}-h_{s(c)}R_c(P)\,.
\]
Consequently the two maps form a complex over~$Z_l^\circ\times Z_m^\circ$, and the upper relation section descends to~$[C^1/C^0]$ there. Tensoring the rotated bimodule resolution~\eqref{eq:cutres} with~$P$ and applying~$\Hom_{D'}(-,N)$ gives precisely this complex. Indeed, the resolution splits on the right, and tensoring gives projectives tensored with vertex bundles. This description is compatible with base change. Under~\eqref{eq:tiltequiv} each projective corresponds to a summand of~$E'$. The relative derived Hom from this summand to the sheaf for~$N$ is its vertex bundle in degree zero, by finite support. Termwise adjunction thus identifies~$C^\bullet$ with the relative derived Hom from the quotient sheaf to the subsheaf. The classical extension stack of~$C^\bullet[1]$ is~$[\ker\partial^1/C^0]$. An upper block in the kernel specifies an extension with a splitting of the vertex spaces, and changing the splitting acts by~$\partial^0$.

To compare the maps on homology, factor the flag condition in~\cite[\S3.2, (50)--(63), Remark 3.6]{D} into two steps. First impose triangularity only on the noncut arrows. The resulting incidence space for these arrows is smooth before imposing relations, since it is open in a vector bundle over the flag varieties. It maps properly to~$U_{l+m}$ by the semistability criterion in Lemma~\ref{lem:ray-open}. The full cut bundle is pulled back along this proper map. By the base change argument of Lemma~\ref{lem:ray-gysin}, restriction at this step becomes restriction over the zero locus of the relations. Dualizing gives proper pushforward from that locus, with the flag forgotten.

For the second step let~$x,w,y$ denote the diagonal, upper and lower cut blocks. The trace of a block product pairs opposite off-diagonal blocks. Thus, with~$d=(R(N),R(P))$, the potential on the preceding space is
\begin{equation*}
 \langle d,x\rangle+\langle\partial^1\xi,y\rangle\,.
\end{equation*}
The upper block~$w$ pairs with the zero lower relation. Integrating out~$w$ gives the same Thom shift on both sides of restriction to~$y=0$. Apply Lemma~\ref{lem:ray-gysin} on the smooth noncut incidence space with splittings, taking~$r=\partial^1\xi$. On dual compact supports, the second step gives refined pullback for this section over~$d=0$, with sign~$(-1)^{\dim C^2}$.

The splittings form a torsor for the vector bundle~$C^0$. Pullback to this torsor is an isomorphism up to the Thom shift on both the diagonal relation locus and the common zero locus. Refined pullback commutes with this smooth base change. Thus the calculation with splittings determines the map on the original flag stack, where the free noncut blocks constitute~$[C^1/C^0]$. We return to this stack before applying the proper map forgetting the flag.

By~\cite[Proposition A.8]{D}, reduction takes the Thom--Sebastiani product of the diagonal inputs to their exterior product. The resulting operations on homology, in order, are smooth pullback to~$[C^1/C^0]$, refined pullback for~$C^2$, and proper pushforward. These define the surface product in~\cite[\S1.3, pp.~10--11]{MMSV}, with~$P$ first. Their total degree shift is
\[
 2(\dim C^1-\dim C^0-\dim C^2)=0\,,
\]
since the negative of the parenthesized expression is the Euler pairing of two finite-length sheaves. It vanishes by additivity and the local Koszul resolution of a point. Finally~$\dim C^2=lm c_{\rr}$, giving~\eqref{eq:ray-sign}. The unit covers~$lm=0$.

Finally~$\binom{l+m}{2}-\binom l2-\binom m2=lm$. Hence the signed maps~$(-1)^{c_{\rr}\binom m2}\Psi_m$ identify~$\mathcal A$ with~$\mathcal B(S)^{\rm op}$. Generation passes across this isomorphism, and composing with restriction gives~\eqref{eq:ray-map}.
\end{proof}

\subsection{Which products vanish on restriction?}\label{subsec:injpbw}

We use the cohomological Poincar\'e--Birkhoff--Witt (PBW) theorem to isolate the products that vanish on the semistable open, following~\cite[Lemma 5.2 and Proposition 5.3]{Structure}. In Section~\ref{sec:inj} we will filter their span by slope data to study the action of Chern classes. We do not assume that this action preserves the individual PBW summands.

Fix a weight~$u\in(\mathbb R^I)^*$ whose slope~$\mu=\mu_u$ separates nonproportional dimension vectors. In~$\dd^\perp$ we can take a generic form as in Section~\ref{sec:cuts}. For~$\bbV\in\N^I\setminus\{0\}$ let~$Y_{\bbV}^{u,\mathrm{ss}}$ be the open where every nonzero subrepresentation has slope at most~$\mu(\bbV)$. Put
\[
 H^{u,\mathrm{ss}}_{\bbV}=
 \bigoplus_{h\in\Z}H_c^h([Y_{\bbV}^{u,\mathrm{ss}}/G_{\bbV}],\phi_{W_{\bbV}})^\vee\,,\qquad
 \operatorname{res}^u_{\bbV}:\HH^0_{\bbV}\longrightarrow H^{u,\mathrm{ss}}_{\bbV}\,,
\]
where restriction is dual to extension by zero. For the fixed~$u$ define
\begin{equation}\label{eq:injK}
 K^u_{\bbV}=\sum_{\substack{\aaV+\ccV=\bbV,\ \aaV,\ccV\ne0\\ \mu(\aaV)>\mu(\bbV)}}
 \HH^0_{\aaV}*\HH^0_{\ccV}\,,\qquad
 L^u_{\bbV}=\HH^0_{\bbV}/K^u_{\bbV}\,.
\end{equation}
These are modules over~$R_{\bbV,\Q}$. In fact, the Chern roots of a vertex bundle on the flag correspondence are the union of those of its subbundle and quotient. By the projection formula any coefficient on a product acts by restricting the coefficient to this union and expanding it as a sum of tensor products on the two inputs.

\begin{lemma}[Restriction and slopes]\label{lem:injpbw}
There are subspaces~$U^u_{\bbV}\subset\HH^0_{\bbV}$, isomorphic in each compactly supported degree to~$H^{u,\mathrm{ss}}_{\bbV}$, for which multiplication gives the vector space isomorphism
\begin{equation}\label{eq:injordered}
 \bigoplus_{\substack{l\ge1,\ \bbV_1+\dots+\bbV_l=\dd,\ \bbV_i\ne0\\
 \mu(\bbV_1)>\dots>\mu(\bbV_l)}}
 U^u_{\bbV_1}\otimes_\Q\cdots\otimes_\Q U^u_{\bbV_l}
 \ \xrightarrow{\ \sim\ }\ \HH^0_{\dd}\qquad(\dd\ne0)\,.
\end{equation}
If~$\operatorname{res}^u_{\dd}$ is onto, its kernel is~$K^u_{\dd}$. In particular~$K^u_{\dd}=\HH^0_{\dd}$ if there are no semistable Jacobi representations in this dimension.
\end{lemma}

\begin{proof}
Use the central charge~$Z_u(\bbV)=-u(\bbV)+\sqrt{-1}\,|\bbV|$. Its slope~$-\Re Z_u/\Im Z_u$ is~$\mu$, and the skew part of the Euler form
\begin{equation*}
 \chi_Q(\aaV,\bbV)=\sum_i a_i b_i-\sum_{\alpha:i\to l}a_i b_l
\end{equation*}
vanishes on every pair of vectors of the same slope, since such vectors are proportional. Thus the charge is generic in the sense of~\cite[Definition 3.1]{PBW}. We apply the absolute version of~\cite[\S5.2, Theorems C and D, Corollary 6.13]{PBW} with the full category of representations. The potential is linear in the cut coordinates, so differentiation in these coordinates shows that every critical value is zero. On forgetting monodromy we obtain the shifted vanishing cycles used here.

To compare gradings, a class dual to compactly supported stack cohomology in degree~$q$ has virtual degree~$-q-\chi_Q(\bbV,\bbV)$, since the representation stack has dimension~$-\chi_Q(\bbV,\bbV)$. The same shift applies on its semistable open. In a product with subobject~$\aaV$ and quotient~$\bbV$, the smooth pullback has relative dimension~$\sum_{\alpha:i\to l}b_i a_l-\sum_i b_i a_i=-\chi_Q(\bbV,\aaV)$. Thus the virtual degree of the product differs from the sum by~$\chi_Q(\bbV,\aaV)-\chi_Q(\aaV,\bbV)$. This vanishes within a slope. We forget the degree shifts between distinct slopes in~\eqref{eq:injordered}.

Choose the absolute embeddings of~\cite[Theorem D, Corollary 6.13]{PBW} simultaneously in all dimensions. For a fixed slope, the source factor of that theorem is the same graded symmetric object that maps isomorphically to the semistable Hall space in~\cite[Theorem C, (19)]{PBW}. In dimension~$\bbV$ denote by~$U^u_{\bbV}$ the image in~$\HH^0_{\bbV}$ of this factor with all other factors equal to the unit. The grading calculation gives equality of the dimensions of~$U^u_{\bbV}$ and~$H^{u,\mathrm{ss}}_{\bbV}$ in each compactly supported degree. The ordered multiplication in Theorem D gives~\eqref{eq:injordered} because subobjects come first and ordering by decreasing phase orders the slopes from largest to smallest. In a fixed dimension only finitely many lists occur. Signs depending on the dimensions rescale the individual summands by units.

The image of a flag with a first member of slope greater than the total slope misses the semistable open. Thus~$K^u_{\dd}\subseteq\ker\operatorname{res}^u_{\dd}$. Every list in~\eqref{eq:injordered} with~$l>1$ has first slope strictly above the weighted mean~$\mu(\dd)$, so its entire product lies in~$K^u_{\dd}$. If restriction is onto, its restriction to~$U^u_{\dd}$ is therefore onto as well. In a fixed compactly supported degree the source and target of this last map have the same finite dimension, finiteness following from a free approximation of sufficiently large codimension. The map is consequently bijective in every degree. This proves the kernel assertion without assuming that the chosen embeddings split restriction. If the semistable open contains no Jacobi representation, it is disjoint from the critical locus. Its vanishing-cycle group is then zero, so restriction is automatically onto.
\end{proof}

Return to the cut and weight~$\theta$ of Proposition~\ref{prop:ray-product}. Put~$L_i=(E'_i)^\vee$ and denote the reduced closure of~$Z_1^\circ$ in~$Z_{\rr}$ by~$\overline{Z_1^\circ}$. Let~$q\in\HH^0_{\rr}$ be the ordinary point class defined, in stack indices, by
\[
 \operatorname{red}_C^0(q)=[\overline{Z_1^\circ}/G_{\rr}]\,,
\]
where the fundamental class on the right is pushed forward by the closed inclusion into~$[Z_{\rr}/G_{\rr}]$.

\begin{prop}[Lifting the surface classes]\label{prop:injsurj}
For every~$m\ge1$, the signed map~$\mathcal R_m:\HH^0_{m\rr}\to\mathcal B(S)_m$ is onto and has kernel~$K^\theta_{m\rr}$. In length one the coefficient multiples~$R_{\rr,\Q}\,q$ already map onto~$\mathcal B(S)_1$.
\end{prop}

\begin{proof}
On restricting the closure to the open stack we get the fundamental class of~$S\times B\C^\times$. Indeed the sign in~$\mathcal R_1$ is positive and dimensional reduction commutes with open restriction. Denote by~$\mathcal L_{\rm sc}$ the universal line over~$B\C^\times$ and by~$t$ its first Chern class. The universal length-one sheaf is the point on the graph tensored by this line. The vertex bundles are therefore~$\mathcal W_i=L_i\otimes\mathcal L_{\rm sc}$.

The classes of the tilting summands form a basis of~$K_0(S)$ by the equivalence with the directed algebra, whose indecomposable projectives give a basis. Duality gives the same assertion for~$[L_i]$. Choose~$a_i\in\Z$ such that~$\sum_i a_i[L_i]=[\mathcal O_S]$. Taking ranks gives~$\sum_i a_i r_i=1$, in particular primitivity of~$\rr$. Taking first Chern classes gives
\begin{equation}\label{eq:injscalar}
 t=\sum_i a_i c_1(\mathcal W_i)\,,\qquad
 c_1(L_i)=c_1(\mathcal W_i)-r_it\,.
\end{equation}
Kodaira vanishing for~$K_S\otimes K_S^{-1}$ gives~$H^{>0}(S,\mathcal O_S)=0$. The exponential sequence and projectivity thus identify every rational degree-two class with a rational linear combination of Chern classes of algebraic line bundles. Expanding their classes in the basis~$[L_i]$ shows that the~$c_1(L_i)$ span~$H^2(S,\Q)$. Hodge symmetry and duality give no odd cohomology, and the square of an ample class spans~$H^4(S,\Q)$. Consequently~\eqref{eq:injscalar} supplies generators for the entire ring~$H^*(S,\Q)[t]$. Capping with the fundamental class proves the length-one assertion.

Proposition~\ref{prop:ray-product} now gives surjectivity in every length by multiplicativity and length-one generation in the opposite surface algebra. Since~$\Psi_m$ is invertible and the sign in~\eqref{eq:ray-map} is a unit, the unsigned restriction~$\operatorname{res}_m$ is onto with the same kernel. Apply Lemma~\ref{lem:injpbw} to~$u=\theta$ and~$\dd=m\rr$.
\end{proof}

\subsection{Generation in every dimension}

\begin{prop}[Ordinary generators]\label{prop:ray-generate}
The algebra~$\HH^0$ is generated by the spaces~$\HH^0_{\ee_i}=\Q[x_{i,1}]$ and~$R_{\rr,\Q}\,q\subset\HH^0_{\rr}$, where the latter denotes the cap action of~$H^*(BG_{\rr},\Q)$. All components of~$\HH^0$ are even, meaning that the dual compactly supported groups vanish in odd degrees.
\end{prop}

\begin{proof}
We prove generation by induction on total dimension as in~\cite[conclusion of the proof of Theorem 7.1]{Structure}. The unit handles dimension zero. For a vector~$h\ee_i$ with~$h\ge1$ the arrow space is a point. With~$x_b=x_{i,b}$ in this paragraph, the ordinary Hall formula~\cite[\S2.4, Theorem 2]{KS} gives
\begin{equation*}
 x^{k_1}*\cdots*x^{k_h}
 =\frac{\det(x_b^{k_a})_{1\le a,b\le h}}
 {\prod_{1\le a<b\le h}(x_b-x_a)}
 \qquad(0\le k_1<\cdots<k_h)\,,
\end{equation*}
where~$x$ is the single root on each input. Indeed there are no arrow factors and summing the root assignments alternates the numerator. The determinants form a basis of alternating polynomials by grouping monomials into permutation orbits. Division by the Vandermonde identifies that space with the symmetric polynomials, proving generation at one vertex.

Suppose now that~$\dd$ has at least two positive entries. If~$\dd\notin\Q\rr$, Proposition~\ref{prop:offray} supplies a slope-separating weight with empty semistable Jacobi locus. Thus Lemma~\ref{lem:injpbw} expresses every class as a sum of products in smaller positive dimensions. On the ray, primitivity gives~$\dd=m\rr$ with~$m\ge1$. For~$u\in\HH^0_{m\rr}$, Proposition~\ref{prop:ray-product} expresses~$\mathcal R_m(u)$ as a sum of products of~$m$ length-one classes in the opposite surface algebra. Lift those classes in~$R_{\rr,\Q}\,q$ by Proposition~\ref{prop:injsurj} and subtract the resulting products from~$u$. The remainder is in~$K^\theta_{m\rr}$, again a sum of products in smaller positive dimensions. This closes the induction, including~$m=1$.

The vertex classes are even, and~$q$ comes from a fundamental class by a Thom shift of even degree. The coefficient classes and the shifts in Hall multiplication are even as well. Generation therefore gives the parity assertion.
\end{proof}

\section{Injectivity of the ordinary comparison}\label{sec:inj}

Keep the cut for which the point modules are stable and omit the arrow torus. We follow~\cite[\S\S11.2--13]{Structure}, using the grading of the reduced stack. In a smallest dimension admitting a kernel, localization puts its support on the diagonal of the Chern roots. A quadratic polynomial then detects a kernel class on a semistable open. The surface product gives an upper bound of~$-2$ on its homological degree, whereas the equations of the full relation locus give a lower bound of~$-1$.

Write~$\lambda^0_{\dd}$ for the ordinary comparison. After removing the Thom factor of~$F_{\dd}$ we use the description
\begin{equation}\label{eq:injpush}
 \HH^0_{\dd}\ \simeq\
 H_*^{\mathrm{BM}}([Z_{\dd}/G_{\dd}])
 \ \xrightarrow{\ (i_{\dd})_*\ }\
 H_*^{\mathrm{BM}}([X_{\dd}/G_{\dd}])\ \simeq\ R_{\dd,\Q}\,,
\end{equation}
where~$i_{\dd}$ is the inclusion and the last identification sends a polynomial capped with the fundamental class to the polynomial. Here~$\mathrm{BM}$ denotes Borel--Moore homology. We assign a reduced class its degree~$j$ in the middle source of~\eqref{eq:injpush}. Thus on a quotient by a group of dimension~$g$ the corresponding equivariant homological degree in the variety convention is~$j+2g$. In dimension~$m\rr$, the open restriction followed by reduction to the stack of length~$m$ sheaves preserves~$j$ by Lemma~\ref{lem:ray-open}.

\subsection{Support of the first kernel}

For~$\dd\ne0$ set~$h=|\dd|$, $G=G_{\dd}$ and write~$P=\Q[x_{i,a}]$ for the labelled root ring. Put
\begin{equation*}
 \tau_{\dd}=\frac1h\sum_{i,a}x_{i,a}\,,\qquad
 R^\circ_{\dd}=\Q[x_{i,a}-\tau_{\dd}]^{\prod_i\mathfrak S_{d_i}}\,,\qquad
 \mathfrak m^\circ_{\dd}=(R^\circ_{\dd})_{>0}\,.
\end{equation*}
The last ideal consists of the centered invariants with zero constant term. Splitting off the mean gives~$R_{\dd,\Q}=R^\circ_{\dd}[\tau_{\dd}]$. Put~$G^\circ=\ker(\prod_i\det:G\to\C^\times)$ and~$T_{\rm sc}=\{(t\,1_{d_i})_i:t\in\C^\times\}$, where~$1_{d_i}$ denotes the identity matrix. The multiplication map~$G^\circ\times T_{\rm sc}\to G$ has finite central kernel. Pullback through it preserves rational equivariant cohomology and homology, since the classifying space of this finite kernel has only degree-zero rational cohomology. It sends~$\tau_{\dd}$ to the scalar Chern class and the centered roots to the roots for~$G^\circ$. Hence~$H^*(BG^\circ)=R^\circ_{\dd}$. The scalar acts trivially on~$X_{\dd}$ and~$Z_{\dd}$, so~\eqref{eq:injpush} is the comparison for~$G^\circ$ tensored with the identity on~$\Q[\tau_{\dd}]$. The constant~$1$ in this last factor represents the fundamental class of~$BT_{\rm sc}$ of stack degree~$-2$.

\begin{lemma}[A class on the diagonal]\label{lem:injdiag}
If some~$\lambda^0_{\dd}$ has a nonzero kernel, choose such a dimension of least total size. There is a nonzero homogeneous kernel element~$v=v^\circ\otimes1$ in the scalar decomposition, with~$\mathfrak m^\circ_{\dd}v^\circ=0$.
\end{lemma}

\begin{proof}
The zero-dimensional comparison is the identity. For~$h>0$ change from~$G$ to its diagonal torus~$T_{\rm diag}$. On quotient stacks this amounts to a product of complete flag bundles followed by the affine bundle of splittings of the flags. Thus the flag bundle formula gives faithfully flat extension of coefficients to~$P$, and smooth base change identifies the extended map with torus-equivariant pushforward.

At a prime~$\mathfrak p$ of~$P$, put two roots in the same part if their difference belongs to~$\mathfrak p$. Inside~$X_{\dd}$ set to zero all entries between different parts. The Euler class of the discarded representation is a product of differences outside~$\mathfrak p$. On the complement of the retained subspace the discarded coordinates give a nowhere vanishing section of that representation bundle. Its Euler class kills the homology of this complement, and the same holds after intersection with~$Z_{\dd}$. The two localization sequences therefore identify the pushforward after localization with the one on the retained loci.

For a part~$B$ let~$\bbV(B)_i$ count its roots of colour~$i$, and put~$P_B=\Q[x:x\in B]$. Each path evaluates blockwise on the retained locus, so the retained relation locus is the product of the corresponding relation loci. The diagonal torus splits by parts as well. The K\"unneth formula on finite approximations gives, with homological shifts suppressed,
\begin{equation*}
 \lambda^0_{\dd}\otimes_{R_{\dd,\Q}}P_{\mathfrak p}
 \ \simeq\
 \left(\bigotimes_B
   \big(\lambda^0_{\bbV(B)}\otimes_{R_{\bbV(B),\Q}}P_B\big)\right)_{\mathfrak p}\,.
\end{equation*}
Here the tensor product over the parts is over~$\Q$. If there are two or more parts each factor is injective by minimality and flatness. The support of the extended kernel is therefore contained in the locus where all roots agree.

In~$P$ the extended ideal~$\mathfrak m^\circ_{\dd}P$ cuts out the diagonal set-theoretically. Indeed its vanishing forces all elementary symmetric functions of the centered roots of each colour to vanish. Hence each centered root is zero in the residue field. Let~$K^\circ$ be the kernel of the pushforward for~$G^\circ$. Flatness identifies the kernel over the labelled root ring with~$K^\circ\otimes_{R^\circ_{\dd}}P$. Its localization at~$\mathfrak p$ is therefore~$K^\circ\otimes_{R^\circ_{\dd}}P_{\mathfrak p}$. Both adjoining~$\tau_{\dd}$ and passing to labelled roots are faithfully flat. Thus~$K^\circ\ne0$, and its localization at any prime other than~$\mathfrak m^\circ_{\dd}$ vanishes, as one sees by taking a prime above it in~$P$.

Choose a nonzero homogeneous element of~$K^\circ$. Its cyclic submodule has support exactly~$\{\mathfrak m^\circ_{\dd}\}$, so the radical of its annihilator is~$\mathfrak m^\circ_{\dd}$. A power of this finitely generated ideal kills the cyclic submodule. Choose~$v^\circ$ homogeneous and nonzero in the last nonzero power applied to that submodule. Tensoring with the constant scalar class gives the required~$v$.
\end{proof}

\subsection{Detection on a semistable open}

Retain~$v$ from Lemma~\ref{lem:injdiag}. The polynomial
\begin{equation}\label{eq:injvariance}
 B_{\dd}=h\sum_{i,a}x_{i,a}^2-\left(\sum_{i,a}x_{i,a}\right)^2
       =h\sum_{i,a}(x_{i,a}-\tau_{\dd})^2
\end{equation}
kills~$v$. The point of the coefficient filtration of~\cite[Lemmas 12.1--12.2]{Structure} is that~$B_{\dd}$ acts injectively on the products in~\eqref{eq:injK}, for every separating weight~$u$.

\begin{lemma}[Filtration by slopes]\label{lem:injfiltration}
The module~$K^u_{\dd}$ has a finite filtration over~$R_{\dd,\Q}$ with successive quotients
\begin{equation}\label{eq:injpieces}
 L^u_{\bbV_1}\otimes_\Q\cdots\otimes_\Q L^u_{\bbV_l}\,,
\end{equation}
one for each list in~\eqref{eq:injordered} with~$l\ge2$. The coefficient action on each quotient substitutes the union of the block roots, separately in each colour.
\end{lemma}

\begin{proof}
Represent a list of nonzero blocks by the path from the origin with successive increments~$(|\bbV_i|,u(\bbV_i))$. For a list in~\eqref{eq:injordered} this path is concave. Its maximal linear segments recover the list, since a slope determines a ray and the horizontal length fixes a point on that ray. Order these paths so that a path weakly above another everywhere and strictly above it somewhere comes first. Choose any linear extension of this partial order.

For any product of the spaces~$U^u_{\bbV_i}$, replace an adjacent pair of increasing or equal slopes by its expansion from~\eqref{eq:injordered} in the dimension of that pair. The original two segments lie below or on the chord of the pair. Each replacement lies above or on it. In the increasing case the old breakpoint is strictly below every replacement. For equal slopes the only replacement with unchanged path combines both into one segment. The process terminates because there are finitely many lists in the given dimension and every step preserving a path shortens the list.

In a defining product of~$K^u_{\dd}$ the first breakpoint is strictly above the chord joining the endpoints of the whole path. Expand the two factors separately by~\eqref{eq:injordered}. These expansions preserve the breakpoint, and the preceding reordering cannot lower the path there. Thus no one-slope summand occurs. Conversely, every ordered product with at least two slopes belongs to~$K^u_{\dd}$ by its first factor. We have proved, independently of surjectivity of restriction, that the multi-slope summands form exactly~$K^u_{\dd}$. The projection~$U^u_{\bbV}\to L^u_{\bbV}$ is therefore a vector space isomorphism for every~$\bbV\ne0$.

Filter~$K^u_{\dd}$ by the successive initial sums in the chosen order. For a fixed ordered list, expand the restriction of a coefficient to its blocks as a sum of pure tensors, using~\eqref{eq:coeff} repeatedly. Apply each tensor to the corresponding factors and expand each result by~\eqref{eq:injordered}. A multi-slope term on any one block raises the path strictly inside that segment. Reordering cannot undo this increase, so such a term belongs to an earlier sum. The remaining terms are the one-slope projections on all blocks. This proves stability of each initial sum. Modulo the preceding sum the componentwise projections just described are the actions on the quotients~$L^u_{\bbV_i}$. The directness in~\eqref{eq:injordered} therefore gives~\eqref{eq:injpieces} with the asserted coefficient action.
\end{proof}

\begin{lemma}[Independent mean roots]\label{lem:injmean}
Multiplication by~$B_{\dd}$ is injective on~$K^u_{\dd}$.
\end{lemma}

\begin{proof}
For~$\bbV\ne0$ let~$z$ be the first Chern class of the standard line on~$B\C^\times$. Pullback along~$G_{\bbV}\times\C^\times\to G_{\bbV}$, $(g,s)\mapsto sg$, tensors all vertex bundles with this line. By the K\"unneth formula and smooth duality on the extra~$B\C^\times$ factor, suppressing its stack degree shift of~$-2$, we obtain a map~$\HH^0_{\bbV}\to\HH^0_{\bbV}[z]$. The arrow Hom bundles, equations and flags are unchanged. On a product we translate both inputs by the same~$z$, so the coefficients of the translate of every element of~$K^u_{\bbV}$ lie in~$K^u_{\bbV}$.

Write~$\HH^0_{\bbV}=H^\circ[\tau_{\bbV}]$ using the centered factor~$H^\circ$ of the scalar decomposition. Translation fixes this factor and sends~$\tau_{\bbV}$ to~$\tau_{\bbV}+z$. For~$\sum_{i=0}^e v_i\tau_{\bbV}^i\in K^u_{\bbV}$ with~$v_i\in H^\circ$, the coefficient of~$z^e$ in its translate is~$v_e$. Thus~$v_e\in K^u_{\bbV}\cap H^\circ$. Subtract~$v_e\tau_{\bbV}^e$ and repeat. This proves~$K^u_{\bbV}=(K^u_{\bbV}\cap H^\circ)[\tau_{\bbV}]$, hence
\begin{equation*}
 L^u_{\bbV}\simeq
 (L^u_{\bbV}/\tau_{\bbV} L^u_{\bbV})\otimes_\Q\Q[\tau_{\bbV}]
\end{equation*}
as a module over~$R^\circ_{\bbV}[\tau_{\bbV}]$.

In the filtration of Lemma~\ref{lem:injfiltration} the mean roots~$\tau_i=\tau_{\bbV_i}$ in~\eqref{eq:injpieces} are thus independent polynomial variables. If~$h_i=|\bbV_i|$ and~$X_i$ lists all roots in block~$i$, then on this quotient
\begin{equation*}
 B_{\dd}=h\sum_i\sum_{x\in X_i}(x-\tau_i)^2+
 \sum_{i<k}h_ih_k(\tau_i-\tau_k)^2\,.
\end{equation*}
The coefficient of~$\tau_1^2$ is the nonzero scalar~$h_1(h-h_1)$. Comparing highest powers of~$\tau_1$ proves injectivity on each quotient, and hence on the finite filtration.
\end{proof}

\begin{cor}\label{cor:injray}
The class~$v$ has dimension~$m\rr$ for some~$m\ge1$. Its image~$\mathcal R_m(v)$ in~$\mathcal B(S)_m$ is nonzero and killed by~$\mathfrak m^\circ_{m\rr}$.
\end{cor}

\begin{proof}
In a dimension supported at a single vertex the comparison is the identity since the quiver has no loops. Elsewhere off~$\Q\rr$, Proposition~\ref{prop:offray} supplies a separating weight with empty semistable Jacobi locus. Then~$K^u_{\dd}=\HH^0_{\dd}$ by Lemma~\ref{lem:injpbw}, contradicting~\eqref{eq:injvariance} and Lemma~\ref{lem:injmean}. Primitivity gives the asserted integral multiple. Now choose the weight~$\theta$ with stable point modules. By Proposition~\ref{prop:injsurj} the kernel of~$\mathcal R_m$ is~$K^\theta_{m\rr}$, so the same injectivity proves that~$v$ survives. The action of the coefficients restricts to cap product by the characteristic classes of the universal vertex bundles.
\end{proof}

\subsection{An upper bound from the surface}

On the surface two independent tests will constrain the leading term of~$\mathcal R_m(v)$. A quadratic class excludes products of two or more symbols. Divisor classes then determine the only possible decoration of the surviving symbol. We use the order filtration of Mellit, Minets, Schiffmann and Vasserot as in~\cite[\S13.1]{Structure}.

On~$\operatorname{Coh}_{\ell}(S)$ for~$\ell\in\N$ use the vertex bundles~$\mathcal W_i$ of Proposition~\ref{prop:raystack}, whose fibres at~$F$ are~$\Hom_S(E'_i,F)$ of dimension~$\ell r_i$. Write~$x_{i,u}$ for their formal Chern roots. A polynomial in~$R_{\ell\rr,\Q}$ also denotes the operator on~$\mathcal B(S)_\ell$ given by capping with its characteristic class. A homogeneous polynomial of root degree~$d$ lowers stack degree by~$2d$.

Retain~$a_i,L_i$ from~\eqref{eq:injscalar}. For each~$\gamma\in H^2(S,\Q)$ choose~$b_i\in\Q$ with~$\sum_i b_ir_i=0$ and~$\sum_i b_i c_1(L_i)=\gamma$. One can use the coefficients of a linear combination of classes~$[\mathcal O_S(D)]-[\mathcal O_S]$ for divisors~$D$. Define the following polynomials and cap operators on~$\mathcal B(S)_\ell$ by
\begin{equation*}
 P_k(\ell)=\sum_i a_i\sum_{u=1}^{\ell r_i}x_{i,u}^{\,k}\quad(k=1,2)\,,\qquad
 P_\gamma(\ell)=\sum_i b_i\sum_{u=1}^{\ell r_i}x_{i,u}\,.
\end{equation*}
We omit~$\ell$ for the direct sum of these operations. At length~$m$, translation of all roots by~$z$ adds~$mz$ to~$P_1$ and~$2zP_1+mz^2$ to~$P_2$, leaving~$P_\gamma$ fixed. Hence the following polynomials lie in the centered ideal~$\mathfrak m^\circ_{m\rr}$
\begin{equation}\label{eq:injtests}
 P_2(m)-P_1(m)^2/m\,,\qquad P_\gamma(m)\quad(\gamma\in H^2(S,\Q))\,.
\end{equation}

We return to the quotient-first product~$\star_S$. Since~$S$ is smooth projective with pure cohomology, the isomorphism of~\cite[Theorem B, \S7.6, (7.7)]{MMSV} identifies the positive algebra~$W^+(S)$ of that paper with~$\mathcal B(S)$. Under this isomorphism its generators are
\begin{equation*}
 T_n(\alpha)=\alpha t^n\cap[S\times B\C^\times]\,,\qquad
 n\in\N\,,\quad \alpha\in H^*(S,\Q)\,.
\end{equation*}
Their stack degree is~$2-2n-\deg\alpha$ for homogeneous~$\alpha$. This is the negative of the second grading of~\cite[(3.1)]{MMSV}. Assign order~$n$ to~$T_n(\alpha)$ and order~$p+q-1$ to a commutator of bracket expressions of orders~$p,q$. For~$p\in\Z$ write~$\mathcal O_p$ for the span of products of bracket expressions whose orders add to at most~$p$, including the empty product for~$p\ge0$. Since every class has even degree we use ordinary commutators. Let~$\sigma_p:\mathcal O_p\to\mathcal O_p/\mathcal O_{p-1}$ be projection to the order~$p$ symbol. On the direct sum~$\gr_{\mathcal O}\mathcal B(S)$ of these quotients the Leibniz rule gives the Poisson bracket
\[
 \{\sigma_p x,\sigma_q y\}
 =\sigma_{p+q-1}(x\star_S y-y\star_S x)\qquad
 (x\in\mathcal O_p,\ y\in\mathcal O_q)\,.
\]

For fixed length~$m>0$ and stack degree~$j$ the filtration is finite. Indeed a product of~$l$ bracket expressions involves~$m-l$ brackets. If it has order~$p$ and the sum of the cohomological degrees of its input decorations is~$e$, additivity of stack degrees gives~$j=2l-2p-e$, with~$1\le l\le m$ and~$0\le e\le4m$. Thus every nonzero homogeneous class has a nonzero symbol at the least~$p$ for which it belongs to~$\mathcal O_p$.

For~$a\ge1$ and~$n\ge0$ use~$D_{a,n}$ to label a copy of~$H^*(S,\Q)$ in length~$a$ and order~$n$. The symbol~$D_{a,n}(\alpha)$ has stack degree~$2-2n-\deg\alpha$ for homogeneous~$\alpha$. Normalize~$D_{1,n}(\alpha)=\sigma_n(T_n(\alpha))$ and set~$D_{a,-1}=0$. The order-graded description of~\cite[\S3.3, Proposition 3.8, (3.4), (3.16)--(3.17), text before (5.3)]{MMSV} reads
\begin{align}
 \gr_{\mathcal O}\mathcal B(S)
   &\simeq\Sym_\Q\left(\bigoplus_{a\ge1,\ n\ge0}D_{a,n}(H^*(S,\Q))\right)\,,\label{eq:injsymbols}\\
 \{D_{a,n}(\alpha),D_{b,l}(\beta)\}
   &=(nb-al)D_{a+b,n+l-1}(\alpha\beta)\,.\label{eq:injbracket}
\end{align}
Here~$a,b\ge1$, $n,l\ge0$ and~$\alpha,\beta\in H^*(S,\Q)$, with~$\alpha\beta$ their cup product. We explain the use of these results for the positive algebra. Proposition 3.8 of~\cite{MMSV} gives the commutator modulo lower orders, so only the symbol satisfies the displayed bracket formula in general. The positive part of the symbol map, as described immediately before~\cite[(5.3)]{MMSV}, sends the generators of the symmetric algebra to the indicated symbols. Every bracket expression in the length-one generators has symbol given by iterating~\eqref{eq:injbracket}. Products of these symbols span by definition of the filtration. Thus the map from the symmetric algebra is onto.

For fixed length and stack degree the filtration is finite. Its associated graded has the same dimension as the original space in that bidegree. The character of~\cite[Theorem 3.2(a)]{MMSV} is precisely that of the symmetric algebra with one copy of~$H^*(S,\Q)$ for each~$(a,n)$ and the degrees above. Hence the surjection is an isomorphism, proving~\eqref{eq:injsymbols}.

For a filtered operator~$P$ of degree~$s$, meaning~$P\mathcal O_p\subseteq\mathcal O_{p+s}$ for all~$p$, write~$\gr_s(P)(\sigma_p x)=\sigma_{p+s}(Px)$ for~$x\in\mathcal O_p$. This degree refers only to order.

\begin{lemma}[Power sums on symbols]\label{lem:injpower}
The operators~$P_k,P_\gamma$ are derivations of filtered degrees~$k,0$ respectively. The corresponding maps on~\eqref{eq:injsymbols} satisfy
\begin{equation*}
 \gr_k(P_k)D_{a,n}(\alpha)=aD_{a,n+k}(\alpha)\,,\qquad
 \gr_0(P_\gamma)D_{a,n}(\alpha)=aD_{a,n}(\gamma\alpha)\,.
\end{equation*}
\end{lemma}

\begin{proof}
The vertex functors on finite-length sheaves are exact since the summands are bundles and higher cohomology of a finite-length sheaf vanishes. Thus the power sums of an extension are the sums of the power sums of the two ends. The projection formula for the surface correspondence, including the refined pullback, gives the derivation rule. In length one~$\mathcal W_i=L_i\otimes\mathcal L_{\rm sc}$. Tensor~$\sum_i a_i[L_i]=[\mathcal O_S]$ by~$\mathcal L_{\rm sc}$ and take~$k!$ times the degree~$2k$ part of the Chern character. The weighted power sum is~$t^k$. The divisor combination is~$\gamma$, since~$\sum_i b_ir_i=0$. Consequently
\[
 P_kT_n(\alpha)=T_{n+k}(\alpha)\,,\qquad
 P_\gamma T_n(\alpha)=T_n(\gamma\alpha)\,.
\]
Applying the derivation rule to each input of a bracket expression proves the filtration bounds.

On symbols the resulting maps are also derivations of the Poisson bracket. Induct on~$a$ using
\begin{equation*}
 (n+1)D_{a+1,n}(\alpha)=
 \{D_{a,n+1}(\alpha),D_{1,0}(1)\}\,.
\end{equation*}
For~$P_k$ the two terms on the right have coefficients~$a(n+1+k)$ and~$n+1-ak$, with sum~$(a+1)(n+1)$. For~$P_\gamma$ both terms carry~$\gamma\alpha$, with coefficients~$a(n+1)$ and~$n+1$. Dividing by~$n+1$ proves both formulas.
\end{proof}

\begin{prop}[The surface bound]\label{prop:injupper}
If a nonzero homogeneous class of~$\mathcal B(S)_m$, $m\ge1$, is annihilated by~\eqref{eq:injtests}, its stack degree satisfies~$j\le-2$.
\end{prop}

\begin{proof}
Let~$x$ be such a class and~$p$ its least filtration index. Since both tests kill~$x$, their induced maps of orders two and zero kill~$\sigma_p x$. In particular the first induced map is~$\gr_2(P_2)-\gr_1(P_1)^2/m$ in length~$m$. Decompose the symbol by partitions~$\nu=(\nu_1,\ldots,\nu_l)$ of~$m$. Put~$\mathfrak S_\nu=\{\pi\in\mathfrak S_l:\nu_{\pi(i)}=\nu_i\text{ for all }i\}$. For commuting variables~$u_1,\ldots,u_l$ the summand for~$\nu$ in~\eqref{eq:injsymbols} is
\begin{equation*}
 \left(H^*(S,\Q)^{\otimes l}\otimes_\Q\Q[u_1,\ldots,u_l]\right)^{\mathfrak S_\nu}\,,
\end{equation*}
where permutations preserving the list~$\nu$ simultaneously permute the cohomology factors and the variables. A product of~$D_{\nu_i,n_i}(\alpha_i)$ maps to the average of~$(\bigotimes_i\alpha_i)\prod_i u_i^{n_i}$. By Lemma~\ref{lem:injpower} the order-two map of the first test is multiplication by
\begin{equation*}
 \sum_i\nu_i u_i^2-\frac1m\left(\sum_i\nu_i u_i\right)^2\,.
\end{equation*}
If~$l>1$, the coefficient of~$u_1^2$ is~$\nu_1(m-\nu_1)/m>0$. Comparing leading coefficients in~$u_1$ gives injectivity on the full tensor space and hence on its invariants. Thus only the partition~$(m)$ contributes, and~$\sigma_p x=D_{m,p}(\alpha)$ for some~$p\ge0$ and nonzero homogeneous~$\alpha$. The divisor tests give~$m\gamma\alpha=0$ for all~$\gamma\in H^2(S,\Q)$. An ample divisor excludes degree zero, and the nondegenerate intersection form excludes degree two. Since the cohomology of~$S$ is even, $\alpha$ is a multiple of the Poincar\'e dual of a point. We obtain~$j=2-2p-4\le-2$.
\end{proof}

\subsection{Purity and the lower bound}

We now work on the entire relation locus. A bound for its nonequivariant Borel--Moore homology will apply to~$v$ once we have removed the group action. The weight argument of~\cite[Lemmas 13.3--13.4 and Proposition 13.5]{Structure} keeps a class nonzero as we remove one torus character at a time.

For a mixed Hodge structure write~$\gr^W_w=W_w/W_{w-1}$ for the graded piece of its increasing weight filtration. The twist~$(a)$ tensors with~$\Q(a)$ of type~$(-a,-a)$ and weight~$-2a$. For a quotient stack~$[Z/H]$ take a free open~$U$ in an~$H$-representation of complex dimension~$b$. In any fixed finite range of degrees, with the complement of~$U$ of sufficiently high codimension, the normalization is
\begin{equation*}
 H_k^{\mathrm{BM}}([Z/H])
 =H_{k+2b}^{\mathrm{BM}}\big((Z\times U)/H\big)(-b)\,.
\end{equation*}
The formula stabilizes by the vector bundle isomorphism and localization, since the omitted locus has dimension below the degrees contributing to this range. A cycle of dimension~$p+b$ on the approximation gives a class of type~$(-p,-p)$ in stack degree~$2p$.

\begin{lemma}[Algebraic classes]\label{lem:injpure}
For each~$\dd$, the groups~$H_j^{\mathrm{BM}}([Z_{\dd}/G_{\dd}])$ vanish in odd degrees. In degree~$2p$ they are sums of copies of~$\Q(p)$.
\end{lemma}

\begin{proof}
The generators of Proposition~\ref{prop:ray-generate} are algebraic after reduction. At a vertex they are Chern powers, and at~$\rr$ they are Chern polynomials capped with the cycle defining~$q$. We check that the product takes such cycle classes to cycle classes in arbitrary dimensions. The flag calculation in Proposition~\ref{prop:ray-product} works on the full noncut representation spaces. The interpretation by extensions of sheaves is unnecessary here.

Indeed fix subspaces~$N_i\subset\C^{d_i}$ of dimensions~$a_i'$ and quotients~$P_i$ of dimensions~$d_i-a_i'$. In splittings of these flags the change of splitting, free upper blocks and upper relations take values respectively in
\begin{align*}
 C^0&=\bigoplus_i\Hom(P_i,N_i)\,,\\
 C^1&=\bigoplus_{\alpha:i\to l\ \text{in }Q'}\Hom(P_i,N_l)\,,\\
 C^2&=\bigoplus_{c:i\to l\ \text{in }C}\Hom(P_l,N_i)\,.
\end{align*}
First require the noncut arrows to preserve the flag, leaving all cut coordinates free. This restricts the base of the cut bundle. Before any equations the resulting noncut flag space is smooth, being a vector bundle over the product of Grassmannians. The trace pairs the diagonal relations with the diagonal cut coordinates and the upper relations with the lower cut coordinates. The upper cut coordinates pair with zero and their Thom factors cancel. Requiring the lower cut coordinates to vanish gives the supported pullback of Lemma~\ref{lem:ray-gysin} for the upper relation section on the zero locus of the diagonal relations.

Consequently on the reduced side we first take the exterior product, using~\cite[Proposition A.8 and Corollary A.9]{D}, and pull back smoothly to the free upper blocks modulo changes of splitting. Next we apply the refined zero-section pullback in~$C^2$ with sign~$(-1)^{\dim C^2}$. The resulting locus, before dividing by~$G_{\dd}$, is the incidence
\[
 \left\{(x,(N_i)_i)\in Z_{\dd}\times\prod_i\operatorname{Gr}(a_i',d_i):
    x_\alpha N_{s(\alpha)}\subseteq N_{t(\alpha)}
    \text{ for every }\alpha\in Q'_1\right\}.
\]
Forgetting the flag is proper since this incidence is closed and the Grassmannians are projective.

On finite algebraic approximations, the splittings form an affine bundle, so passing to splittings and back preserves algebraic classes by affine bundle invariance in Chow groups and homology. The cycle class map commutes with exterior products, smooth pullbacks and proper pushforwards. Its compatibility with refined Gysin pullback~\cite[\S6.2 and Theorem 19.2, p.~380]{Fulton} applies to the zero section even when the diagonal relation locus is singular and the equations have excess zeros. Thus generation gives a spanning set of cycle classes on the reduced side. In stack degree~$2p$ these give a surjection from a sum of copies of~$\Q(p)$ as mixed Hodge structures, proving the assertion.
\end{proof}

\begin{lemma}[Removing a torus]\label{lem:injtorus}
Let a torus~$T'$ of rank~$s$ act on a variety~$Z$. Suppose the groups~$H_k^{\mathrm{BM}}([Z/T'])$ are pure of weight~$-k$ in every degree. If a nonzero class in degree~$J$ is annihilated by the first Chern classes of all characters, then~$H_{J+s}^{\mathrm{BM}}(Z)\ne0$.
\end{lemma}

\begin{proof}
Write~$H_k$ for Borel--Moore homology in this proof. On~$\mathcal Y_0=[Z/T']$ let~$A_1,\ldots,A_s$ be the line bundles of a basis of characters. Inductively let~$\mathcal Y_{i+1}$ be the complement of the zero section in the pullback of~$A_{i+1}$ to~$\mathcal Y_i$, denoting every subsequent pullback of~$A_r$ by the same letter. Framing all these lines trivializes the torus torsor, so~$\mathcal Y_s\simeq Z$. Localization and the Thom isomorphism give the exact sequence of mixed Hodge structures
\begin{equation}\label{eq:injweight}
 H_{k-1}(\mathcal Y_i)(1)\longrightarrow
 H_{k+1}(\mathcal Y_{i+1})\xrightarrow{\partial}
 H_k(\mathcal Y_i)\xrightarrow{c_1(A_{i+1})}
 H_{k-2}(\mathcal Y_i)(1)\,.
\end{equation}
The same free approximation~$(\C^b\setminus\{0\})^s$ works through this finite sequence for large~$b$, with approximating representation of total dimension~$bs$. Its final space is~$Z\times(\C^b\setminus\{0\})^s$, giving the claimed nonequivariant Borel--Moore group after the approximation shift and twist.

Inductively~$H_k(\mathcal Y_i)$ has weights at most~$-k+i$, starting with the purity assumption for~$i=0$. Indeed the first and third terms of~\eqref{eq:injweight} have upper bounds~$-k+i-1$ and~$-k+i$, giving the required bound~$-(k+1)+(i+1)$ on the second term. Set~$w=-k+i$. By strictness of the weight filtration~\cite[Theorem 2.3.5]{Del}, applying~$\gr^W_w$ to~\eqref{eq:injweight} preserves exactness. The first term then vanishes, so~$\partial$ identifies the weight~$w$ part of the second term with the kernel of the last map on that weight.

Suppose~$\alpha\in\gr^W_w H_k(\mathcal Y_i)$ is nonzero and killed by all unused characters. Write~$\widetilde\alpha$ for its unique lift on this weight. For~$r>i+1$, naturality gives~$\partial(c_1(A_r)\cap\widetilde\alpha)=c_1(A_r)\cap\alpha=0$. This boundary is still injective on weight~$w$. Indeed, substituting~$k-2$ for~$k$ in~\eqref{eq:injweight} and twisting by~$(1)$ makes the new leftmost term~$H_{k-3}(\mathcal Y_i)(2)$, of weights at most~$-(k-3)+i-4=w-1$. Thus every unused character kills~$\widetilde\alpha$. Starting with the given class in pure degree~$J$ and iterating with~$k=J+i$ keeps~$w=-J$ and produces a nonzero element of~$\gr^W_{-J}H_{J+s}(Z)$.
\end{proof}

\begin{prop}[The affine bound]\label{prop:injlower}
The class~$v$ of Lemma~\ref{lem:injdiag} in dimension~$\dd=m\rr$ has reduced stack degree~$j\ge-1$.
\end{prop}

\begin{proof}
Write~$Z=Z_{\dd}$, $g=\dim G=\sum_i d_i^2$, $h=|\dd|$ and~$T'=T_{\rm diag}\cap G^\circ$. This torus has rank~$s=h-1$. Removing the constant scalar factor changes the stack degree of~$v^\circ$ to~$j+2$. Pull it back along~$[Z/T']\to[Z/G^\circ]$, a smooth map of relative dimension~$g-1-s$, and cap with
\begin{equation*}
 \omega=\prod_i\prod_{1\le a<b\le d_i}(x_{i,b}-x_{i,a})\,.
\end{equation*}
To check nonvanishing, observe that~$v^\circ$ spans a copy of~$R^\circ_{\dd}/\mathfrak m^\circ_{\dd}$. The free change of coefficients to~$H^*(BT')$ embeds its extension in the homology of~$[Z/T']$. By the flag bundle formula this extension, up to degree shift, is the cohomology ring of the product of complete flag varieties. The scalar determinant constraint removes only the common scalar in both groups and leaves the flags unchanged. The product~$\omega$ represents up to sign the top Chern class of the tangent bundle on these flags, whose successive line factors are the pairwise Hom lines. Its integral is up to sign~$\prod_i d_i!$ by the Schubert cell decomposition and the Euler class formula. It is therefore nonzero, and every character class kills it by degree.

The cohomological degree of~$\omega$ is~$g-h$, so the resulting homological degree is
\begin{equation*}
 J=j+2+2(g-1-s)-(g-h)=j+g+1-s\,.
\end{equation*}
To apply Lemma~\ref{lem:injtorus}, we check purity after both changes of group. The scalar factor in degree~$-2$ has type~$(1,1)$. Tensoring with it realizes~$H_k^{\rm BM}([Z/G^\circ])(-1)$ as a direct summand of~$H_{k-2}^{\rm BM}([Z/G])$ by the scalar decomposition. Lemma~\ref{lem:injpure} thus gives weight~$-k$ before this twist. Pullback to the flag bundles and then to the affine bundle of splittings preserves purity in the corresponding degrees. Indeed a smooth pullback of relative dimension~$d$ raises the index by~$2d$ and tensors the class with~$\Q(d)$, while capping with a degree~$2e$ Chern monomial lowers the index by~$2e$ and changes the type by~$(e,e)$. The flag bundle formula gives a spanning set of these classes. Applying Lemma~\ref{lem:injtorus} now yields
\begin{equation}\label{eq:injnonzero}
 H_{j+g+1}^{\mathrm{BM}}(Z)\ne0\,.
\end{equation}

Put~$n_X=\dim X_{\dd}$ and~$c=\dim F_{\dd}$. The Euler pairing computed from the vertex, noncut arrow and relation terms of Lemma~\ref{lem:cutresolution} is~$g-n_X+c$. The class~$m\rr$ is that of~$m$ copies of a point. The point has self-pairing~$1-2+1=0$ by the local Koszul resolution on a smooth surface. Hence~$n_X-c=g$.

Assume~$Z\ne X_{\dd}$, so~$c>0$. The hypersurface~$\langle R(x),z\rangle=1$ in~$X_{\dd}\times F_{\dd}$ projects to~$X_{\dd}\setminus Z$ as an affine bundle of rank~$c-1$. Locally a nonzero coefficient solves for one coordinate of~$z$. The hypersurface is smooth affine of dimension~$n_X+c-1$. By the Andreotti--Frankel theorem~\cite[Theorem 7.2]{Milnor} its cohomology vanishes above~$n_X+c-1$, and the same holds on the complement since the fibres are contractible. For~$k<n_X-c$ we have~$2n_X-k-1\ge n_X+c$, so the two adjacent groups in the exact sequence of the pair vanish. Relative duality gives
\begin{equation*}
 H_k^{\mathrm{BM}}(Z)\simeq H^{2n_X-k}(\C^{n_X},\C^{n_X}\setminus Z,\Q)=0
 \qquad(k<n_X-c=g)\,.
\end{equation*}
When~$Z=X_{\dd}$ the same vanishing follows from the Borel--Moore homology of affine space. Comparing with~\eqref{eq:injnonzero} yields~$j+g+1\ge g$.
\end{proof}

\begin{prop}[Ordinary injectivity]\label{prop:injinjective}
The comparison~$\lambda^0_{\dd}$ is injective for every dimension vector~$\dd$.
\end{prop}

\begin{proof}
Suppose some comparison has a nonzero kernel. Choose~$v$ as in Lemma~\ref{lem:injdiag}. Corollary~\ref{cor:injray} gives~$\dd=m\rr$ and a nonzero class~$\mathcal R_m(v)$ killed by the centered ideal, hence by both tests in~\eqref{eq:injtests}. Its degree is exactly the reduced stack degree~$j$ of~$v$ because both constructions remove the same cut factor of rank~$m^2c_{\rr}$ by Lemma~\ref{lem:ray-open}. Proposition~\ref{prop:injupper} gives~$j\le-2$ and Proposition~\ref{prop:injlower} gives~$j\ge-1$, a contradiction.
\end{proof}

\section{Torus parameters and the canonical line}\label{sec:equiv}

Restore the torus~$T$ and the parameter ring~$A$ of~\eqref{eq:weights}. We prove the equivariant comparison and the rank quotient of~\cite[Theorems 1.1--1.2]{Equiv}. The first argument lifts a basis from the ordinary Hall algebra. For the second, we compute the equivariant line of critical points over each stable point module. Its linearization determines which products survive restriction.

\subsection{Lifting the comparison}

\begin{lemma}\label{lem:torus}
Let a linear algebraic group~$G$ and the torus~$T$ act on a complex variety~$Z$ of finite type by commuting actions. Suppose~$H_*^{\BM,G}(Z)$ vanishes in odd degrees. Then~$H_*^{\BM,G\times T}(Z)$ is even and free over~$A$. Forgetting~$T$ amounts to reduction modulo the positive-degree ideal~$A_+\subset A$. Any homogeneous lifts of a homogeneous~$\Q$-basis of~$H_*^{\BM,G}(Z)$ form an~$A$-basis.
\end{lemma}

\begin{proof}
Argue one torus factor at a time, as in~\cite[\S2]{Equiv}. Use the variety index~$j$ of Section~\ref{sec:compare} and set
\[
 \mathsf B_j=H_j^{\BM,G\times\C^\times}(Z)\,,\qquad
 \mathsf B'_j=H_j^{\BM,G}(Z)\,.
\]
Give~$Z\times\C$ the diagonal action, with~$\C^\times$ acting on the line by its standard character of first Chern class~$u$. On the complement of the zero section, $(z,\lambda)\mapsto\lambda^{-1}z$ identifies the quotient stack with~$[Z/G]$. The variety index~$j+2$ on this complement becomes~$j$ after removing the one-dimensional group. Under the Thom isomorphism the zero-section pushforward becomes cap product with~$u$, and restriction to the complement becomes the forgetful map. Thus the closed--open sequence gives
\[
 \mathsf B_{j+2}\xrightarrow{u}\mathsf B_j\longrightarrow \mathsf B'_j
 \longrightarrow \mathsf B_{j+1}\xrightarrow{u}\mathsf B_{j-1}\,.
\]
For odd~$j$ the first arrow is onto, so the bound~$\mathsf B_j=0$ for~$j>2\dim Z$ gives vanishing in every odd degree by descending induction. For even~$j$ that arrow is injective since the preceding term~$\mathsf B'_{j+1}$ vanishes. Its cokernel is~$\mathsf B'_j$. Given a homogeneous class, subtract a linear combination of lifts representing its reduction and divide the remainder by~$u$. Each division raises the index by two, so the procedure terminates. A finite relation among the lifts reduces to a relation among the basis vectors. Its coefficients are therefore divisible by~$u$, which we can cancel. Repetition proves independence. For several factors, at each step lift the basis consisting of monomials in the earlier parameters times the earlier basis vectors, keeping the same monomials.
\end{proof}

Fix the rotated cut~$C$ and the weight~$\theta$ used in Section~\ref{sec:ray}. The arrow torus preserves the relation scheme and stability, hence also~$Z_1^\circ$ and its reduced closure~$\overline{Z_1^\circ}\subset Z_{\rr}$. Denote by~$[\overline{Z_1^\circ}]_{G_{\rr}\times T}$ the equivariant fundamental class of this closure pushed to~$Z_{\rr}$. Define
\[
 q_T=\operatorname{red}_C^{-1}([\overline{Z_1^\circ}]_{G_{\rr}\times T})\in\HH_{\rr}\,.
\]
Its polynomial is~$\lambda_{\rr}(q_T)$, obtained by pushing to~$X_{\rr}$ and removing the Thom class.

\begin{prop}[The equivariant Hall embedding]\label{prop:hall}
In every dimension~$\HH_{\dd}$ is free over~$A$, and
\begin{equation}\label{eq:hall}
 \lambda:\HH^\eps\hookrightarrow \Big(\bigoplus_{\dd}R_{\dd,A},\st\Big)
\end{equation}
is an algebra embedding split as a map of~$A$-modules, with free cokernel. Its image is generated by the vertices and the~$R_{\rr,A}$-multiples of $\lambda_{\rr}(q_T)$.
\end{prop}

\begin{proof}
By~\eqref{eq:red} and Proposition~\ref{prop:injinjective}, proper pushforward gives an injection
\[
 H_*^{\BM,G_{\dd}}(Z_{\dd})\lhook\joinrel\longrightarrow H_*^{\BM,G_{\dd}}(X_{\dd})\,.
\]
The latter group is even. Apply Lemma~\ref{lem:torus} to both spaces. Under reduction modulo~$A_+$, the equivariant comparison becomes the ordinary one because proper pushforward and the Thom maps commute with restriction to the complements of the zero sections used in the lemma. Choose homogeneous lifts of a basis of the source. Extend the images of the ordinary basis to a homogeneous basis of the ordinary target. Lift its extra elements arbitrarily in their degrees. Together with the images of the chosen source lifts they form an~$A$-basis of the target by the lemma. This proves both the splitting and the assertion about the cokernel.

The same argument for the product of two relation schemes, with the two gauge groups acting separately, identifies the exterior product over~$BT$ with the tensor product over~$A$. Indeed, after forgetting~$T$ the exterior products give a basis by the K\"unneth formula. Only finitely many pairs of indices contribute in each total degree since both indices are bounded above.

Proposition~\ref{prop:comparison} proves multiplicativity, and the twists on the two sides agree. The equivariant fundamental class of the closure restricts to its ordinary class by local triviality over the torus base. Thus~$q_T$ specializes to~$q$ of Proposition~\ref{prop:injsurj}. By Proposition~\ref{prop:ray-generate} the stated generators give words spanning the image modulo~$A_+$. Their span is graded in polynomial degree, since the shift of a product depends only on the input dimensions. Subtracting a homogeneous lift of a word expansion leaves a sum of positive-degree parameters times elements of strictly lower degree in the image. Polynomial degrees are bounded below by zero, which proves generation.
\end{proof}

\subsection{Restriction in dimension \texorpdfstring{$\rr$}{r}}

Since~$\rr$ is primitive and~$\theta$ is generic in~$\rr^\perp$, no nonzero proper subdimension of~$\rr$ has weight zero. Thus~$U_1$ of Section~\ref{sec:ray} is the stable open in~$X_{\rr}$ and~$Z_1^\circ=U_1\cap Z_{\rr}$. Write~$c=c_{\rr}$. Choose~$a_i$ as in~\eqref{eq:injscalar}, and put
\[
 \xi(g)=\prod_i\det(g_i)^{a_i}\,,\qquad H=\ker\xi\,,\qquad
 G_{\rr}=H\times\C^\times_{\rm sc}\,.
\]
The character~$\xi$ splits the common scalars since~$\sum_i a_i r_i=1$. These scalars act trivially on the arrow spaces and are the full stabilizer of every stable point. Consequently~$[Z_1^\circ/H]$ is an algebraic space and
\[
 [Z_1^\circ/G_{\rr}]\simeq [Z_1^\circ/H]\times B\C^\times_{\rm sc}\,.
\]
By Proposition~\ref{prop:raystack} the left side also classifies length-one sheaves. Taking the sheaf of isomorphism classes in the faithfully flat topology on both descriptions gives~$[Z_1^\circ/H]\simeq S$. In particular~$Z_1^\circ\to S$ is an~$H$-torsor, so~$Z_1^\circ$ is smooth. The action of~$T$ commutes with~$H$ and induces~$P_{\tau x}\simeq\tau P_x$ on point modules. The scalar splitting is independent of~$T$, giving
\[
 [Z_1^\circ/(G_{\rr}\times T)]\simeq [S/T]\times B\C^\times_{\rm sc}\,,\qquad
 H^*_{G_{\rr}\times T}(Z_1^\circ)=M[t]\,,\qquad
 t=c_1(\xi)=\sum_{i,b}a_i x_{i,b}\,.
\]
The class~$t$ restricts to the scalar line class of~\eqref{eq:injscalar} on forgetting~$T$. By evenness proved in Proposition~\ref{prop:injsurj}, smooth duality and Lemma~\ref{lem:torus}, $M$ is finite free over~$A$. The codimension of~$Z_1^\circ$ in~$U_1$ is~$c-1$. Indeed~$\dim Z_1^\circ=2+\dim G_{\rr}-1$, while the self-pairing of a point in~\eqref{eq:cutres} gives~$\dim G_{\rr}-\dim X_{\rr}+c=0$.

Apply~$\operatorname{red}_C$, restrict to~$Z_1^\circ$ and use smooth duality to define~$\sigma:\HH_{\rr}\to M[t]$. A class of polynomial degree~$d$ maps to cohomological degree~$2(d-c+1)$ since the reduced homology degree is~$2\dim X_{\rr}-2d$ and the stable locus in the relation scheme has dimension~$\dim X_{\rr}-c+1$. Write~$\mathrm{res}:R_{\rr,A}\to M[t]$ for restriction of the universal classes. The projection formula and the definition of the closure class give
\[
 \sigma(fh)=\mathrm{res}(f)\sigma(h)\quad(f\in R_{\rr,A},\ h\in\HH_{\rr})\,,\qquad
 \sigma(q_T)=1\,.
\]
Modulo~$A_+$, surjectivity of~$\mathrm{res}$ follows from~\eqref{eq:injscalar} and Proposition~\ref{prop:injsurj}. Induction on degree in~$M[t]$ lifts surjectivity to~$A$. Thus~$\sigma$ is onto as well. We claim that
\begin{equation}\label{eq:reskernel}
 \ker\sigma=\sum_{\aaV+\bbV=\rr,\ \theta(\aaV)>0}
                  \HH_{\aaV}*\HH_{\bbV}\,.
\end{equation}
Indeed a flag on the right would induce a subrepresentation of positive weight even after forgetting the cut arrows, so it misses~$U_1\times F_{\rr}$. The sequence defining~$\ker\sigma$ splits over~$A$ since~$M[t]$ is free. Upon reduction,~$\sigma$ is the length-one restriction of Proposition~\ref{prop:injsurj} followed by smooth duality. This follows from Lemma~\ref{lem:ray-open} and the positive sign in~\eqref{eq:ray-map} for~$m=1$. Thus the reduction of the kernel is generated by the products in~\eqref{eq:injK}, with~$\mu_\theta(\rr)=0$. Their factors lift by Lemma~\ref{lem:torus}, and multiplication commutes with specialization. The displayed degree shift makes the kernel graded and bounded below in polynomial degree. Induction on this degree proves~\eqref{eq:reskernel}.

\subsection{The equivariant character on the critical locus}

On~$U_1\times F_{\rr}$ the critical equations read~$R(x)=0$ and~$(dR_x)^\vee y=0$. The components of~$R$ generate the ideal of a smooth subscheme of codimension~$c-1$. The critical locus is therefore the total space of the line~$\mathcal L$ in the exact sequence on~$Z_1^\circ$
\begin{equation}\label{eq:critline}
 0\longrightarrow\mathcal L\longrightarrow F_{\rr}\otimes\mathcal O
 \xrightarrow{(dR)^\vee}X_{\rr}^\vee\otimes\mathcal O
 \longrightarrow\Omega^1_{Z_1^\circ}\longrightarrow0\,.
\end{equation}

\begin{lemma}\label{lem:character}
The line~$\mathcal L$ is equivariantly the pullback of~$K_S$ with its cotangent linearization.
\end{lemma}

\begin{proof}
First~$\det Y_{\rr}$ is trivial on~$G_{\rr}$. For a point module~$P_x$ the two Euler pairings with any module coincide by surface duality, since~$\C_x\otimes K_S\simeq\C_x$. Apply~\eqref{eq:cutres} with the vertex simple at~$i$. Reversing each relation to a cut arrow, the difference of the pairings gives
\[
 \sum_{\alpha:l\to i}r_l-\sum_{\alpha:i\to l}r_l=0\,.
\]
This is the exponent of~$\det g_i$ on the arrow space.

Choose~$s_0\in S^T=\{s\in S:\tau s=s\text{ for every }\tau\in T\}$ by successively taking limits at zero along the torus factors. Properness gives the limits and commutativity preserves preceding fixed loci. Given a lift~$x\in Z_1^\circ$ of~$s_0$ and~$\tau\in T$, choose~$g\in H$ with~$(g,\tau)x=x$. The automorphism of the noncut path algebra taking~$\alpha$ to~$\chi_\alpha(\tau)^{-1}\alpha$ scales each relation~$\partial_eW$ for~$e\in C$ by~$\chi_e(\tau)$ in view of~\eqref{eq:weights}. Thus it induces an automorphism~$\gamma$ of~$D'$. For the module~$P$ at~$x$ put~$P_i=e_iP$. The fixed-point equation says~$g(bv)=\gamma(b)g(v)$. Transport of extensions thus acts by a graded algebra automorphism on~$\Ext_{D'}^*(P,P)$.

Tensor~\eqref{eq:cutres} with~$P$ and apply~$\Hom_{D'}(-,P)$. The three resulting terms are
\[
 \bigoplus_i\End(P_i)\longrightarrow X_{\rr}
 \longrightarrow F_{\rr}^{\vee}\,.
\]
Lift~$\gamma$ semilinearly on the bimodule resolution. Fix~$[i]$, multiply~$[\alpha]$ by~$\chi_\alpha(\tau)^{-1}$ and multiply~$[R_e]$ by~$\chi_e(\tau)$. This commutes with the differentials because replacing a single arrow of a path by its generator leaves the multiplier of the path unchanged. Tensor this lift with~$g$ on~$P$. Write~$\widetilde g$ for the resulting chain map. Its action on cochains is~$f\mapsto g\circ f\circ\widetilde g^{-1}$, which inverts the generator multipliers. In particular the two nontrivial blocks transform as
\[
 \begin{aligned}
 B_\alpha&\longmapsto\chi_\alpha(\tau)g_jB_\alpha g_i^{-1}
      &&(\alpha:i\to j,\ \alpha\notin C),\\
 D_e&\longmapsto\chi_e(\tau)^{-1}g_jD_e g_i^{-1}
      &&(e:j\to i,\ e\in C).
 \end{aligned}
\]
The vertex endomorphisms transform by conjugation, of determinant one. The alternating determinant, defined as the product of the even determinants divided by the odd ones, is thus~$(\det Y_{\rr})^{-1}(g,\tau)$.

By~\eqref{eq:tiltequiv} the Yoneda algebra is the exterior algebra on the two-dimensional first extension space of a skyscraper. Indeed the sheaf extensions are supported at that point. In its local Koszul resolution the contractions by the two dual basis vectors anticommute with the differential and with each other. After augmentation they give a basis in degree one, and their product evaluates nontrivially on the top generator. A graded algebra automorphism fixes the unit and acts in degree two by the determinant of its degree-one action. Its alternating determinant is therefore one. Boundary terms cancel in the alternating determinant of the complex. Since~$\det Y_{\rr}$ is already trivial on~$G_{\rr}$, it is trivial on~$T$ as well. This argument uses only the ordinary tilting equivalence.

Taking determinants in~\eqref{eq:critline} gives~$\mathcal L=\det(Y_{\rr})\otimes K_{Z_1^\circ}$. In the torsor tangent sequence the vertical factor has trivial determinant, since the adjoint action on~$\operatorname{Lie}H$ removes only a scalar summand from that on~$\operatorname{Lie}G_{\rr}$ and~$T$ commutes with~$H$. This proves the assertion with the specified linearization.
\end{proof}

\subsection{The quotient by products}

\begin{prop}\label{prop:rank}
Writing~$V_{\dd}=(\VV_A)_{\dd}$ and using~$\lambda$ to identify underlying modules, we have
\begin{equation}\label{eq:rank}
 \HH_{\dd}=V_{\dd}\quad(\dd\not\ge\rr)\,,\qquad
 \HH_{\rr}/V_{\rr}\simeq(M/\kappa M)[t]\,.
\end{equation}
The second isomorphism is induced by~$\sigma$ and is an isomorphism of~$A$-modules. For each connected component~$B'$ of~$S^T$ let~$\omega_{B'}$ be the first Chern class of the character on the fibre of~$K_S$ there. Then
\begin{equation}\label{eq:det}
 \Delta=\prod_{B'\subset S^T}\omega_{B'}^{\,\dim_\Q H^*(B',\Q)}\,.
\end{equation}
\end{prop}

\begin{proof}
The first equality follows from generation in Proposition~\ref{prop:hall}. Every proper subdimension of~$\rr$ is covered by it. Thus in dimension~$\rr$ the products with both factors of nonzero dimension span exactly~$V_{\rr}$, since at least two vertices occur. In particular~\eqref{eq:reskernel} gives~$\ker\sigma\subset V_{\rr}$.

Let~$p:\mathcal L\to Z_1^\circ$ be the bundle projection and write~$\mathcal L^\times$ for the complement of its zero section. Its points are simple by Corollary~\ref{cor:cutsimple}. We identify restriction to this open on the critical support, following~\cite[\S3]{Equiv}.

Choose local components~$R=(u_1,\ldots,u_c)$ with~$du_1,\ldots,du_{c-1}$ a conormal frame. Nakayama's lemma gives~$u_c=\sum_{i<c}a'_i u_i$ locally. In the fibre coordinates~$v_i=y_i+a'_i y_c$ for~$i<c$, the trace function becomes~$\sum_{i<c}u_i v_i$. Its critical line is cut out by~$u_i=v_i=0$ for~$i<c$. For~$c>1$ the transverse Milnor fibre retracts onto a sphere of real dimension~$2(c-1)-1$. Indeed, after diagonalizing the quadratic and writing the variables as~$x+iy$, the fibre over a small~$\varepsilon>0$ satisfies~$x\perp y$ and~$|x|^2-|y|^2=\varepsilon$. Shrink~$y$ to zero and rescale~$x$ along its ray to preserve this equality. The norm never increases, so the deformation stays in the Milnor ball. Thus the shifted vanishing cycles on their support form a rank-one local system in degree~$2(c-1)$. For~$c=1$ the function vanishes identically and the same conclusion holds.

Scalar contraction along the line is equivariant, so this system is pulled back from a system~$\mathcal D$ on~$Z_1^\circ$. With closed direct images understood, integration over the critical line and dimensional reduction in the full cut bundle over~$U_1$ give respectively
\[
 Rp_!\big(p^*\mathcal D[-2(c-1)]\big)
 \simeq\mathcal D[-2c]\simeq\Q_{Z_1^\circ}[-2c]\,.
\]
Both computations apply to the same compactly supported direct image along the projection to~$U_1$, the latter by~\cite[Theorem A.1 and \S A.2]{D}. Use this comparison to trivialize~$\mathcal D$ equivariantly. Dualizing fibre integration now identifies the critical class of~$h\in\HH_{\rr}$ over this open with the smooth pullback of its reduced class. Under smooth duality this is~$p^*\sigma(h)$, normalized by~$\sigma(q_T)=1$. Writing~$\pi=p|_{\mathcal L^\times}$, restriction to the punctured line is therefore~$\pi^*\sigma(h)$. Nontrivial flags miss simple representations, so their proper pushforwards restrict to zero. The zero-section exact sequence has first map cup product by~$c_1^{G_{\rr}\times T}(\mathcal L)=\kappa$ by Lemma~\ref{lem:character}. Hence
\[
 \sigma(V_{\rr})\subset
 \ker\big(M[t]\xrightarrow{\pi^*} H^*_{G_{\rr}\times T}(\mathcal L^\times)\big)
 =\kappa M[t]\,.
\]

For the reverse inclusion, multiply the whole-vertex fundamental classes in the order obtained by successively removing sinks of the ascending quiver. Each cut arrow is opposite a path of that quiver. The unique flag thus forbids exactly the cut coordinates. As in Proposition~\ref{prop:comparison}, the unsigned product is~$\eta_{X_{\rr}\times\{0\}}[X_{\rr}\times\{0\}]$. On~$U_1$ apply Lemma~\ref{lem:ray-gysin} with~$D_0=0$, $D_1=F_{\rr}^\vee\times U_1$ and section~$R$. Dualizing its restriction map gives the indicated~$\eta$ since the function on the zero section is zero. After reduction the result is~$(-1)^c$ times the localized top Chern class of~$R$.

To compute this class, the normal bundle of~$Z_1^\circ$ in~$U_1$ maps injectively to~$F_{\rr}^\vee$ by~$dR$, with cokernel~$\mathcal L^\vee$ by~\eqref{eq:critline}. On a tubular neighbourhood, identify the ambient bundle with its pullback from the zero section. In normal coordinates~$v$ deform~$R$ to its normal derivative by~$\delta^{-1}R(\delta v)$ for~$0<\delta\le1$, extending at zero by~$dR(v)$. The zero set stays the zero section, also at~$\delta=0$ by injectivity. After splitting the normal image off, the pulled-back Thom class is the normal Thom class times the Euler class of~$\mathcal L^\vee$. The same argument on each smooth free approximation proves the equivariant formula. Thus the restriction is~$(-1)^c c_1(\mathcal L^\vee)=(-1)^{c+1}\kappa$. By~\eqref{eq:coeff},~$V_{\rr}$ is stable under all coefficient multipliers. Since~$\mathrm{res}$ is onto, every element of~$\kappa M[t]$ lies in~$\sigma(V_{\rr})$. Together with~$\ker\sigma\subset V_{\rr}$ this proves~\eqref{eq:rank}.

Finally apply torus localization~\cite[Theorem 3 and the discussion after Lemma 4]{Br} to the compact smooth surface with a maximal compact torus. Over~$\operatorname{Frac} A$ restriction identifies~$M$ with the sum of the cohomologies of the fixed components over that field. On each, multiplication by~$\kappa$ is the scalar~$\omega_{B'}$ plus the nilpotent operator given by~$c_1(K_S|_{B'})$. Their determinants give~\eqref{eq:det} over the fraction field and hence in~$A$.
\end{proof}

\section{The positive half and the specialization kernel}\label{sec:hall}

Write~$V_{\dd}=(\VV_A)_{\dd}$ as in~\eqref{eq:rank}. We identify~$\HH_{\dd}$ with its polynomial image under~$\lambda$. For any commutative~$A$-algebra~$B$ compose~$\pi_B$ in dimension~$\dd$ with the inclusion of~$(\VV_B)_{\dd}$ in~$R_{\dd,B}$. The result factors as
\[
 V_{\dd}\otimes_A B\longrightarrow\HH_{\dd}\otimes_A B
 \xrightarrow{\ \lambda_{\dd}\otimes 1\ }R_{\dd,B}\,.
\]
The last arrow is split injective by Proposition~\ref{prop:hall}. Here the identification~$R_{\dd,A}\otimes_A B=R_{\dd,B}$ follows from the basis of products of monomial symmetric functions in the individual colours. The first arrow can acquire a kernel. For a field specialization~$\eta:A\to k$ we retain the notation~$U=\VV_A\otimes_A k$ and~$N=\ker\pi_k$.

\begin{proof}[Proof of Proposition~\ref{prop:image}]
In dimension~$\ee_i$ the Hall component is the whole polynomial ring in the single root. The image of the composite above is the span of all signed shuffle products of these spaces, namely~$(\VV_B)_{\dd}$. Since~$\lambda_{\dd}\otimes 1$ is injective, it identifies the spherical subalgebra of the specialized Hall algebra with~$\VV_B$, degree by degree. Composing the inverse of this identification with~$\overline\Phi_B$ from Theorem~\ref{thm:ring} gives the desired embedding. In particular the mode~$e_{i,m}$ maps to~$(-x_{i,1})^m$.

By Proposition~\ref{prop:hall} it suffices for surjectivity that the entire rank component be in the image. In that dimension the cokernel of the first arrow is
\[
 (\HH_{\rr}/V_{\rr})\otimes_A B
 \simeq\big(\operatorname{coker}(m_\kappa\otimes_A B)\big)[t]
\]
by right exactness and~\eqref{eq:rank}. A surjective endomorphism of a finite free module has a right inverse and hence unit determinant. The adjugate gives the converse.
\end{proof}

Over fields this gives the comparison of~\cite[Theorem 8]{Serre}. When~$\eta(\Delta)\ne0$ we also have~$N=0$. Indeed~$V_{\dd}\subseteq\HH_{\dd}$ becomes an isomorphism after localization at~$\Delta$, by flatness of localization and the proposition. The map to~$k$ factors through this localization. When~$\eta(\Delta)=0$ some Hall classes are missing. Detecting new relations requires the rank of the specialized multiplication map.

\begin{lemma}[Projectivity in rank dimension]\label{lem:flat}
The module~$L_\kappa$ is free of rank~$s_\kappa$ and~$V_{\rr}$ is projective over~$A$. For any commutative~$A$-algebra~$B$,
\begin{equation}\label{eq:tor}
 N(B)_{\rr}\simeq\Tor_1^A((M/\kappa M)[t],B)
 \simeq\ker(L_\kappa\otimes_A B\xrightarrow{\ \iota_\kappa\otimes 1\ } M\otimes_A B)[t]\,.
\end{equation}
\end{lemma}

\begin{proof}
If~$\Delta\ne0$, multiplication by~$\kappa$ is injective by the adjugate identity and torsion-freeness of~$M$. This identifies~$L_\kappa$ with~$M$. Suppose~$\Delta=0$. By~\eqref{eq:det} some fixed component has zero canonical weight, since~$A$ is a domain and each component contributes with positive multiplicity. At a point of this component the two tangent weights sum to zero.

Let~$T_1$ be the identity component of the kernel of this tangent representation. The two opposite weights imply~$\operatorname{codim}_T T_1\le1$. We claim that~$T_1$ acts trivially on~$S$. In the local ring at the fixed point, with maximal ideal~$\mathfrak n$, it acts trivially on each~$\mathfrak n^a/\mathfrak n^{a+1}$ because this is a quotient of the corresponding symmetric power of the cotangent space. The finite jet algebras are rational representations of~$T_1$ since the action preserves the infinitesimal neighbourhoods of the point. Their filtrations split into weight spaces, so these representations are trivial. The local ring injects into its completion by the Krull intersection theorem. Thus every element of~$T_1$ fixes the local ring and its fraction field. Two morphisms from the integral surface to the separated surface~$S$ that agree at the generic point agree everywhere.

Split~$T=T_1\times T_0$ by choosing a splitting of the free character lattices. The action and the cotangent linearization both factor through~$T_0$, which has dimension at most one. Put~$A_0=H^*(BT_0,\Q)$, $M_0=H_{T_0}^*(S,\Q)$ and~$\kappa_0=c_1^{T_0}(K_S)$. The product~$[S/T]\simeq[S/T_0]\times BT_1$ gives
\[
 M\simeq M_0\otimes_{A_0}A\,,\qquad
 L_\kappa\simeq(\kappa_0 M_0)\otimes_{A_0}A\,,
\]
where the second identification uses flatness of the polynomial extension. Lemma~\ref{lem:torus} and smooth duality make~$M_0$ finite free. Its submodule~$\kappa_0M_0$ is free since~$A_0$ is a field or a polynomial ring in one variable over a field. In either case the rank of~$L_\kappa$ is~$s_\kappa$ by extension to~$\operatorname{Frac} A$.

Put~$P=(M/\kappa M)[t]$ and let~$p:M[t]\to P$ be the quotient map. By~\eqref{eq:rank} the surjections~$p\circ\sigma:\HH_{\rr}\to P$ and~$p$ have respective kernels~$V_{\rr}$ and~$L_\kappa[t]$. Project their fibre product to each source in turn. Both projections split since the sources are free, giving
\begin{equation*}
 V_{\rr}\oplus M[t]\simeq L_\kappa[t]\oplus\HH_{\rr}\,.
\end{equation*}
Hence~$V_{\rr}$ is projective. Applying the Tor exact sequence to the first surjection identifies~$\Tor_1^A(P,B)$ with the kernel of~$V_{\rr}\otimes_A B\to\HH_{\rr}\otimes_A B$. By the factorization at the start of the section this is~$N(B)_{\rr}$. The second surjection identifies the same Tor group with the kernel on~$L_\kappa[t]\otimes_A B$. Tensor products commute with the direct sums indexed by powers of~$t$, giving~\eqref{eq:tor} naturally in~$B$.
\end{proof}

\begin{proof}[Proof of the rank assertion of Theorem~\ref{thm:powers}]
If~$\dd\not\ge\rr$, the first equality in~\eqref{eq:rank} and the split Hall embedding give~$N_{\dd}=0$. In~\eqref{eq:tor}, the source of~$\iota_\kappa\otimes 1$ over~$k$ has dimension~$s_\kappa$. Its image is~$\im m_{\kappa,k}$ because the surjection~$M\to L_\kappa$ stays onto after tensoring with~$k$. Rank--nullity gives the dimension asserted in Theorem~\ref{thm:powers}. If~$\Delta\ne0$, the isomorphism~$M\to L_\kappa$ induced by multiplication identifies the kernel with~$\ker m_{\kappa,k}$.
\end{proof}

In particular~\eqref{eq:rank} and Proposition~\ref{prop:image} give the exact sequence
\begin{equation*}
 0\longrightarrow N_{\rr}\longrightarrow U_{\rr}
 \longrightarrow\HH_{\rr}\otimes_A k
 \longrightarrow(\operatorname{coker}m_{\kappa,k})[t]\longrightarrow0\,.
\end{equation*}
The middle arrow is the base change of~$V_{\rr}\hookrightarrow\HH_{\rr}$ and has image~$(\Y_k)_{\rr}$. Its kernel measures new relations among vertex words and its cokernel measures which Hall classes they miss.

\paragraph{Vertex translations.}
For comparison, if~$w_\alpha=s_l-s_i$ on every arrow~$\alpha:i\to l$ for some~$s_i\in A$, substitution~$x_{i,a}\mapsto x_{i,a}+s_i$ carries the zero-weight shuffle to~\eqref{eq:shuffle}. It preserves the vertex spaces. Hence~$\VV_A$ is a translate of the scalar extension of the unweighted spherical shuffle algebra over~$\Q$. This last algebra embeds in its polynomial ring as a vector subspace, so the inclusion remains injective over every~$B$. Translating back gives~$N(B)=0$ in every dimension.

We include the low-degree case of~\cite[Theorem 1.8]{Equiv}. When~$K_S^2\le5$, a connected torus acts trivially on~$S$. The Picard group is discrete since~$H^1(S,\mathcal O_S)=0$, and a connected torus fixes every class. The action of~$\operatorname{Aut}(S)$ on this group is faithful in these degrees by~\cite[\S2, p.~8]{DD}.

Fix~$\tau\in T$. For the universal point family with bundles~$L_i=(E'_i)^\vee$, the scaled arrow maps and the original ones are fibrewise isomorphic. The equations intertwining them cut out the kernel of a bundle map from~$\bigoplus_i\End(L_i)$ to~$\bigoplus_{\alpha:i\to l,\ \alpha\notin C}\mathcal Hom(L_i,L_l)$. This kernel is a line bundle~$\mathcal I$ by stability. Evaluation gives~$L_i\otimes\mathcal I\simeq L_i$ since every nonzero intertwiner of the fibres is invertible. Taking determinants and using~$\sum_i a_i r_i=1$ trivializes~$\mathcal I$. Choose a nowhere vanishing global section of~$\mathcal I$. The corresponding intertwiner acts by scalars~$c_i$ at each vertex by directedness. Each noncut arrow represents a nonzero bundle map by the minimal presentation, so~$\chi_\alpha(\tau)=c_l/c_i$ for an intertwiner from the original to the scaled family. Invariance of a monomial containing a given cut arrow extends this to that arrow. The noncut graph is connected since a stable point cannot split. Normalize one scalar to~$1$. Along a spanning tree take products of the arrow characters, using inverse characters when traversing an edge backwards. Denote the resulting characters by~$\rho_i$. Taking~$s_i=c_1(\rho_i)$ gives~$w_\alpha=s_l-s_i$ as claimed. Since the action on~$S$ is trivial, $\kappa$ is the pullback of the ordinary canonical class and is nilpotent. In particular~$M/\kappa M\simeq (H^*(S,\Q)/(c_1(K_S)))\otimes_\Q A$. The image of~$q_T$ under~\eqref{eq:rank} is the unit of this quotient and remains nonzero over every field fibre. A missing Hall class alone need not create a new relation.

\section{Symmetric powers in the kernel filtration}\label{sec:powers}

Every class in~$N_{\dd}$ has zero polynomial image over~$k$. We will detect its products by first restricting to blocks of roots over~$A$. The restriction takes values in a tensor product of vertex modules. After specialization we retain that tensor product, even when its map to the polynomial ring acquires a kernel.

The separation argument in~\cite[\S15, (15.3), Lemmas 15.2--15.3]{Structure} detects symmetric products of classes in the quotient~$\HH^0_{\rr}/(\VV_{\Q})_{\rr}$ in the ordinary Hall algebra with all weights zero. Its equivariant version in~\cite[Lemma 4.1]{Equiv} detects annihilators. We use the same block translations. For the descending filtration on~$U$, the crucial additional step is to prove that the resulting restriction annihilates the next power of~$N$.

\paragraph{Restriction before specialization.}
Call a block small if its dimension~$\bbV$ satisfies~$\bbV\le\rr$. Among small blocks call one of dimension~$\rr$ a rank block and every other block proper. Allow dimension zero, with module~$V_{\mathbf 0}=A$. Fix an ordered list~$\underline{\bbV}=(\bbV_1,\ldots,\bbV_m)$ of small blocks, where~$m\ge0$, $\bbV_a=(b_{a,i})_{i\in I}$ and~$\sum_{a=1}^m\bbV_a=\dd$. An empty tensor product is the base ring. Divide the labelled roots into lists~$X_a$ of these dimensions, and write~$X_{a,i}$ for the sublist of colour~$i$. Define
\begin{equation*}
 T_{\underline{\bbV}}=\bigotimes_{a=1}^m V_{\bbV_a}\,,\qquad
 R_{\underline{\bbV}}=\bigotimes_{a=1}^m R_{\bbV_a,A}\,,\qquad
 D_{\underline{\bbV}}=\prod_{a<b}\prod_i\prod_{x\in X_{a,i},\,y\in X_{b,i}}(y-x)\,,
\end{equation*}
with tensor products over~$A$. Thus~$R_{\underline{\bbV}}$ consists of polynomials symmetric in each colour within each block. Each~$V_{\bbV}$ is an ideal of~$R_{\bbV,A}$ under ordinary polynomial multiplication by the decoration rule preceding Proposition~\ref{prop:sort}. For a proper block,~$V_{\bbV}=\HH_{\bbV}$ by~\eqref{eq:rank}, and Proposition~\ref{prop:hall} splits its inclusion in~$R_{\bbV,A}$. For a rank block, Lemma~\ref{lem:flat} gives projectivity over~$A$. In particular all the factors of~$T_{\underline{\bbV}}$ are flat over~$A$. Replacing them one at a time by their polynomial rings therefore gives an injection~$T_{\underline{\bbV}}\hookrightarrow R_{\underline{\bbV}}$.

\pagebreak[2]
\begin{lemma}[Block restriction]\label{lem:restrict}
There is a unique $A$-linear map~$\rho_{\underline{\bbV}}:V_{\dd}\to T_{\underline{\bbV}}$ whose polynomial value is
\begin{equation}\label{eq:rho}
 D_{\underline{\bbV}}\,f(X_1,\ldots,X_m)\qquad(f\in V_{\dd})\,.
\end{equation}
If no block equals~$\rr$, then~$\rho_{\underline{\bbV}}\otimes_A k$ kills~$N_{\dd}$.
\end{lemma}

\begin{proof}
It suffices to prove membership in~$T_{\underline{\bbV}}$ for a vertex word, since the injection above ensures uniqueness. Fix the block receiving each letter, retaining the original order of the letters within each block. The factors of~$D_{\underline{\bbV}}$ cancel all denominators between blocks. The sign depends only on the chosen blocks and the colours of the letters. Expand the remaining arrow factors between blocks into monomials in the labelled slots. For each monomial the sum over assignments within the blocks now factors into a tensor of vertex words with the corresponding decorations. Summing over the block choices proves membership.

If all blocks are proper, the tensor product of their split inclusions still embeds after any base change. The specialized polynomial in~\eqref{eq:rho} is zero on~$N_{\dd}$ by~\eqref{eq:map}, so the specialized tensor is zero as well.
\end{proof}

We write~$\rho_{\underline{\bbV},k}=\rho_{\underline{\bbV}}\otimes_A k$ for the specialized map
\[
 U_{\dd}\longrightarrow T_{\underline{\bbV}}\otimes_A k
      =U_{\bbV_1}\otimes_k\cdots\otimes_k U_{\bbV_m}\,.
\]
The target carries the action of~$R_{\underline{\bbV}}\otimes_A k$ induced by ordinary polynomial multiplication in each block. Explicitly, for~$f\in R_{\underline{\bbV}}$, $v\in T_{\underline{\bbV}}$ and~$c,d\in k$ one has
\[
 (f\otimes c)(v\otimes d)=fv\otimes cd\,.
\]
This action does not require the specialized tensor product to embed in the polynomial ring.

We compute the restriction using the unsigned shuffle. For inputs of dimensions~$\dd_1,\ldots,\dd_l$ the signed product differs by the scalar~$\prod_{1\le h<h'\le l}\eps(\dd_h,\dd_{h'})$. This scalar is unchanged by permuting inputs of the same dimension.

\begin{lemma}[Products under restriction]\label{lem:matrix}
If exactly~$j\ge0$ blocks equal~$\rr$, then~$\rho_{\underline{\bbV},k}$ vanishes on~$(N^{j+1})_{\dd}$. For a product of~$j$ elements of~$N_{\rr}$ followed by any~$u\in U_{\dd-j\rr}$, only assignments placing those first~$j$ inputs bijectively into the rank blocks can contribute.
\end{lemma}

\begin{proof}
We give the formula over~$A$ that allows one to specialize each input separately. For inputs~$f_h\in V_{\dd_h}$, $1\le h\le l$, with~$\sum_h\dd_h=\dd$, expand the shuffle by matrices~$(\ccV_{ha})$ of nonnegative dimension vectors with row sums~$\dd_h$ and column sums~$\bbV_a$. The cell~$(h,a)$ records the portion of input~$h$ sent to block~$a$. Write~$\ccV_{ha}=(c_{ha,i})_{i\in I}$. For~$1\le h\le l$ and~$1\le a\le m$ let~$X_{ha,i}^{\rm cell}$ be a list of~$c_{ha,i}$ formal roots of colour~$i$ in this cell.

For a fixed matrix, each row defines an admissible block list since~$\ccV_{ha}\le\bbV_a\le\rr$. Apply~$\rho_{(\ccV_{h1},\ldots,\ccV_{hm})}$ to~$f_h$ for every~$h$. On the resulting tensor product~$\bigotimes_{h,a}V_{\ccV_{ha}}$ act by the polynomial
\begin{equation}\label{eq:mix}
 (-1)^{\sum_{h<h',\,a>b}\sum_i c_{ha,i}c_{h'b,i}}\!
 \prod_{\substack{h<h'\\a\ne b}}\
 \prod_{\alpha:i\to i'}\
 \prod_{\substack{x\in X^{\rm cell}_{ha,i}\\y\in X^{\rm cell}_{h'b,i'}}}(y-x+w_\alpha)\,,
\end{equation}
where the sums and products use the indicated row and column pairs. The multiplier is symmetric in each cell by colour. Regroup the tensor factors by columns, shuffle down each column in increasing row order and take the tensor of the column outputs. Regrouping here uses ordinary tensor products of~$A$-modules, without a permutation sign.

To check the formula, consider pairs of roots. Between columns in the same row, the factors of~$D_{\underline{\bbV}}$ occur in that row's restriction. Between different rows and columns, a same-colour denominator cancels the corresponding factor of~$D_{\underline{\bbV}}$ with a minus sign exactly when the two orders disagree. The arrow factors for such pairs give the product in~\eqref{eq:mix}. Pairs within a column from different rows give the column shuffle. The choices of subsets in each column enumerate all assignments with the given matrix exactly once. Thus summing these operations gives~$\rho_{\underline{\bbV}}(f_1\star\cdots\star f_l)$ in~$R_{\underline{\bbV}}$ and hence in~$T_{\underline{\bbV}}$. We extend this identity of multilinear maps to~$k$. This argument applies to arbitrary inputs in~$U_{\dd_h}$, including sums of pure tensors, without assuming a lift to a single element of~$V_{\dd_h}$.

After base change, a row input in~$N$ gives zero by Lemma~\ref{lem:restrict} unless the row contains a cell of dimension~$\rr$. Such a cell fills its column. Only~$j$ columns can be filled in this way, so every product of~$j+1$ homogeneous elements of~$N$ restricts to zero. These products span~$(N^{j+1})_{\dd}$ in total dimension~$\dd$ because~$N$ is homogeneous. For the second assertion, each of the first~$j$ rows has dimension~$\rr$ and must therefore occupy exactly one entire rank column.
\end{proof}

\paragraph{The surviving permutations.}
To determine the signs, we return to the original directed algebra~$D$ and its cut of reverse arrows from Section~\ref{sec:intro}. For two rank blocks let~$g=\sum_i r_i^2$ be the number of same-colour cross pairs and~$p=\sum_{\alpha:i\to i'}r_i r_{i'}$ the degree of their arrow product. For the reverse arrows put~$c=\sum_{c':i\to i'\ {\rm reverse}}r_i r_{i'}$. We need the parity identity
\begin{equation}\label{eq:parity}
 g-p=-2c\,.
\end{equation}
Indeed~$\Hom_S(E,\C_x)$ for the initial bundle has Euler self-pairing~$1-2+1=0$, and the minimal resolution over~$D$ gives~$g-(p-c)+c=0$ by~\eqref{eq:cutres}. In particular~$g+p$ is even. We use this parity below to rule out cancellation of the leading coefficients.

\begin{proof}[Proof of the product assertions of Theorem~\ref{thm:powers}]
Fix~$j\ge1$ and~$\aaV\in\N^I$, and put~$\dd=j\rr+\aaV$. Here~$a_i$ is the $i$th component of~$\aaV$, independently of the coefficients in~\eqref{eq:injscalar}. Use~$j$ rank blocks followed by singleton blocks, one for each root in the tail of dimension~$\aaV$, in any fixed order. Thus~$m=j+\sum_i a_i$. Every singleton block~$\ee_i$ is proper since there are at least two vertices and every~$r_i$ is positive. Define
\[
 D_{\rm tail}=\prod_{j<a<b\le m}\prod_i
 \prod_{x\in X_{a,i},\,x^\prime\in X_{b,i}}(x^\prime-x)\,.
\]
For~$y\in(\Y_k)_{\aaV}$ define
\begin{equation*}
 \delta:(\Y_k)_{\aaV}\longrightarrow U_{\bbV_{j+1}}\otimes_k\cdots\otimes_k U_{\bbV_m}\,,\qquad \delta(y)=D_{\rm tail}\,\overline\Phi_k(y)\,,
\end{equation*}
using the embedding of Theorem~\ref{thm:ring}. Each singleton component is the polynomial ring in one root. Thus~$\delta$ is injective, since its target is a polynomial ring in independent roots and~$D_{\rm tail}$ is nonzero. For the empty tail take~$\delta=\id_k$. Formula~\eqref{eq:rho} shows that~$\delta(y)$ is the restriction to these blocks of any lift~$\widetilde y\in U_{\aaV}$ of~$y$.

Changing~$\widetilde y$ changes the product in~\eqref{eq:injection} by an element of~$N^jN$. The average is symmetric in the first~$j$ entries, hence defines a linear map from the stated symmetric power tensored with~$(\Y_k)_{\aaV}$. Lemma~\ref{lem:matrix} lets us apply~$\rho_{\underline{\bbV},k}$ on the resulting layer. Let~$\iota_j:\Sym^j_k(N_{\rr})\to N_{\rr}^{\otimes_k j}$ be the average over all ordered tensors. The field~$k$ contains~$\Q$, so this is a section of the symmetric power projection. Include each output factor via~$N_{\rr}\subset U_{\rr}$. For~$1\le a,b\le m$ with~$a\ne b$ put
\begin{equation*}
 C_{ab}=\prod_{\alpha:i\to i'}\prod_{x\in X_{a,i},\,y'\in X_{b,i'}}(y'-x+w_\alpha)\,,
\end{equation*}
with weights in~$k$. For two rank blocks and no tail the assignments give~$C_{12}$ and~$(-1)^g C_{21}$. In general let~$\sigma$ send rank input~$h$ to column~$\sigma(h)$. Each inversion contributes~$g$ reversed same-colour pairs. Every rank input precedes the tail both in row order and in column order. Thus only the rank permutations contribute a sign in~\eqref{eq:mix}. For each fixed assignment the average of the ordered input tensors gives the same~$\iota_j$ in the output, since this average is permutation invariant.

For~$\xi\in\Sym^j_k(N_{\rr})\otimes_k(\Y_k)_{\aaV}$ the composite of~\eqref{eq:injection} with restriction is therefore the following map, up to the common twist~$\eps(\rr,\rr)^{\binom j2}\eps(\rr,\aaV)^j$. Its multiplier belongs to~$R_{\underline{\bbV}}\otimes_A k$.
\begin{equation}\label{eq:retain}
 \xi\longmapsto P_{\underline{\bbV}}\,(\iota_j\otimes\delta)(\xi)\,,\qquad
 P_{\underline{\bbV}}=
 \left(\prod_{a\le j<b} C_{ab}\right)
 \sum_{\sigma\in\mathfrak S_j}\operatorname{sgn}(\sigma)^g
 \prod_{1\le h<l\le j} C_{\sigma(h)\sigma(l)}\,.
\end{equation}
The restriction of the tail already accounts for all factors internal to it. The average over input orders is contained in~$\iota_j$, whereas the sum over block assignments in~\eqref{eq:retain} has no averaging denominator.

We claim that multiplication by~$P_{\underline{\bbV}}$ is injective on~$T_{\underline{\bbV}}\otimes_A k$. The tensor product may have a kernel in the polynomial realization, so nonvanishing of the polynomial alone would not suffice. Translate every root of block~$a$ by~$az$ for a new variable~$z$. On a vertex word this changes only its input polynomials, since the shuffle factors within the block use differences. On each vertex module this gives an~$A[z]$-linear map with inverse translation by~$-az$. The induced translation~$\tau$ on the specialized tensor product with~$z$ adjoined satisfies~$\tau(fv)=\tau(f)\tau(v)$ for the translated polynomial multiplier~$\tau(f)$.

The leading term of each translated~$C_{ab}$ is~$(b-a)^{p_{ab}}z^{p_{ab}}$, where~$p_{ab}=\sum_{\alpha:i\to i'} b_{a,i}b_{b,i'}$ and~$b_{a,i}$ is the $i$th entry of~$\bbV_a$. For two rank blocks~$p_{ab}=p$. The leading coefficient of the sum in~\eqref{eq:retain} is therefore
\begin{equation*}
 \prod_{1\le a<b\le j}(b-a)^p
 \sum_{\sigma\in\mathfrak S_j}\operatorname{sgn}(\sigma)^{g+p}
 =j!\prod_{1\le a<b\le j}(b-a)^p\ne0
\end{equation*}
by~\eqref{eq:parity}. The tail contributes the nonzero scalar~$\prod_{a\le j<b}(b-a)^{p_{ab}}$. If a nonzero tensor~$v$ were killed by~$P_{\underline{\bbV}}$, then~$\tau(P_{\underline{\bbV}})\tau(v)=0$. The highest coefficient of this product is the highest coefficient of~$\tau(v)$ times a nonzero scalar in~$k$, a contradiction. Since tensoring over~$k$ preserves injections,~$\iota_j\otimes\delta$ is injective. Injectivity of the composite in~\eqref{eq:retain} proves~\eqref{eq:injection}.

Finally every dimension~$\aaV$ occurs in~$\Y_k$. For~$a_i=0$ take the unit. For each colour~$i$ with~$a_i>0$ take the ordered powers~$1,x,\ldots,x^{a_i-1}$ in the one-root spaces. Their shuffle in that colour is the Vandermonde determinant divided by itself, hence~$1$. Multiplying the resulting blocks in colour order gives a product of nonzero arrow factors. If the rank drops,~\eqref{eq:Nrank} gives~$N_{\rr}\ne0$, so~\eqref{eq:injection} gives nonvanishing for every~$\dd\ge j\rr$. Conversely, each factor in~$N$ has dimension at least~$\rr$ on every homogeneous component. This proves~\eqref{eq:support}. Finally, for~$0\ne n\in N_{\rr}$ we have~$\iota_j(n^j)=n^{\otimes j}\ne0$. With the empty tail,~\eqref{eq:injection} sends this symmetric power to the class of~$n^j$ modulo~$N^{j+1}$.
\end{proof}

\section{A cubic parameter on the local plane}\label{sec:plane}

For~$S=\mathbb P^2$ and weights~$(z,z,-2z)$ with~$z$ an indeterminate, the relation exhibited in~\cite[\S8.5]{Equiv} at zero weights does not lift to a relation over the entire family. We compute the specialization kernel in dimension~$(1,1,1)$ for arbitrary base change from the two-parameter family, then determine the largest lifting order in every dimension for one-parameter families.

Use the plane presentation of~\cite[\S\S8.2--8.5]{Equiv}. The vertices are ordered~$1<2<3$. The successive arrow triples on~$1\to2\to3\to1$ are~$(a,b,c)$, $(d,e,f)$ and~$(g,h,i)$, with potential
\begin{equation*}
 W=g(fb-ec)+h(dc-fa)+i(ea-db)\,.
\end{equation*}
Use the cut~$\{g,h,i\}$ and let~$u,v$ be the first Chern classes of the coordinate characters of~$T=(\C^\times)^2$. Each triple has weights~$(u,v,-u-v)$ over~$A=\Q[u,v]$. To keep track of the starting ring we write
\[
 N_A(B)=\ker\big(\VV_A\otimes_A B\xrightarrow{\ \pi_B\ }\VV_B\big)
\]
for~$N(B)$ of~\eqref{eq:newrels}. The same convention applies to other starting rings. Every term of~$W$ uses each weight once. Here~$\rr=(1,1,1)$. Write~$x_i=x_{i,1}$ in this dimension and set
\begin{align*}
 X&=x_2-x_1\,,\qquad Y=x_3-x_2\,,\qquad Z=x_1-x_3=-X-Y\,,\\
 p&=-u^2-uv-v^2\,,\qquad b_0=-uv(u+v)\,,\\
 P(s)&=(s+u)(s+v)(s-u-v)=s^3+ps+b_0\,,\qquad q_*=X^2+XY+Y^2+p\,.
\end{align*}
For this presentation take~$E=\mathcal O(2)\oplus\mathcal O(1)\oplus\mathcal O$ on the plane. Differences of the twists are at least~$-2$, and the anticanonical twist adds three. Thus line bundle cohomology gives both vanishings in~\eqref{eq:tilt}. On the product of two planes the diagonal is the regular zero locus of the map from the first tautological line to the second tautological quotient. Its Koszul resolution has first factors~$\mathcal O,\mathcal O(-1),\mathcal O(-2)$. Tensoring with the pullback of any bounded coherent complex from the second plane and pushing to the first gives that complex in the thick span of these factors. Twisting by~$\mathcal O(2)$ proves generation by~$E$. Multiplication of linear forms gives all quadratics with kernel the alternating tensors, precisely the three relations in~$W$.

In compatible bases both ascending triples of a point module give the same nonzero vector of homogeneous coordinates. Hence the only nonzero proper submodules are supported on terminal segments. The weight~$(1,0,-1)$ is negative on both segments, and a small generic perturbation in~$\rr^\perp$ preserves this property. We can therefore take the initial cut itself in the construction of~$q_T$.

The induced action on projective coordinates has weights~$u,v,-u-v$. At the coordinate point of weight~$w$ the two tangent weights sum to~$-3w$, so the canonical weight is~$3w$. Hence~\eqref{eq:det} gives~$\Delta=27b_0$. In~$A[x_1,X,Y]$ the vertex ideal is~$V_{\rr}=(P(X),P(Y),P(Z))$. Indeed, in any ordering of the vertices at least one arrow triple points forwards. The orders~$132,213,321$ have just one such triple each. There are no repeated colours, so all polynomial decorations are allowed.

We compute the extra generator in Proposition~\ref{prop:hall}. In the six ascending coordinates, the point closure consists of two proportional triples, allowing either triple to vanish. Indeed all pairs of nonzero proportional vectors occur by changing bases, and the locus of rank at most one is the image of the incidence remembering a common line in~$V=\C^3$ of weights~$u,v,-u-v$. This proper incidence is birational since a nonzero pair determines the line. Put~$H=c_1(\mathcal O_{\mathbb P(V)}(1))$ on the space of lines and write~$\mathcal Q$ for the quotient of~$V$ by the tautological line. Then~$c_1(\mathcal Q)=H$ and~$c_2(\mathcal Q)=H^2+p$. Write~$\C_X$ and~$\C_Y$ for the vertex character lines of first Chern classes~$X$ and~$Y$. Requiring the vectors to vanish in~$\mathcal Q\otimes\C_X$ and~$\mathcal Q\otimes\C_Y$ gives independent linear equations with Euler class
\[
 (X^2+HX+H^2+p)(Y^2+HY+H^2+p)\,.
\]
Projective bundle integration sends~$1,H,H^2$ to~$0,0,1$. Since~$H^3+pH+b_0=0$, it sends~$H^3,H^4$ to~$0,-p$. The coefficient of~$H^2$ in the product is~$X^2+XY+Y^2+2p$. The term~$H^4$ contributes~$-p$, giving~$\lambda_{\rr}(q_T)=q_*$. It follows that~$\HH_{\rr}=V_{\rr}+(q_*)$ in the polynomial realization. This also derives the generator of~\cite[(8.1)--(8.3)]{Equiv} for the chosen conventions.

For~$a'\in A[x_1,X,Y]$ let~$E_X[a'],E_Y[a'],E_Z[a']$ correspond to the orders~$132,213,321$, respectively. Apply the decoration rule preceding Proposition~\ref{prop:sort} to each zero-mode word with multiplier~$a'$, and multiply by the sign of its ordering. This compensates for~\eqref{eq:sign}, so their images are~$a'P(X),a'P(Y),a'P(Z)$. Take the vertex part of~\cite[(8.5)]{Equiv} in this convention,
\begin{equation}\label{eq:plane}
 \mathcal R=E_X[q_*]-\frac{2E_X[X^2+p]-E_Y[X^2+p]-E_Z[X^2+p]}{3}\,.
\end{equation}
The identities~$3Xq_*=2P(X)-P(Y)-P(Z)$ and~$P(X)-X(X^2+p)=b_0$ give~$\Phi_A(\mathcal R)=b_0q_*$. For an~$A$-algebra~$B$ set~$\overline{\mathcal R}_B=\Phi_A(\mathcal R)\otimes1\in V_{\rr}\otimes_A B$. Its polynomial image under~$\pi_B$ is~$(b_0q_*)|_B$. Extend the ordinary polynomial action of~$A[x_1]$ on~$V_{\rr}$ to an action of~$B[x_1]$ on this tensor product. Even when~$b_0|_B=0$, the tensor~$\overline{\mathcal R}_B$ may be nonzero, since~$q_*$ need not belong to~$V_{\rr}$.

For a commutative ring~$B$ and a~$B$-module~$L$, write~$\Ann_B L=\{b\in B:bL=0\}$ and~$\Ann_B(a)=\{b\in B:ba=0\}$ for~$a\in B$. For an~$A$-algebra~$B$ we retain~$b_0$ for its image in~$B$.

\begin{prop}[All first relations on the plane]\label{prop:plane}
For every commutative~$A$-algebra~$B$ there is an isomorphism of~$B[x_1]$-modules
\begin{equation}\label{eq:ann}
 \Ann_B(b_0)[x_1]\xrightarrow{\ \sim\ }N_A(B)_{\rr}\,,\qquad
 a'\longmapsto a'\overline{\mathcal R}_B\,.
\end{equation}
In particular, over any field~$k$ with~$b_0=0$ the kernel in dimension~$\rr$ is freely generated over~$k[x_1]$ by~$\overline{\mathcal R}_k$.
\end{prop}

\begin{proof}
In~$A[x_1,X,Y]$ the ideal and its ideal quotient are
\begin{equation*}
 V_{\rr}=(P(X),Xq_*,Yq_*)\,,\qquad
 (V_{\rr}:q_*)=\{a':a'q_*\in V_{\rr}\}=(b_0,X,Y)\,.
\end{equation*}
Indeed for~$s\in\{Y,Z\}$ we have~$P(X)-P(s)=(X-s)q_*$. The two linear forms~$X-Y$ and~$X-Z=2X+Y$ span~$X,Y$ since their coefficient determinant is three. For the ideal quotient, reduce modulo~$P(X)$. The polynomial~$q_*$ is monic in~$Y$, so~$a'q_*\in(X,Y)q_*$ in this quotient forces~$a'\in(X,Y)$ there. Lifting back gives~$(P(X),X,Y)=(b_0,X,Y)$. Thus the map sending~$1$ to~$[q_*]$ identifies~$\HH_{\rr}/V_{\rr}$ with~$(A/(b_0))[x_1]$. Since~$b_0$ is nonzero in the starting domain~$A$, we obtain the free~$A$-resolution
\begin{equation*}
 0\longrightarrow A[x_1]\xrightarrow{\ b_0\ } A[x_1]
 \xrightarrow{\ 1\mapsto[q_*]\ }\HH_{\rr}/V_{\rr}\longrightarrow0\,.
\end{equation*}
Compare this resolution with the one from~$V_{\rr}\hookrightarrow\HH_{\rr}$, which is projective over~$A$ by Lemma~\ref{lem:flat} and Proposition~\ref{prop:hall}. In degrees zero and one take multiplication by~$q_*$ and~$b_0q_*=\Phi_A(\mathcal R)$, respectively. These maps commute with the differentials and induce the identity on the quotient. After tensoring with~$B$, the induced identification on first homology is therefore the natural identification of the two computations of~$\Tor_1$ in~\eqref{eq:tor}. The first kernel is computed coefficient by coefficient in~$B[x_1]$, and the chain map is~$B[x_1]$-linear. This gives~\eqref{eq:ann}.
\end{proof}

\paragraph{Order of lifting.}
For~$n\ge1$ put~$C_n=\Q[z]/(z^n)$ with~$z$ also denoting the residue class. Give it the~$A$-algebra structure~$u,v\mapsto z$. Reduction~$C_n\to\Q$ at~$z=0$ induces~$N_A(C_n)\to N_A(\Q)$ by functoriality of~\eqref{eq:map}. A class at zero lifts modulo~$z^n$ if it is in this image. We measure the order by the exponent~$n$. Since~$b_0=-2z^3$, the module on the left of~\eqref{eq:ann} is~$z^{\max(n-3,0)}C_n[x_1]$. Under the natural isomorphism~\eqref{eq:ann}, reduction sends a polynomial in this submodule to its coefficientwise reduction at~$z=0$. Thus the reduction map in dimension~$\rr$ is surjective for~$n\le3$ and zero for~$n\ge4$. In dimension~$\rr$, every nonzero new relation at the origin lifts modulo~$z^3$ and none lifts modulo~$z^4$, even if one changes its representative by an inherited relation. Meanwhile Theorem~\ref{thm:powers} gives~$\overline{\mathcal R}_{\Q}^{\,j}\notin N_A(\Q)^{j+1}$ for every~$j\ge1$.

\paragraph{Changing the starting family.}
Now take~$A'=\Q[z]$ with~$(u,v)\mapsto(z,-z)$. Form~$\VV_{A'}$ directly from the weights~$(z,-z,0)$ and use~$N_{A'}(\Q)$ for the kernel at~$z=0$ with this starting ring. Here~$b_0$ vanishes identically. Repeating the monic cancellation over~$A'$ gives the free Hall quotient~$A'[x_1]$. Its first Tor with~$\Q$ vanishes, so~$N_{A'}(\Q)_{\rr}=0$ for~$z\mapsto0$. The missing Hall quotient at the origin is still~$\Q[x_1]$. The linear combination~\eqref{eq:plane} is already a relation over~$A'$. This explains why the change of rank in Theorem~\ref{thm:powers} depends on the starting family even when the final quiver and weights agree.

\paragraph{The largest lifting order in each dimension.}
Return to an arbitrary surface as in Theorem~\ref{thm:powers}. From now on take~$T=\C^\times$ and~$A=\Q[z]$ with~$z$ the first Chern class of its standard character. Form~$\VV_A$ over this one-parameter ring. Use the same definition of a lift with~$C_n=A/(z^n)$ and write~$\ord_{z=0}b=\max\{l\in\N:b\in z^l A\}$ for~$0\ne b\in A$. The numerical threshold below also follows from the annihilator formula in~\cite[Theorem 1.3, (1.13)]{Equiv}. To see the implication, if~$z^L$ with~$L>0$ is the least power carrying a Hall component into its vertex submodule, choose a class~$h$ for which~$z^{L-1}h$ lies outside that submodule. Then~$z^L h$ survives modulo~$z$ in the vertex submodule by cancellation. We prove the threshold directly below and exhibit products attaining it, with any prescribed right factor of the remaining dimension whose image at zero is nonzero.

\begin{cor}[One-parameter families]\label{cor:lifts}
Assume the surface hypotheses of Theorem~\ref{thm:powers} with~$T=\C^\times$, $A=\Q[z]$, and~$\Delta\ne0$ in~$A$. Let~$b$ generate~$\Ann_A(M/\kappa M)$ and put~$m=\ord_{z=0} b>0$. For~$\dd\ge\rr$ put~$j=\min_i\lfloor d_i/r_i\rfloor$. For each~$n\ge1$ the image of reduction
\begin{equation*}
 N_A(A/(z^n))_{\dd}\longrightarrow N_A(A/(z))_{\dd}
\end{equation*}
is nonzero if and only if~$n\le mj$. For the plane with weights~$(z,z,-2z)$ the largest such~$n$ is~$3j$.
\end{cor}

\begin{proof}
The adjugate shows that~$\Delta$ annihilates~$M/\kappa M$. Since~$\kappa$ has positive degree and its ordinary specialization is nilpotent on~$H^*(S,\Q)$, the cokernel survives at zero. Its annihilator is homogeneous, so we may take~$b=z^m$ with~$m>0$. By Propositions~\ref{prop:hall} and~\ref{prop:rank}, multiplication by~$z^m$ sends every rank letter, meaning an element of~$R_{\rr,A}\,q_T$, into~$V_{\rr}$. At most~$j$ such letters occur in any generating word of dimension~$\dd$, whence~$z^{mj}\HH_{\dd}\subset V_{\dd}$. The Hall embedding splits, giving
\begin{equation*}
 N_A(A/(z^n))_{\dd}=(V_{\dd}\cap z^n\HH_{\dd})/z^n V_{\dd}\,.
\end{equation*}
Indeed the kernel of the map into~$\HH_{\dd}/z^n\HH_{\dd}$ is the displayed intersection modulo~$z^nV_{\dd}$, and the subsequent polynomial map is injective. For~$n>mj$ the numerator lies in~$z^{n-mj}V_{\dd}\subseteq zV_{\dd}$, so its image on reduction is zero.

For the lower bound,~$\sigma(q_T)=1$ gives the class of~$1$ in~$(M/\kappa M)[t]$ under~\eqref{eq:rank}. Its annihilator is exactly~$(z^m)$ since a scalar killing the unit kills every element of this quotient ring. Thus~$z^m q_T\in V_{\rr}$ and~$z^m q_T\notin zV_{\rr}$. Indeed, cancellation of~$z$ in the free Hall module would otherwise give~$z^{m-1}q_T\in V_{\rr}$. Since~$m>0$, this yields a nonzero class in~$N_A(A/(z))_{\rr}$.

Choose any~$f\in V_{\dd-j\rr}$ with nonzero image in the positive half at zero. Such an element exists by the last paragraph of the proof of Theorem~\ref{thm:powers} and the surjection~$A\to\Q$. The signed product of~$j$ copies of~$z^m q_T$ followed by~$f$ survives modulo~$zV_{\dd}$ by~\eqref{eq:injection}, since averaging identical factors leaves the product unchanged. It lies in~$z^{mj}\HH_{\dd}$, so this same product represents a lift for each~$1\le n\le mj$.

For the plane, setting~$u=v=z$ gives~$\Delta=-54z^3\ne0$. Repeat the ideal quotient calculation over~$\Q[z]$. The same monic cancellation in~$Y$ gives the rank quotient~$(A/(b_0))[x_1]$. By~\eqref{eq:rank} its annihilator is also that of~$M/\kappa M$, so~$(b_0)=(z^3)$ gives~$m=3$. In this one-parameter algebra the word combination~\eqref{eq:plane} represents~$-2z^3q_T$. For~$j=1$ and~$\dd=\rr$ it is therefore a nonzero scalar multiple of the class just constructed. This recovers the example in the introduction directly over~$\Q[z]$.
\end{proof}

\clearpage
\pdfbookmark[1]{Acknowledgements}{ack}
\section*{Acknowledgements}
\noindent\textbf{Statement on the use of AI.}
The author used OpenAI Codex (GPT-6) to review the literature, develop and check proofs, verify calculations, and draft and revise the manuscript. The author takes full responsibility for the content of this paper.

\pdfbookmark[1]{References}{refs}

\bigskip
\noindent\begin{minipage}{\linewidth}
\small\raggedright
\textbf{Yexu Xing}\\[3pt]
Fudan University, Shanghai, China\\
Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai, China\\[2pt]
\href{mailto:25114020022@m.fudan.edu.cn}{\nolinkurl{25114020022@m.fudan.edu.cn}}
\end{minipage}\par


\begin{thebibliography}{99}
\small\raggedright
\setlength{\itemsep}{6pt plus 1pt minus .5pt}
\bibitem{Br} M.~Brion.
\emph{Equivariant cohomology and equivariant intersection theory}.
In \emph{Representation Theories and Algebraic Geometry}, NATO ASI Ser. C \textbf{514} (1998), 1--37.
\href{https://doi.org/10.1007/978-94-015-9131-7_1}{doi:10.1007/978-94-015-9131-7\_1}.
Numbering follows~\href{https://arxiv.org/abs/math/9802063v1}{arXiv:math/9802063v1}.

\bibitem{DavSign} B.~Davison.
\emph{Comparison of Schiffmann--Vasserot product with Kontsevich--Soibelman product}.
Appendix to J.~Ren and Y.~Soibelman, \emph{Cohomological Hall algebras, semicanonical bases and Donaldson--Thomas invariants for $2$-dimensional Calabi--Yau categories}.
In \emph{Algebra, Geometry, and Physics in the 21st Century}, Springer (2017), 261--293.
\href{https://doi.org/10.1007/978-3-319-59939-7_7}{doi:10.1007/978-3-319-59939-7\_7}.
Numbering follows~\href{https://arxiv.org/abs/1508.06068v4}{arXiv:1508.06068v4}.

\bibitem{D} B.~Davison.
\emph{The critical CoHA of a quiver with potential}.
Quart. J. Math. \textbf{68} (2017), no.~2, 635--703.
\href{https://doi.org/10.1093/qmath/haw053}{doi:10.1093/qmath/haw053}.
Numbering follows~\href{https://arxiv.org/abs/1311.7172v5}{arXiv:1311.7172v5}.

\bibitem{PBW} B.~Davison and S.~Meinhardt.
\emph{Cohomological Donaldson--Thomas theory of a quiver with potential and quantum enveloping algebras}.
Invent. Math. \textbf{221} (2020), 777--871.
\href{https://doi.org/10.1007/s00222-020-00961-y}{doi:10.1007/s00222-020-00961-y}.
Numbering follows~\href{https://arxiv.org/abs/1601.02479v5}{arXiv:1601.02479v5}.

\bibitem{Del} P.~Deligne.
\emph{Th\'eorie de Hodge II}.
\href{https://doi.org/10.1007/BF02684692}{Publ. Math. IH\'ES \textbf{40} (1971), 5--57}.

\bibitem{DiRocco} S.~Di Rocco.
\emph{$k$-very ample line bundles on Del Pezzo surfaces}.
Math. Nachr. \textbf{179} (1996), 47--56.
\href{https://doi.org/10.1002/mana.19961790104}{doi:10.1002/mana.19961790104}.
Numbering follows~\href{https://arxiv.org/abs/alg-geom/9502012v1}{arXiv:alg-geom/9502012v1}.

\bibitem{DD} I.~Dolgachev and A.~Duncan.
\emph{Automorphisms of cubic surfaces in positive characteristic}.
Izv. Math. \textbf{83} (2019), no.~3, 424--500.
\href{https://doi.org/10.1070/IM8803}{doi:10.1070/IM8803}.
Numbering follows~\href{https://arxiv.org/abs/1712.01167v2}{arXiv:1712.01167v2}.

\bibitem{Fulton} W.~Fulton.
\emph{Intersection Theory}. Second edition.
Ergebnisse der Mathematik und ihrer Grenzgebiete (3), vol.~2, Springer, 1998.
\href{https://doi.org/10.1007/978-1-4612-1700-8}{doi:10.1007/978-1-4612-1700-8}.

\bibitem{GLY} D.~Galakhov, W.~Li and M.~Yamazaki.
\emph{Toroidal and elliptic quiver BPS algebras and beyond}.
J. High Energy Phys. \textbf{02} (2022), 024.
\href{https://doi.org/10.1007/JHEP02(2022)024}{doi:10.1007/JHEP02(2022)024}.
Numbering follows~\href{https://arxiv.org/abs/2108.10286v2}{arXiv:2108.10286v2}.

\bibitem{KS} M.~Kontsevich and Y.~Soibelman.
\emph{Cohomological Hall algebra, exponential Hodge structures and motivic Donaldson--Thomas invariants}.
Commun. Number Theory Phys. \textbf{5} (2011), no.~2, 231--352.
\href{https://doi.org/10.4310/CNTP.2011.v5.n2.a1}{doi:10.4310/CNTP.2011.v5.n2.a1}.
Numbering follows~\href{https://arxiv.org/abs/1006.2706v2}{arXiv:1006.2706v2}.

\bibitem{LY} W.~Li and M.~Yamazaki.
\emph{Quiver Yangian from crystal melting}.
J. High Energy Phys. \textbf{11} (2020), 035.
\href{https://doi.org/10.1007/JHEP11(2020)035}{doi:10.1007/JHEP11(2020)035}.
Numbering follows~\href{https://arxiv.org/abs/2003.08909v3}{arXiv:2003.08909v3}.

\bibitem{MMSV} A.~Mellit, A.~Minets, O.~Schiffmann and E.~Vasserot.
\emph{Coherent sheaves on surfaces, COHAs and deformed $W_{1+\infty}$-algebras}.
Moduli \textbf{3} (2026), e13, 1--79.
\href{https://doi.org/10.1017/S2949764726100277}{doi:10.1017/S2949764726100277}.
Numbering follows~\href{https://arxiv.org/abs/2311.13415v2}{arXiv:2311.13415v2}.

\bibitem{Milnor} J.~Milnor.
\emph{Morse Theory}. Annals of Mathematics Studies, vol.~51, Princeton University Press, 1963.
\href{https://doi.org/10.1515/9781400881802}{doi:10.1515/9781400881802}.

\bibitem{Negut} A.~Negu\c{t}.
\emph{Reduced quiver quantum toroidal algebras}.
J. Inst. Math. Jussieu \textbf{24} (2025), 341--369.
\href{https://doi.org/10.1017/S1474748024000306}{doi:10.1017/S1474748024000306}.
Numbering follows~\href{https://arxiv.org/abs/2301.00703v5}{arXiv:2301.00703v5}.

\bibitem{StacksFlat} The Stacks Project Authors.
\emph{The Stacks Project}, Algebra, Criteria for flatness,
\href{https://stacks.math.columbia.edu/tag/00MI}{Tag 00MI}.

\bibitem{Structure} Y.~Xing.
\emph{The structure of critical cohomological Hall algebras of local del Pezzo surfaces}.
\href{https://hexagonmath.org/2612.05460v2}{Hexagon 2612.05460v2} (2026).

\bibitem{Equiv} Y.~Xing.
\emph{Equivariant shuffles and defining relations for critical cohomological Hall algebras in quiver models of local del Pezzo surfaces}.
\href{https://hexagonmath.org/2612.08095v1}{Hexagon 2612.08095v1} (2026).

\bibitem{Serre} Y.~Xing.
\emph{Serre relations for quiver Yangians associated with local toric del Pezzo surfaces}.
\href{https://hexagonmath.org/2612.08247v2}{Hexagon 2612.08247v2} (2026).

\bibitem{YZ} Y.~Yang and G.~Zhao.
\emph{The cohomological Hall algebras of a preprojective algebra with symmetrizer}.
Algebr. Represent. Theory \textbf{26} (2023), 1067--1085.
\href{https://doi.org/10.1007/s10468-022-10125-6}{doi:10.1007/s10468-022-10125-6}.
Numbering follows~\href{https://arxiv.org/abs/1911.02689v2}{arXiv:1911.02689v2}.
\end{thebibliography}
\end{document}